\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{graphicx,booktabs,array,microtype,needspace}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Inverse stability of Gromov-Wasserstein for measured merge trees: exact moduli from descendant mass},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\GW}{\operatorname{GW}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\anc}{\operatorname{anc}}
\graphicspath{{figures/}}
\begin{document}

\title[Inverse stability for measured merge trees]{Inverse stability of Gromov--Wasserstein for measured merge trees:\\ exact moduli from descendant mass}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 8, 2026}


\begin{abstract}
We derive sharp inverse stability estimates for least-common-ancestor height kernels of measured merge trees without requiring atoms at leaves. For compact rooted real trees with upper rays and arbitrary Borel probability measures, descendant-subtree masses after length erasure replace the minimum leaf mass in finite-tree bounds. A sharp erasure estimate and a distributional bound for kernel discrepancies yield the exact inverse modulus for every prescribed positive lower mass profile on a scale interval. Measured rays attain this modulus at every finite value. Power-law profiles give optimal H\"older exponents and constants in a specified small-distortion regime, with an exact continuation beyond the profile's scale cutoff. Sharpness persists for suitable two-leaf trees of uniformly Lipschitz functions on a fixed interval. Optimal couplings exist as extended-value minimizers for power and essential-supremum distortions and for nonnegative lower-semicontinuous losses. For Lipschitz functions on compact geodesic probability spaces, lower bounds on the masses of metric balls provide descendant-mass profiles without tameness or finite branching.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:p3-introduction}

Merge trees of functions are compared in two different ways. The interleaving distance $d_I$ compares the whole height-dependent branching structure and is the natural metric for stability. Gromov--Wasserstein distances compare the trees as measure networks, by averaging the discrepancy of a kernel under a coupling of probability measures; this representation is convenient for computation and statistics, and it is used for merge trees with least-common-ancestor (LCA) height kernels by Curry et al.~\cite[Section~5.2, Algorithm~5.8 and Figure~6]{curry2022}, Li et al.~\cite[Section~IV-B1]{li2025}, and Pegoraro and Secchi~\cite{pegoraroSecchi2026}. Averaging can hide a discrepancy carried by little mass, and Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026} predicted that $d_I$ cannot be dominated by such a distance. For finite trees with atoms at the leaves the companion manuscript~\cite{compII} determines the sharp repair: if every leaf has mass at least $\eta$, then $\eta^2\varphi(d_I)\le C_\varphi(\pi)$ for every coupling and every monotone loss, hence $d_I\le2\eta^{-2/q}\GW_q$, with optimal constants.

The leaf-atom hypothesis need not hold for measures induced by functions on measured domains. If the induced tree measure is non-atomic, every leaf has mass zero. Non-atomicity of the input probability alone does not imply this property: the mass of a tree point is exactly the input mass of its fiber under the canonical map, and a constant function sends all input mass to one point. In addition, a continuous function may have a tree with infinitely many leaves. Such a tree cannot have one positive lower bound on all leaf masses, since arbitrarily many distinct leaves would then have total mass greater than one. The question is how much of the comparison survives, and with which constants, when the leaf atoms are replaced by the mass of whole descendant subtrees.

\subsection{Setting}
\label{subsec:p3-intro-setting}

The objects are fixed informally here, so that the main results can be stated; the precise definitions are given in Sections~\ref{rt:p2:setting} and~\ref{rt:p2:erasure}.

Let $T$ and $G$ be compact rooted real trees, each with an unbounded ray attached at the root, with heights $h_T,h_G$ decreasing at unit speed away from the root and increasing along the ray; they may have infinitely many branch points and leaves. Write $x\preceq z$ when $z$ is an ancestor of $x$, and $x\vee z$ for the least common ancestor of two points. Let $\mu,\nu$ be arbitrary Borel probability measures on the whole trees, with no compactness of support or moment condition, and let $\Pi(\mu,\nu)$ be the Borel probabilities on $T\times G$ with these marginals. The kernels are $U(x,z)=h_T(x\vee z)$ and $V(y,w)=h_G(y\vee w)$, including the diagonal values $U(x,x)=h_T(x)$; their discrepancy is $\Delta((x,y),(z,w))=|U(x,z)-V(y,w)|$. For a coupling $\pi\in\Pi(\mu,\nu)$ and a finite-valued nondecreasing $\varphi\ge0$ with $\varphi(0)=0$ put $C_\varphi(\pi)=\iint\varphi(\Delta)\,d\pi(x,y)\,d\pi(z,w)\in[0,\infty]$. For $q>0$, put $\GW_q=\frac12\inf_\pi C_{t\mapsto t^q}(\pi)^{1/q}$, and put $\GW_\infty=\frac12\inf_\pi\operatorname{ess\,sup}_{\pi\otimes\pi}\Delta$. For $s>0$, the erased tree $T_s$ keeps the points that have a descendant at least $s$ below them; it is a finite merge tree. Let $\eta(s)$ be the least $\mu$- or $\nu$-mass of the set of points lying below a leaf of $T_s$ or of $G_s$. For a real number $a$, write $a_+=\max\{a,0\}$. Precise definitions are in Sections~\ref{rt:p2:setting} and~\ref{rt:p2:erasure}.

\subsection{Main results}
\label{subsec:p3-main-results}

The first theorem prepares the measure-theoretic ground and keeps the finite constants when leaves still carry atoms.

\begin{introtheorem}[Borel measures with unbounded support]
\label{thm:p3-A}
For every $q>0$, for the essential-supremum endpoint, and for every nonnegative lower-semicontinuous loss, the energy attains its infimum over $\Pi(\mu,\nu)$, possibly with the value $+\infty$; no moment assumption is needed for attainment. For the $q$-power energy, finite marginal $q$th moments of height above the core roots suffice, but are not necessary, for finiteness. If $T,G$ are finite merge trees whose leaves have $\mu$- and $\nu$-masses at least $\eta>0$, while the rest of the mass is an arbitrary Borel measure, then $\eta^2\varphi(d_I)\le C_\varphi(\pi)$ for every coupling and every loss specified in the setting, and $d_I\le2\eta^{-2/q}\GW_q$ and $d_I\le2\GW_\infty$. In particular, the sharp comparison of~\cite{compII}, proved there for probability vectors on finite trees, extends with the same constants to arbitrary Borel measures, possibly with unbounded support on the upper rays, provided only that the leaves carry atoms of mass at least $\eta$.
\end{introtheorem}

This is Lemma~\ref{rt:p2:optimal-couplings}, Proposition~\ref{rt:p2:moment-bound}, Theorem~\ref{rt:p2:borel-leaf-comparison} and Corollary~\ref{rt:p2:borel-leaf-powers}.

\emph{Comparison with finite samples and with measure-network existence results.} The finite theorem of~\cite{compII} concerns finite samples with probability vectors; Theorem~\ref{thm:p3-A} removes the finiteness of the support of the measures while keeping finitely many leaves. Compactness of the fixed-marginal coupling set and existence of optimal couplings are established in the measure-network literature, including Polish underlying spaces with bounded kernels~\cite[Section~2.3]{chowdhury2019}; a general metric-valued $L^p$-kernel formulation is treated in~\cite[Theorem~26]{bauerZ2025}. The direct-method proof of Section~\ref{rt:p2:unbounded-optimizers} supplies the precise version needed for continuous, possibly unbounded LCA kernels, arbitrary Borel support on the upper rays, powers $q>0$ and nonnegative lower-semicontinuous losses, allowing the optimum to be infinite. The subsequent inverse bounds depend on descendant mass; optimizer existence is a foundational ingredient for those comparisons.

The second theorem is the geometric input: erasing short branches can decrease the interleaving distance, but only by half the scale.

\begin{introtheorem}[Sharp lifting bound for length erasure]
\label{thm:p3-B}
For compact-core real merge trees and every $s>0$,
\[
 0\le d_I(T,G)-d_I(T_s,G_s)\le\frac s2,
\]
and the coefficient $1/2$ is attained by a fork and a ray. The estimate is two-sided, it controls the difference of the two distances rather than a maximum, and it holds for compact-core real trees with infinitely many leaves; the pruning estimate of~\cite{pegoraroPruning2024} discussed below concerns a different operator and has the form of a maximum.
\end{introtheorem}

This is Lemma~\ref{rt:p2:erasure-lift}.

\emph{Comparison with pruning estimates.} Leaf-length erasure of real trees is studied by Duquesne and Winkel~\cite{duquesneWinkel2019}, and its relation to persistence of continuous functions by Perez~\cite{perez2022}. A related estimate is proved in~\cite[arXiv v6, Section~7.2, Proposition~4]{pegoraroPruning2024}. Its pruning operator $P_\varepsilon$ recursively deletes short terminal branches, retains a lowest leaf, and satisfies
\[
 d_I(T,G)\le
 \max\{d_I(P_\varepsilon T,P_\varepsilon G),\varepsilon/2\}.
\]
Full length erasure $T_s$ moves even the birth of a ray upward by $s$, so the two operations and the resulting bounds are distinct. Theorem~\ref{thm:p3-B} proves the sharp difference-of-distances bound for simultaneous full length erasure of compact-core real merge trees; neither of the two inequalities implies the other, because the operators differ, but the bound of Theorem~\ref{thm:p3-B} is the one that combines additively with transport estimates on the erased trees, which is how it enters the projection route described after Theorem~\ref{thm:p3-C}. The centered shift-pruning construction of~\cite[Section~10]{pinedaLeaf2026} gives another finite-tree comparison point.

The third theorem is the main comparison for non-atomic measures.

\begin{introtheorem}[Multiscale comparison with the sharp scale coefficient]
\label{thm:p3-C}
For every $s>0$, every coupling $\pi\in\Pi(\mu,\nu)$ and every finite-valued nondecreasing loss $\varphi\ge0$ with $\varphi(0)=0$,
\[
 \eta(s)^2\,\varphi\bigl((d_I(T,G)-s)_+\bigr)\le C_\varphi(\pi).
\]
At scales with $\eta(s)>0$, consequently $d_I\le s+2\eta(s)^{-2/q}\GW_q$ for every $q>0$ and $d_I\le s+2\GW_\infty$. The loss inequality is the trivial bound $0\le C_\varphi(\pi)$ when $\eta(s)=0$. The coefficient $1$ of $s$ cannot be reduced, even for measures with full support on the cores, and the factor $2$ cannot be reduced while any fixed coefficient of $s$ is kept. If $\eta(s)>0$ at arbitrarily small scales, for instance under full support, then $d_I\le2\GW_\infty$. Compared with the finite comparison of~\cite{compII}, the leaf-mass hypothesis is replaced by the descendant-mass profile $\eta$, which can be positive when every leaf has mass zero; compared with the projection route through Theorem~\ref{thm:p3-B}, the additive error $3s/2$ is improved to the optimal value $s$.
\end{introtheorem}

This is Theorem~\ref{p3:multiscale-loss}, Corollary~\ref{p3:power-bounds}, Proposition~\ref{p3:unit-optimality} and Proposition~\ref{rt:p2:full-support}.

\emph{Comparison with the finite comparison and the projection route.} The finite theorem of~\cite{compII} requires atoms at the leaves and does not apply to non-atomic measures. Projecting the kernels to the erased trees and applying Theorem~\ref{thm:p3-B} gives the additive error $s+s/2=3s/2$; Theorem~\ref{thm:p3-C} reaches the optimal error $s$ by building the interleaving maps of the original trees directly from the coupling.

Indicator losses turn Theorem~\ref{thm:p3-C} into a statement about the whole distribution of the discrepancy, and integration gives the best inverse modulus.

\begin{introtheorem}[Exact inverse modulus and sharp H\"older constants]
\label{thm:p3-D}
Let $s_0>0$ and let $b:(0,s_0]\to(0,1]$ be any function with $\eta(s)\ge b(s)$ for $0<s\le s_0$. Define its strict envelope by
\[
 \widehat b(u)=\sup\{b(s):0<s\le s_0,\ s<u\}\quad(u>0),
 \qquad \widehat b(u)=0\quad(u\le0).
\]
Every coupling satisfies $(\pi\otimes\pi)(\Delta>t)\ge \widehat b(d_I-t)^2$ for $t\ge0$. For every $q>0$,
\[
 d_I(T,G)\le\mathcal F_{q,b}^{-1}\bigl((2\GW_q)^q\bigr),\qquad \mathcal F_{q,b}(\ell)=q\int_0^\ell t^{q-1}\widehat b(\ell-t)^2\,dt\quad(\ell\ge0).
\]
For every finite value of $\GW_q$ there is a pair of measured rays satisfying the same prescribed lower-profile bounds and attaining equality, so no smaller bound depending only on $q$, $b$ and $\GW_q$ holds. For $b(s)=cs^\alpha$, where $c,\alpha>0$ and $cs_0^\alpha\le1$, define the beta integral $\operatorname{Beta}(a_1,a_2)=\int_0^1u^{a_1-1}(1-u)^{a_2-1}\,du$ for $a_1,a_2>0$ and put
\[
 W_0=\frac12c^{2/q}s_0^{1+2\alpha/q}
                       \bigl(q\operatorname{Beta}(q,2\alpha+1)\bigr)^{1/q}.
\]
If $\GW_q\le W_0$, then
\[
 d_I\le \Theta_{q,\alpha}\,c^{-2/(q+2\alpha)}\,\GW_q^{\,q/(q+2\alpha)},\qquad \Theta_{q,\alpha}=\Bigl(\frac{2^q}{q\operatorname{Beta}(q,2\alpha+1)}\Bigr)^{1/(q+2\alpha)},
\]
and the constant $\Theta_{q,\alpha}$ and the exponent are optimal, even for two-leaf trees of uniformly $2$-Lipschitz piecewise-linear functions $[0,1]\to[0,1]$ with distinct critical heights, one fixed non-atomic input probability with full support, Lebesgue measure when $\alpha=1$, and non-atomic induced measures. For $q=2$ and $\alpha=1$ the optimal constant is $\Theta_{2,1}=24^{1/4}\approx2.213$, which improves the constant $2\sqrt2\approx2.828$ obtained by optimizing the single scale in Theorem~\ref{thm:p3-C} and the constant $2\sqrt3\approx3.464$ of the projection route.
\end{introtheorem}

This is Theorems~\ref{inv:tail} and~\ref{inv:sharp-inverse}, Corollaries~\ref{inv:polynomial-inverse} and~\ref{inv:sharp-holder}, and Theorem~\ref{inv:normalized-sharp-holder}.

\emph{Comparison with ball-mass methods in measured Gromov geometry.} Lower bounds on masses of balls are a classical tool in measured Gromov geometry: M\'emoli~\cite{memoli2011} uses them to compare Gromov--Wasserstein and Gromov--Hausdorff distances, and Athreya, L\"ohr and Winter~\cite{athreya2016} use them to characterize when Gromov-vague convergence implies Gromov--Hausdorff-vague convergence. Those results concern metric measure spaces and do not give the interleaving distance of merge trees. Theorem~\ref{thm:p3-D} gives, for the interleaving distance, the exact modulus for an arbitrary profile, not just its exponent; for $q=2$ and $\alpha=1$ the constant is $24^{1/4}\approx2.213$, whereas optimizing the single-scale bound of Theorem~\ref{thm:p3-C} gives $2\sqrt2$ and the $3s/2$ route gives $2\sqrt3$.

The last theorem expresses the mass profile through the geometry of the domain of the functions.

\begin{introtheorem}[Lipschitz functions on geodesic spaces]
\label{thm:p3-E}
Let $(X,d)$ be a compact geodesic metric space with a Borel probability $\omega$, and let $f:X\to\mathbb R$ be $L$-Lipschitz with $L>0$. The merge tree $T_f$ of connected components of closed sublevel sets is a real tree with compact core, the canonical map $X\to T_f$ is $L$-Lipschitz, and the induced measure satisfies $\eta_f(s)\ge\inf_{x\in X}\omega(B(x,s/L))$. Here $B(x,r)=\{x'\in X:d(x,x')<r\}$ is the open metric ball. If $\omega(B(x,r))\ge\beta r^m$ for all $x\in X$ and $0<r\le r_0$, with constants $\beta>0$ and $m>0$, and $g$ is a second such function, possibly on another space with the same constants, then
\[
 d_I(T_f,T_g)\le \Theta_{q,m}\,\beta^{-2/(q+2m)}L^{2m/(q+2m)}\,\GW_q^{\,q/(q+2m)}
\]
for $\GW_q$ below an explicit threshold, and an explicit global inverse holds beyond it. For $m\ge1$, on $[0,1]$ with density $mx^{m-1}$, the functions $\min(x,D)$ and $D$ attain the global inverse for every $D\ge0$, and $\Theta_{q,m}$ remains optimal for normalized functions with non-atomic induced measures. Unlike the forward stability theorem of~\cite{pegoraroSecchi2026}, the estimate goes from a transport distortion to the interleaving distance, and it requires neither tameness nor finite branching of $f$ and $g$.
\end{introtheorem}

This is Theorems~\ref{geo:construction} and~\ref{geo:profile}, Corollaries~\ref{geo:two-inputs} and~\ref{geo:common-power}, and Theorems~\ref{geo:sharpness} and~\ref{geo:nonatomic-sharpness}.

\emph{Comparison with forward stability and component conventions.} The forward stability theorem of Pegoraro and Secchi~\cite[Theorem~1]{pegoraroSecchi2026} bounds an edit distance by the uniform norm of the difference of tame functions. Theorem~\ref{thm:p3-E} goes in the inverse direction, from a transport distortion to the interleaving distance, with constants read off from the domain, and requires no tameness or finite branching. The construction by connected components of closed sublevel sets follows the convention made explicit by Beers and Leygonie~\cite{beersLeygonie2025}, since such components need not be path connected. A related metric construction for continuous functions, with the opposite filtration direction, is developed by Perez~\cite[Section~2.1]{perez2022}; Section~\ref{geo:section} verifies the precise quotient, metric and component convention used here.

\subsection{Method}
\label{subsec:p3-method}

Theorem~\ref{thm:p3-A} uses weak compactness of the set of couplings with fixed marginals on a Polish space, continuity of the law of an independent pair, and the Portmanteau inequalities for lower-semicontinuous losses; the supports are unbounded, so tails are controlled uniformly through the two fixed marginals. The Borel comparison partitions each tree into its leaves and the remaining points, selects in each cell a representative whose profile does not exceed the conditional average, without any continuity of the loss, and applies the integral edge cover of~\cite{compII}, reproduced in Appendix~\ref{sec:p3-finite-tools}.

For Theorem~\ref{thm:p3-B}, representatives are chosen exactly $s$ below the erased leaves, original leaves are assigned to them coherently, and the maps of an optimal interleaving of the erased trees are extended to every point, including the case in which a common ancestor disappears under erasure. Theorem~\ref{thm:p3-C} partitions each tree by the descendant sets of the erased leaves, chooses a canonical original leaf of minimal height below each erased leaf, selects coupling representatives with an exact total profile budget, and controls the return compositions by integrating over the same descendant set used by the return representative; a repeated representative is charged once, and short erased branches are handled through the actual height of the projection. Theorem~\ref{thm:p3-D} applies Theorem~\ref{thm:p3-C} to the indicator losses $\mathbf1_{\{v>t\}}$ and integrates the tails, $C_q(\pi)=q\int_0^\infty t^{q-1}\mathbb P(\Delta>t)\,dt$; the extremal rays are built so that each inequality in this chain is an equality. Theorem~\ref{thm:p3-E} shows that a ball of radius $s/L$ in the domain lies in the descendant fiber of a suitably represented erased leaf.

\subsection{Organization}
\label{subsec:p3-organization}

Section~\ref{rt:p2:setting} fixes the setting, Section~\ref{rt:p2:unbounded-optimizers} proves existence of optimal couplings, and Section~\ref{rt:p2:borel-leaves} the Borel comparison for finite trees. Section~\ref{rt:p2:erasure} studies length erasure and proves Theorem~\ref{thm:p3-B}. Section~\ref{p3:section} proves Theorem~\ref{thm:p3-C}, Section~\ref{sec:p3-inverse} Theorem~\ref{thm:p3-D}, and Section~\ref{geo:section} Theorem~\ref{thm:p3-E}. Section~\ref{sec:p3-computation} reports computational checks, Section~\ref{sec:p3-code} describes the archived code, and Section~\ref{sec:p3-discussion} lists further questions. Appendix~\ref{sec:p3-finite-tools} reproduces three finite lemmas from~\cite{compII}.

\section{Measured real trees}
\label{rt:p2:setting}

This section fixes the trees, the interleaving distance, the LCA-height kernels and the transport functionals for arbitrary Borel probability measures. The trees may have infinitely many branch points and leaves, but their cores are compact.

A \emph{real tree} is a metric space in which any two points are joined
by a unique arc and that arc, with its induced metric, is isometric to
a real interval. Let $(K,d,o)$ be a nonempty compact real tree with a
distinguished root $o$. Attach a copy of $[0,\infty)$ to $K$ by
identifying its endpoint $0$ with $o$. The resulting metric tree is
denoted $T$. Fix $H\in\mathbb R$ and define its height by
\[
 h_T(x)=H-d(o,x)\quad(x\in K),\qquad
 h_T(t)=H+t\quad(t\text{ on the attached ray}).
\]
We call $K$ a \emph{compact core}. It need not have finitely many
branch points or leaves. Enlarging the core by an initial segment of
the upper ray does not change $T$ or its height function.

The ancestor order $x\preceq z$ means that $z$ lies on the path from
$x$ toward $o$ and then toward infinity on the attached ray. The
\emph{leaves} are the points with no distinct descendant in this order.
The
unique ancestor at height $h_T(x)+s$, for $s\geq0$, is denoted
$x^{\uparrow s}$; when the absolute height $\theta\geq h_T(x)$ is
prescribed instead of the increment, the same point is written
$\operatorname{anc}_T(x,\theta)=x^{\uparrow(\theta-h_T(x))}$.
Existence and uniqueness of these ancestors are part of
Lemma~\ref{lem:p3-common-height} below. The common ancestral rays of $x,z$ have a first
point, denoted $x\vee z$. The real-tree path property gives
\begin{equation}
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
 \label{rt:p2:path-metric}
\end{equation}
Indeed, the path from $x$ to $z$ consists of its two ancestral
segments up to $x\vee z$, whose lengths are the corresponding
height differences. Height is $1$-Lipschitz, because its difference
along any path is at most that path's length. Consequently
\begin{equation}
 h_T(x\vee z)=\frac{d_T(x,z)+h_T(x)+h_T(z)}2
 \label{rt:p2:continuous-kernel}
\end{equation}
is continuous in $(x,z)$. The ancestor relation is closed: it is
equivalently the equality
$d_T(x,z)=h_T(z)-h_T(x)$, an equality between continuous functions.
The least height $m_T=\min_{x\in K}h_T(x)$ exists by compactness.
When two trees are considered, their core, root, root height, and
least height are denoted respectively by $K_T,o_T,H_T,m_T$ and
$K_G,o_G,H_G,m_G$; thus $H_T=h_T(o_T)$ and
$m_G=\min_{y\in K_G}h_G(y)$. The construction and elementary
identities above apply separately to each tree.

We will also use the three-point LCA-height inequality
\begin{equation}
 h_T(x\vee z)\leq
       \max\{h_T(x\vee y),h_T(y\vee z)\}.
 \label{rt:p2:lca-inequality}
\end{equation}
Indeed, $x\vee y$ and $y\vee z$ lie on the same ancestral ray
above $y$ and are comparable. The higher of them is a common
ancestor of $x,z$, so their least common ancestor has no greater
height. Also, $h_T(x\vee z)\geq\max\{h_T(x),h_T(z)\}$,
since an LCA is an ancestor of both points. These facts apply
unchanged to $G$.

The following elementary facts about ancestors are used repeatedly,
in particular whenever two points are identified because they are
ancestors of the same point at the same height.

\begin{lemma}[Ancestors at a common height]
\label{lem:p3-common-height}
Let $x,z\in T$.
\begin{enumerate}
\item The ancestors of $x$ are exactly the points $x^{\uparrow s}$,
 $s\geq0$. They are totally ordered by $\preceq$, with
 $x^{\uparrow s}\preceq x^{\uparrow t}$ if and only if $s\leq t$, and
 $(x^{\uparrow s})^{\uparrow t}=x^{\uparrow(s+t)}$ for $s,t\geq0$.
 In particular, two ancestors of $x$ with the same height are equal.
\item A point $c$ is a common ancestor of $x$ and $z$ if and only if
 $x\vee z\preceq c$. For every height
 $\theta\geq h_T(x\vee z)$,
 \[
  x^{\uparrow(\theta-h_T(x))}=z^{\uparrow(\theta-h_T(z))}
  =(x\vee z)^{\uparrow(\theta-h_T(x\vee z))},
 \]
 whereas for $\max\{h_T(x),h_T(z)\}\leq\theta<h_T(x\vee z)$ the
 ancestors of $x$ and of $z$ at height $\theta$ are distinct.
\item If $v,w\in T$ are incomparable, then
 $h_T(v\vee w)>\max\{h_T(v),h_T(w)\}$, and
 $a\vee b=v\vee w$ for all $a\preceq v$ and $b\preceq w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\operatorname{Anc}(x)$ for the set of ancestors of $x$.

(1) By definition, $\operatorname{Anc}(x)$ is the arc from $x$ to $o$ followed by the attached ray when $x\in K$, and the part of the attached ray above $x$ otherwise. In both cases it is a closed subset of $T$, isometric to $[0,\infty)$ through $c\mapsto d_T(x,c)$. Let $x\in K$, so that $H=h_T(x)+d(o,x)$. If $c\in\operatorname{Anc}(x)$ lies on the arc from $x$ to $o$, then $d(o,c)=d(o,x)-d_T(x,c)$; if $c$ is the point of the attached ray with parameter $t$, then $d_T(x,c)=d(o,x)+t$. Hence
\[
 h_T(c)=H-d(o,x)+d_T(x,c)=h_T(x)+d_T(x,c)
 \qquad\text{or}\qquad
 h_T(c)=H+t=h_T(x)+d_T(x,c),
\]
respectively; when $x$ lies on the attached ray the same identity $h_T(c)=h_T(x)+d_T(x,c)$ is immediate. Thus $\operatorname{Anc}(x)$ contains exactly one point at each height $h_T(x)+s$, $s\ge0$, namely the point $x^{\uparrow s}$ at distance $s$ from $x$. For $c=x^{\uparrow s}$, uniqueness of arcs shows that $\operatorname{Anc}(c)$ is the part of $\operatorname{Anc}(x)$ at distance at least $s$ from $x$, so
\[
 \operatorname{Anc}(x^{\uparrow s})=\{x^{\uparrow t}:t\ge s\},\qquad
 (x^{\uparrow s})^{\uparrow t}=x^{\uparrow(s+t)}\quad(s,t\ge0).
\]
The first identity says that $x^{\uparrow s}\preceq x^{\uparrow t}$ if and only if $s\le t$, which is the asserted total order, and two ancestors of $x$ of the same height $h_T(x)+s$ are both equal to $x^{\uparrow s}$.

(2) The set $\operatorname{Anc}(x)\cap\operatorname{Anc}(z)$ is closed, it contains every point of the attached ray of sufficiently large height, and by~(1) and transitivity it contains all ancestors of each of its points. In the parametrization of~(1) it is therefore a closed upper half-line:
\[
 \operatorname{Anc}(x)\cap\operatorname{Anc}(z)=\{x^{\uparrow s}:s\ge s_0\}=\operatorname{Anc}(x^{\uparrow s_0})
 \qquad\text{for some }s_0\ge0 ,
\]
and its first point is $x\vee z=x^{\uparrow s_0}$. Hence $c$ is a common ancestor of $x$ and $z$ if and only if $c\in\operatorname{Anc}(x\vee z)$, that is, $x\vee z\preceq c$. If $\theta\ge h_T(x\vee z)$, the point $(x\vee z)^{\uparrow(\theta-h_T(x\vee z))}$ is an ancestor of $x$ and of $z$ of height $\theta$; by the uniqueness in~(1) it is the ancestor of $x$ at height $\theta$ and the ancestor of $z$ at height $\theta$, which is the displayed identity. If $\max\{h_T(x),h_T(z)\}\le\theta<h_T(x\vee z)$ and the two ancestors at height $\theta$ coincided, their common value $c$ would be a common ancestor with
\[
 h_T(c)=\theta<h_T(x\vee z),
\]
whereas $x\vee z\preceq c$ forces $h_T(c)\ge h_T(x\vee z)$.

(3) The point $v\vee w$ is an ancestor of $v$ and of $w$, so $h_T(v\vee w)\ge\max\{h_T(v),h_T(w)\}$. If $h_T(v\vee w)=h_T(v)$, then $v\vee w$ and $v$ are ancestors of $v$ of the same height, so $v\vee w=v$ by~(1) and $w\preceq v$, contrary to incomparability; the same applies to $w$. Hence the inequality is strict. Let now $a\preceq v$, $b\preceq w$ and $c=a\vee b$. By transitivity $v\vee w$ is a common ancestor of $a$ and $b$, so~(2) gives
\[
 c\preceq v\vee w .
\]
The points $c$ and $v$ are ancestors of $a$, hence comparable by~(1). Suppose $c\prec v$. The points $c$ and $w$ are ancestors of $b$, hence comparable. If $c\preceq w$, then $v$ and $w$ are both ancestors of $c$ and are comparable by~(1); if $w\prec c$, then $w\prec c\prec v$. Both alternatives contradict incomparability, so $v\preceq c$, and by symmetry $w\preceq c$. Thus $c$ is a common ancestor of $v$ and $w$, and~(2) gives
\[
 v\vee w\preceq c .
\]
The two displayed relations and the antisymmetry of the ancestor order give $c=v\vee w$.
\end{proof}

A map $F:T\to G$ is \emph{ancestor preserving} if $x\preceq z$
implies $F(x)\preceq F(z)$. For $\varepsilon\ge0$, an
$\varepsilon$-\emph{interleaving} is a pair of continuous
ancestor-preserving maps $A:T\to G$ and $B:G\to T$ such that
\begin{gather*}
 h_G(Ax)=h_T(x)+\varepsilon,\qquad h_T(By)=h_G(y)+\varepsilon,\\
 BA(x)=x^{\uparrow2\varepsilon},\qquad AB(y)=y^{\uparrow2\varepsilon}
\end{gather*}
for all $x\in T$ and $y\in G$. Their interleaving distance $d_I$ is the infimum of
these parameters. The admissible set is nonempty. To see this, put
$M=\max\{H_T,H_G\}$ and $m=\min\{m_T,m_G\}$, and choose
$e=M-m\geq0$. Send $x\in T$ to the point on the upper ray of $G$
at height $h_T(x)+e$, and send $y\in G$ to the point on the upper
ray of $T$ at height $h_G(y)+e$. These points exist because both
displayed heights are at least $M$. Each map preserves ancestors
and shifts height by $e$. The path-metric calculation in
Lemma~\ref{lem:p2-exact-shift-lipschitz} in the appendix applies verbatim to
\eqref{rt:p2:path-metric}, and makes both maps $1$-Lipschitz.
Each composite lies on the appropriate upper ray at height increased
by $2e$, and hence equals the required ancestor. Thus $d_I$ is finite.

Let $\mu$ and $\nu$ be arbitrary Borel probability measures on
$T$ and $G$, respectively. Their supports are the closed sets of
points every open neighborhood of which has positive measure.
Neither compact support nor any moment condition is assumed.
Put $S=T\times G$, with the sum metric
\[
 d_S((x,y),(z,w))=d_T(x,z)+d_G(y,w)
\]
and its Borel structure. For a Borel map $P$ and a probability
$\varrho$, the pushforward $P_\#\varrho$ is defined by
$(P_\#\varrho)(B)=\varrho(P^{-1}(B))$ for each Borel set $B$ in
the target. A
\emph{coupling} $\pi\in\Pi(\mu,\nu)$ is a Borel probability on
$S$ with first marginal $\mu$ and second marginal $\nu$.
The product measure $\mu\otimes\nu$ shows that this set is nonempty.
Define the kernels and discrepancy by
\begin{gather*}
 U(x,z)=h_T(x\vee z),\qquad V(y,w)=h_G(y\vee w),\\
 \Delta((x,y),(z,w))=|U(x,z)-V(y,w)|.
\end{gather*}
By \eqref{rt:p2:continuous-kernel}, $\Delta$ is finite-valued and
continuous on $S^2$, but it need not be bounded.
For a finite-valued nonnegative nondecreasing function
$\varphi:[0,\infty)\to[0,\infty)$ with $\varphi(0)=0$, set
\begin{equation}
 C_\varphi(\pi)=
 \int_{T\times G}\int_{T\times G}
 \varphi\bigl(\Delta((x,y),(z,w))\bigr)
 \,d\pi(z,w)\,d\pi(x,y)\in[0,+\infty].
 \label{rt:p2:integrated-energy}
\end{equation}
A monotone real function is Borel measurable, so the integrand is
measurable. Its nonnegativity makes the integral well defined,
including when it is infinite. Tonelli's theorem permits the two
integration orders to be interchanged. For the optimizer result
only, the same formula also defines $C_\psi$ for an arbitrary
nonnegative Borel loss $\psi:[0,\infty)\to[0,+\infty]$; the
comparison theorems retain the specified monotonicity, finiteness,
and zero-at-zero assumptions on $\varphi$.

For $0<q<\infty$ write $C_q=C_{t\mapsto t^q}$ and define
\begin{equation}
 \GW_q(T,\mu;G,\nu)
 =\frac12\inf_{\pi\in\Pi(\mu,\nu)}C_q(\pi)^{1/q}.
 \label{rt:p2:borel-gw}
\end{equation}
The convention $(+\infty)^{1/q}=+\infty$ is used.
For a coupling $\pi$, define
\begin{equation}
 \Lambda(\pi)=\mathop{\rm ess\,sup}_{\pi\otimes\pi}\Delta
 =\inf\{u\geq0:(\pi\otimes\pi)(\Delta>u)=0\},
 \qquad\inf\varnothing=+\infty.
 \label{rt:p2:endpoint-functional}
\end{equation}
If $\Lambda(\pi)<\infty$, the set of zero-tail thresholds is nonempty
and upward closed. For every $u>\Lambda(\pi)$ its infimum property
supplies a zero-tail threshold strictly below $u$, so $u$ itself
has zero tail probability. The countable union of the zero-measure
sets $\{\Delta>\Lambda(\pi)+1/n\}$, over positive integers $n$, is
$\{\Delta>\Lambda(\pi)\}$. Therefore $\Delta\leq \Lambda(\pi)$ almost
everywhere with respect to $\pi\otimes\pi$ when $\Lambda(\pi)$ is
finite. If $\Lambda(\pi)=+\infty$, this almost-everywhere inequality is
automatic. Set
\begin{equation}
 \GW_\infty(T,\mu;G,\nu)
 =\frac12\inf_{\pi\in\Pi(\mu,\nu)}\Lambda(\pi).
 \label{rt:p2:borel-gwinfty}
\end{equation}
The essential supremum is used because a Borel coupling need not
assign positive mass to any individual pair of points. The measures
are suppressed in the notation $\GW_q$ only when they are fixed.
For $q<1$, the expression is a distortion functional; no metric
assertion is added.

\section{Optimal couplings without a support restriction}
\label{rt:p2:unbounded-optimizers}

The probabilities are arbitrary Borel measures on the whole trees, so their supports may be unbounded along the upper rays and the kernels are unbounded. This section proves that optimal couplings nevertheless exist, for every power, for the essential supremum and for every lower-semicontinuous loss.

Weak convergence of probability measures means convergence of
integrals of every bounded continuous real function. A metric space
is \emph{Polish} if it is complete and separable. A family of
probability measures is \emph{uniformly tight} if, for every
$t>0$, some compact set has mass at least $1-t$ for
every member of the family. The fixed-marginal compactness argument
below is standard; see the optimal-coupling framework in
\cite[Section~2.3]{chowdhury2019}. We give the details for the
unbounded LCA kernels of Section~\ref{rt:p2:setting}. The three lemmas prove the hypotheses
needed for the direct method, rather than assuming bounded support.
For a real number $a$, its positive part is $a_+=\max\{a,0\}$.
A function $f:Z\to[0,+\infty]$ is lower semicontinuous if
$\{z:f(z)>a\}$ is open for every real $a$.

\begin{lemma}[Weak compactness with fixed marginals]
\label{rt:p2:coupling-compactness}
The spaces \(T,G,S\) are Polish, and \(\Pi(\mu,\nu)\) is weakly
compact. Every sequence of couplings has a weakly convergent
subsequence whose limit is still a coupling.
\end{lemma}
\begin{proof}
\emph{Step 1: height sublevels are compact.} For a real $\theta$ put $T^{(\theta)}=\{x\in T:h_T(x)\le\theta\}$. If $\theta<H_T$, this is a closed subset of $K_T$; if $\theta\ge H_T$, it is $K_T$ together with the closed bounded segment of the upper ray of heights in $[H_T,\theta]$. In both cases it is compact. The same holds for the sublevels $G^{(\theta)}$ of $G$.

\emph{Step 2: $T$ and $G$ are Polish.} For positive integers $n,k$ choose a finite $1/k$-net of $T^{(n)}$. The union of these nets is countable, and it is dense because every point of $T$ lies in some $T^{(n)}$. Let $(x_j)$ be a Cauchy sequence in $T$. Since the height is $1$-Lipschitz,
\[
 |h_T(x_j)-h_T(x_i)|\le d_T(x_j,x_i),
\]
so the heights are bounded and the sequence lies in one compact sublevel $T^{(\theta)}$. A subsequence $(x_{j_i})$ converges to some $x$, and
\[
 d_T(x_j,x)\le d_T(x_j,x_{j_i})+d_T(x_{j_i},x)\longrightarrow0
\]
as $j$ and $i$ tend to infinity, by the Cauchy property and the convergence of the subsequence. Thus $T$ is complete and separable, and so is $G$.

\emph{Step 3: $S$ is Polish.} The product of the two countable dense sets is countable and dense for the sum metric $d_S$. A sequence that is Cauchy for $d_S$ has Cauchy coordinate sequences; each coordinate converges, and the sum of the two coordinate distances to the limits tends to zero.

\emph{Step 4: uniform tightness.} For integers $n$ the compact sets $T^{(n)}$ and $G^{(n)}$ increase to $T$ and $G$, so continuity from below of the probabilities gives \(\mu(T\setminus T^{(n)})\to0\) and \(\nu(G\setminus G^{(n)})\to0\). For every coupling \(\pi\), the union bound and the marginal conditions give
\begin{align*}
 \pi\bigl(S\setminus(T^{(n)}\times G^{(n)})\bigr)
 &\leq \pi\bigl((T\setminus T^{(n)})\times G\bigr)
     +\pi\bigl(T\times (G\setminus G^{(n)})\bigr)\\
 &=\mu(T\setminus T^{(n)})+\nu(G\setminus G^{(n)}).
\end{align*}
The right side does not depend on \(\pi\) and tends to zero, and $T^{(n)}\times G^{(n)}$ is compact. Hence the family \(\Pi(\mu,\nu)\) is uniformly tight on the Polish space \(S\), and Prokhorov's theorem gives its relative weak compactness.

\emph{Step 5: the set of couplings is weakly closed.} Let \(\pi_n\in\Pi(\mu,\nu)\) converge weakly to \(\pi\). For each bounded continuous \(f:T\to\mathbb R\), the function $(x,y)\mapsto f(x)$ is bounded and continuous on $S$, so
\[
 \int_S f(x)\,d\pi(x,y)
 =\lim_n\int_S f(x)\,d\pi_n(x,y)
 =\int_T f\,d\mu.
\]
Let $Q\subset T$ be nonempty and closed. The bounded continuous functions $f_k(x)=(1-kd_T(x,Q))_+$ decrease to $\mathbf1_Q$, because $d_T(x,Q)>0$ for $x\notin Q$. Dominated convergence on both sides of the preceding identity gives
\[
 \pi(Q\times G)=\lim_k\int_S f_k(x)\,d\pi(x,y)=\lim_k\int_T f_k\,d\mu=\mu(Q).
\]
The closed sets are stable under finite intersections and generate the Borel sigma-algebra, so the uniqueness theorem for finite measures that agree on such a class shows that the first marginal of $\pi$ is $\mu$. Bounded continuous functions on \(G\) show in the same way that the second marginal is \(\nu\). Thus $\pi\in\Pi(\mu,\nu)$.

\emph{Step 6: conclusion.} Weak convergence of Borel probabilities on the Polish space $S$ is metrizable. A relatively compact set that is sequentially closed is therefore compact, and every sequence in it has a convergent subsequence with limit in the set.
\end{proof}

\begin{lemma}[Continuity of the independent-pair law]
\label{rt:p2:product-convergence}
If \(\pi_n,\pi\in\Pi(\mu,\nu)\) and \(\pi_n\) converges weakly
to \(\pi\), then \(\pi_n\otimes\pi_n\) converges weakly to
\(\pi\otimes\pi\) on \(S\times S\).
\end{lemma}
\begin{proof}
Fix a bounded continuous function \(F:S\times S\to\mathbb R\),
and write \(M=\sup|F|<\infty\). The case \(M=0\) is immediate.
For \(z\in S\), define
\[
 g_n(z)=\int_S F(z,w)\,d\pi_n(w),\qquad
 g(z)=\int_S F(z,w)\,d\pi(w).
\]
For each fixed \(z\), the function \(F(z,\cdot)\) is bounded
and continuous, so \(g_n(z)\to g(z)\).
Dominated convergence applied to any convergent sequence of
arguments \(z\) proves that \(g\) is continuous.
All \(g_n\) and \(g\) have absolute value at most \(M\).

The convergence \(g_n\to g\) is uniform on each compact set
\(C\subset S\).
To see this, fix a tolerance \(a>0\).
Uniform tightness, proved in Lemma~\ref{rt:p2:coupling-compactness},
supplies a compact \(D\subset S\) with
\(\pi_n(D^c)<a/(12M)\) for all \(n\) and
\(\pi(D^c)<a/(12M)\).
Uniform continuity of \(F\) on \(C\times D\) supplies \(r>0\)
such that
\[
 |F(z,w)-F(z',w)|<a/6
 \quad(z,z'\in C,\ d_S(z,z')<r,\ w\in D).
\]
For such \(z,z'\),
\[
 |g_n(z)-g_n(z')|
 \leq a/6+2M\pi_n(D^c)<a/3.
\]
The same estimate holds for \(g\). Choose finitely many points
\(z_1,\ldots,z_k\in C\) whose radius-\(r\) balls cover \(C\).
Pointwise convergence at these points makes
\(\max_i|g_n(z_i)-g(z_i)|<a/3\) for sufficiently large \(n\).
For any \(z\in C\), choose a covering center \(z_i\); the three-term
triangle inequality gives
\[
 |g_n(z)-g(z)|
 \leq |g_n(z)-g_n(z_i)|+|g_n(z_i)-g(z_i)|+|g(z_i)-g(z)|<a.
\]
This proves uniform convergence on \(C\).

Now fix \(a>0\) again and choose a compact \(C\subset S\) with
\(\sup_n\pi_n(C^c)<a/(4M)\). The preceding uniform convergence
gives, for all sufficiently large \(n\),
\[
 \left|\int_S(g_n-g)\,d\pi_n\right|
 \leq \sup_C|g_n-g|+2M\pi_n(C^c)<a+a/2.
\]
Since \(a\) was arbitrary, this integral tends to zero.
Because \(g\) is bounded continuous, weak convergence also gives
\(\int g\,d\pi_n\to\int g\,d\pi\). Finally Fubini's theorem gives
\[
 \int F\,d(\pi_n\otimes\pi_n)=\int g_n\,d\pi_n
 \longrightarrow\int g\,d\pi=\int F\,d(\pi\otimes\pi).
\]
This is exactly weak convergence of the product probabilities.
\end{proof}

\begin{lemma}[The required Portmanteau inequalities, with proof]
\label{rt:p2:portmanteau}
Suppose \(\varrho_n\) converges weakly to \(\varrho\) on a metric
space \(Z\). For a closed set \(F\subset Z\),
\[
 \limsup_n\varrho_n(F)\leq\varrho(F).
\]
For every nonnegative lower-semicontinuous function
\(f:Z\to[0,+\infty]\),
\[
 \int f\,d\varrho\leq\liminf_n\int f\,d\varrho_n.
\]
\end{lemma}
\begin{proof}
The closed-set assertion is immediate for \(F=\varnothing\).
Otherwise the distance \(d(z,F)\) is continuous, and the
functions \(u_k(z)=(1-kd(z,F))_+\) are bounded continuous.
They decrease pointwise to \(\mathbf1_F\), since \(F\)
is closed. For each \(k\),
\[
 \limsup_n\varrho_n(F)
 \leq\lim_n\int u_k\,d\varrho_n=\int u_k\,d\varrho.
\]
Let \(k\to\infty\) and apply dominated convergence to
obtain the first inequality.

For the function assertion, define
\[
 f_k(z)=\min\left\{k,\inf_{w\in Z}
                      (f(w)+kd(z,w))\right\}.
\]
If \(f\) is identically infinite, this definition gives
the constant function \(k\). Otherwise the infimum is
finite, and the triangle inequality shows that it is
\(k\)-Lipschitz: for \(z,z'\), every value at a trial
point \(w\) changes by at most \(kd(z,z')\); take the
infimum and then reverse \(z,z'\).
Capping by \(k\) preserves that Lipschitz bound.
Thus \(f_k\) is bounded continuous in all cases.
The functions are nonnegative, increase with \(k\),
and satisfy \(f_k(z)\leq f(z)\) by choosing \(w=z\).

To prove \(f_k(z)\uparrow f(z)\), fix
\(0<A<f(z)\). Lower semicontinuity provides
\(r>0\) with \(f(w)>A\) whenever \(d(z,w)<r\).
For \(k\geq\max\{A,A/r\}\), a trial point inside
that ball has \(f(w)+kd(z,w)>A\), and a trial point
outside has \(f(w)+kd(z,w)\geq kr\geq A\).
The infimum and its cap by \(k\) are therefore at least
\(A\). Since this holds for every such \(A\), and the
case \(f(z)=0\) follows from nonnegativity, the
pointwise limit is \(f(z)\), including \(f(z)=+\infty\).
Finally, for each \(k\), weak convergence gives
\[
 \int f_k\,d\varrho
 =\lim_n\int f_k\,d\varrho_n
 \leq\liminf_n\int f\,d\varrho_n.
\]
Take the supremum over \(k\) and use monotone convergence.
This proves the second assertion.
\end{proof}

\begin{lemma}[Optimal couplings without a support restriction]
\label{rt:p2:optimal-couplings}
For every \(q>0\), \(C_q\) attains its infimum on
\(\Pi(\mu,\nu)\). The endpoint functional \(\Lambda\) of \eqref{rt:p2:endpoint-functional} also attains
its infimum.
More generally, \(C_\psi\) attains its infimum for every
nonnegative lower-semicontinuous loss
\(\psi:[0,\infty)\to[0,+\infty]\), without requiring monotonicity.
These are assertions in \([0,+\infty]\). If a finite-energy
coupling exists, the corresponding optimizer has finite energy.
No assertion of attainment is made for an arbitrary discontinuous
monotone loss without lower semicontinuity.
\end{lemma}
\begin{proof}
For \(q>0\), the function \(\Delta^q\) is nonnegative and
continuous. For every integer \(k\geq1\), its truncation
\(\min\{\Delta^q,k\}\) is bounded continuous. If \(\pi_n\to\pi\)
weakly, Lemma~\ref{rt:p2:product-convergence} gives
\[
 \int\min\{\Delta^q,k\}\,d(\pi\otimes\pi)
 =\lim_n\int\min\{\Delta^q,k\}\,d(\pi_n\otimes\pi_n)
 \leq\liminf_n C_q(\pi_n).
\]
Take the supremum over \(k\) and use monotone convergence to
obtain \(C_q(\pi)\leq\liminf_n C_q(\pi_n)\).
For a general lower-semicontinuous nonnegative \(\psi\),
the function \(\psi\circ\Delta\) is lower semicontinuous.
The nonnegative-function inequality of Lemma~\ref{rt:p2:portmanteau},
applied after Lemma~\ref{rt:p2:product-convergence}, gives the
same lower-semicontinuity conclusion for \(C_\psi\).

Here is the endpoint argument, including the infinite case.
If \(\Lambda(\pi')<\infty\) for a coupling \(\pi'\), every threshold
strictly greater than \(\Lambda(\pi')\) has zero tail probability:
the set of zero-tail thresholds is nonempty and upward closed,
and its infimum is \(\Lambda(\pi')\).
The countable union
\[
 \{\Delta>\Lambda(\pi')\}
 =\bigcup_{k\geq1}\{\Delta>\Lambda(\pi')+1/k\}
\]
therefore has \(\pi'\otimes\pi'\)-measure zero.

Suppose \(\pi_n\to\pi\) weakly and put
\(\ell=\liminf_n\Lambda(\pi_n)\).
If \(\ell=+\infty\), the inequality
\(\Lambda(\pi)\leq\ell\) holds automatically.
If \(\ell<\infty\), pass to a subsequence with
\(\Lambda(\pi_n)\to\ell\).
For any \(a>0\), eventually \(\Lambda(\pi_n)\leq\ell+a\).
The closed set
\[
 F_a=\{(\xi,\zeta):\Delta(\xi,\zeta)\leq\ell+a\}
\]
then has \(\pi_n\otimes\pi_n\)-measure one.
The closed-set inequality of Lemma~\ref{rt:p2:portmanteau} gives
\((\pi\otimes\pi)(F_a)\geq1\), hence equality.
Intersecting the sets \(F_{1/k}\), and using continuity from
above of a probability, gives
\((\pi\otimes\pi)(\Delta\leq\ell)=1\).
Thus \(\Lambda(\pi)\leq\ell\), proving lower semicontinuity of \(\Lambda\).

For any of these lower-semicontinuous nonnegative functionals,
if the infimum is infinite, every coupling is a minimizer.
If the infimum is finite, choose a minimizing sequence,
extract a convergent subsequence by
Lemma~\ref{rt:p2:coupling-compactness}, and apply lower
semicontinuity. The limit has value at most the infimum and
therefore exactly equal to it. Since $t\mapsto t^{1/q}$ is increasing
on $[0,+\infty]$, a minimizer of $C_q$ is also a minimizer of
$C_q^{1/q}$. Multiplication by $1/2$ does not change any minimizer.
Thus the infima defining both $\GW_q$ and $\GW_\infty$ are attained.
If at least one finite-energy coupling exists, the infimum is finite,
proving the last claim.
\end{proof}

\begin{proposition}[A sufficient moment condition, with an explicit bound]
\label{rt:p2:moment-bound}
Define the upper-ray excesses
\[
 a_T(x)=(h_T(x)-H_T)_+,\qquad a_G(y)=(h_G(y)-H_G)_+,
\]
and put \(c_0=\max\{0,H_T-m_G,H_G-m_T\}\).
For every coupling \(\pi\) and every \(q>0\),
\[
 C_q(\pi)\leq
 5^{(q-1)_+}\left(c_0^q+
              2\int_T a_T^q\,d\mu+
              2\int_G a_G^q\,d\nu\right).
\]
In particular finite \(q\)-moments of these two excesses make
every coupling have finite \(q\)-energy and make \(\GW_q\) finite.
The moment assumption is sufficient, not necessary.
\end{proposition}
\begin{proof}
If both \(x,z\) lie in the core, then \(U(x,z)\leq H_T\).
If at least one lies above the core, their least common ancestor
has height \(\max\{h_T(x),h_T(z)\}\).
In both cases,
\[
 m_T\leq U(x,z)\leq H_T+a_T(x)+a_T(z).
\]
The identical reasoning gives
\[
 m_G\leq V(y,w)\leq H_G+a_G(y)+a_G(w).
\]
Consequently
\[
 U-V\leq c_0+a_T(x)+a_T(z),\qquad
 V-U\leq c_0+a_G(y)+a_G(w),
\]
and hence
\[
 \Delta\leq c_0+a_T(x)+a_T(z)+a_G(y)+a_G(w).
\]
For nonnegative \(b_1,\ldots,b_5\),
\[
 (b_1+\cdots+b_5)^q
 \leq5^{(q-1)_+}\sum_{i=1}^5b_i^q.
\]
For \(q\geq1\), this is Jensen's inequality for the convex
function \(t^q\), applied to five equally weighted numbers.
For \(0<q<1\), the two-term inequality
\((a+b)^q\leq a^q+b^q\) follows, for \(a>0\), by scaling
and observing that
\((1+t)^q-1-t^q\) has nonpositive derivative for \(t>0\)
and limit zero at \(t=0\); the case \(a=0\) is immediate.
Iteration proves the five-term assertion. The case \(q=1\)
is equality.
Apply this bound to the preceding discrepancy inequality and
integrate with respect to \(\pi\otimes\pi\).
The two source terms integrate to
\(2\int a_T^q\,d\mu\), and the two target terms integrate to
\(2\int a_G^q\,d\nu\), by the marginal identities.
This proves the displayed energy bound.
To see explicitly why moments are not necessary, take
$T=G=[0,\infty)$, with height $h(r)=r$ and singleton core at $0$.
For the chosen $q>0$, let $\mu=\nu$ have density
$q(1+r)^{-q-1}$ with respect to Lebesgue measure $dr$.
It is a probability because its integral on $[0,R]$ is
$1-(1+R)^{-q}$, which tends to $1$. For $r\geq1$,
\[
 r^q q(1+r)^{-q-1}\geq q2^{-q-1}/r.
\]
The integral of the right side over $[1,\infty)$ diverges, so
both excess moments are infinite. The diagonal coupling
$(r\mapsto(r,r))_\#\mu$ has marginals $\mu,\nu$, and every pair
of its points has identical source and target LCA heights.
Consequently $\Delta=0$ almost surely, $C_q=0$, and $\GW_q=0$.
\end{proof}

\section{Finite leaves with arbitrary interior measures}
\label{rt:p2:borel-leaves}

We first extend the finite leaf-mass comparison of~\cite{compII} to Borel measures. The trees are still finite, so their leaves can carry atoms, but the remaining mass can be spread arbitrarily over edges and rays.

In the next theorem $T,G$ are finite geometric merge trees with
upper rays, in the sense of Appendix~\ref{sec:p3-finite-tools}, but the measures can
assign arbitrary Borel mass to edge points and to their upper rays.
No compact-support assumption is imposed.

\begin{theorem}[Borel version of the leaf-mass comparison]
\label{rt:p2:borel-leaf-comparison}
Suppose that every leaf of $T$ has positive $\mu$-mass and every
leaf of $G$ has positive $\nu$-mass. Let
\[
 \eta=\min\bigl(\{\mu(\{a\}):a\in L(T)\}
                  \cup\{\nu(\{b\}):b\in L(G)\}\bigr)>0.
\]
Here $L(T)$ and $L(G)$ denote the finite nonempty leaf sets.
For every coupling $\pi\in\Pi(\mu,\nu)$ and every loss $\varphi$
specified above, there is a finite relation
$R\subseteq\supp\pi$ covering all the leaves such that
\begin{equation}
 d_I(T,G)\leq\rho(R),\qquad
 \eta^2\varphi(\rho(R))\leq C_\varphi(\pi),
 \label{rt:p2:borel-relation}
\end{equation}
where
\[
 \rho(R)=\max_{(x,y),(z,w)\in R}|U(x,z)-V(y,w)|.
\]
In particular $\eta^2\varphi(d_I(T,G))\leq C_\varphi(\pi)$.
\end{theorem}
\begin{proof}
First note that $\pi(\supp\pi)=1$. Indeed, the separable metric
space $S=T\times G$ has a countable open base. Every point outside
the support lies in a zero-measure open neighborhood and hence in
a zero-measure member of this base. The support complement is
therefore a countable union of zero-measure sets.

If $C_\varphi(\pi)=+\infty$, each source leaf slice
$\{a\}\times G$ has positive measure and consequently intersects
$\supp\pi$. Choose one pair in this intersection for each source
leaf. Also choose one pair in $(T\times\{b\})\cap\supp\pi$ for
each target leaf. These finitely many pairs form a finite
leaf-covering relation $R$. All its coordinates lie in some
enlarged compact cores, so Lemma~\ref{lem:p2-relation-interleaving}
applies and gives $d_I\leq\rho(R)$. The number $\rho(R)$ is finite,
being a maximum of finitely many finite discrepancies, and the
energy inequality holds because its right side is infinite.
This proves the theorem in that case.

Assume henceforth that $C_\varphi(\pi)<\infty$.
For every $(x,y)\in T\times G$ define its profile by
\[
 \mathfrak a_\pi(x,y)=\int_{T\times G}
       \varphi(|U(x,z)-V(y,w)|)\,d\pi(z,w).
\]
The integrand $(x,y,z,w)\mapsto\varphi(|U(x,z)-V(y,w)|)$ is a
nonnegative Borel function on $(T\times G)^2$: the kernels are
continuous by \eqref{rt:p2:continuous-kernel}, and the nondecreasing
function $\varphi$ is Borel. Since $\pi$ is a finite measure,
Tonelli's theorem shows that $\mathfrak a_\pi$, the integral of this
function in the variable $(z,w)$, is a nonnegative, possibly infinite
Borel function of $(x,y)$, and that
\begin{equation}
 \int \mathfrak a_\pi\,d\pi=C_\varphi(\pi).
 \label{rt:p2:profile-integral}
\end{equation}
In particular the profile is finite $\pi$-almost everywhere.
All following pointwise inequalities remain valid at exceptional
points with infinite profile.
We first establish the integral versions of both profile estimates.
Fix $(x,y),(x',y')$ and put $u=U(x,x')$ and $v=V(y,y')$.
If $u\geq v$, choose a target leaf $b\preceq y$. Then
$V(y,b)=h_G(y)\leq v$ and $V(y',b)\leq v$; the second inequality
holds because $y\vee y'$ is a common ancestor of $b$ and $y'$, so
that $y'\vee b\preceq y'\vee y$ by Lemma~\ref{lem:p3-common-height}. For every $z$,
the LCA inequality gives $\max\{U(x,z),U(x',z)\}\geq u$.
At least one of the two corresponding absolute discrepancies is
therefore at least $u-v$. Monotonicity and nonnegativity give
\[
 \varphi(|U(x,z)-V(y,b)|)+
 \varphi(|U(x',z)-V(y',b)|)\geq\varphi(u-v).
\]
Integrate this inequality over the slice $T\times\{b\}$ with
respect to $\pi$. The slice has mass $\nu(\{b\})\geq\eta$.
The two integrated terms are at most the two full profiles, so
\[
 \eta\varphi(u-v)\leq \mathfrak a_\pi(x,y)+\mathfrak a_\pi(x',y').
\]
If $v\geq u$, choose a source leaf $a\preceq x$. Then
$U(x,a),U(x',a)\leq u$, by the same argument with $x\vee x'$ as a
common ancestor of $a$ and $x'$, whereas for every $w$ at least one of
$V(y,w),V(y',w)$ is at least $v$. Integrating the resulting
inequality over $\{a\}\times G$, whose mass is
$\mu(\{a\})\geq\eta$, proves
\begin{equation}
 \eta\varphi(|U(x,x')-V(y,y')|)
 \leq \mathfrak a_\pi(x,y)+\mathfrak a_\pi(x',y').
 \label{rt:p2:borel-two-profile}
\end{equation}
Both arguments are valid when $u=v$, since $\varphi(0)=0$.

For a repeated pair, a stronger estimate is needed. If
$h_T(x)\geq h_G(y)$, take $b\preceq y$ as above. For every $z$,
$U(x,z)\geq h_T(x)$ and $V(y,b)=h_G(y)$. Integration over
$T\times\{b\}$ yields
$\mathfrak a_\pi(x,y)\geq\eta\varphi(h_T(x)-h_G(y))$. If
$h_G(y)\geq h_T(x)$, a source leaf $a\preceq x$ instead gives
$U(x,a)=h_T(x)$ and $V(y,w)\geq h_G(y)$ for every $w$;
integration over $\{a\}\times G$ proves the reverse-sign case.
Thus
\begin{equation}
 \eta\varphi(|h_T(x)-h_G(y)|)\leq \mathfrak a_\pi(x,y).
 \label{rt:p2:borel-diagonal-profile}
\end{equation}

Partition $T$ into its singleton leaves and their complement;
discard the complement if it is empty. Partition $G$ in the
same way. Denote these finite Borel partitions by
$\mathcal P_T$ and $\mathcal P_G$. The singleton-leaf categories
are designated as required vertices in a finite bipartite graph.
For every cell $E=P\times Q$ with $P\in\mathcal P_T$,
$Q\in\mathcal P_G$ and weight $w_E:=\pi(E)>0$, insert the edge
$(P,Q)$ and give it the averaged profile as cost:
\[
 \bar{\mathfrak a}_E=\frac1{w_E}\int_E\mathfrak a_\pi\,d\pi.
\]
All these numbers are finite and nonnegative, because each cell
integral is bounded by the finite total energy. The total edge weight
incident to the category $\{a\}$ is $\mu(\{a\})\geq\eta$,
and the corresponding target sum is $\nu(\{b\})\geq\eta$.

For each positive cell choose a point
$\xi_E=(x_E,y_E)\in E\cap\supp\pi$ with $\mathfrak a_\pi(\xi_E)\leq \bar{\mathfrak a}_E$.
Here is the exact justification for this selection, which does not
use continuity of the loss. The separable metric space
$T\times G$ has a countable base by Lemma~\ref{rt:p2:coupling-compactness}. Its support complement is
a union of zero-measure basic open sets and therefore has measure
zero. Hence $\pi(E\cap\supp\pi)=w_E$. If $\mathfrak a_\pi>\bar{\mathfrak a}_E$ at every point
of this set, then the union of the sets
$E\cap\supp\pi\cap\{\mathfrak a_\pi-\bar{\mathfrak a}_E\geq1/n\}$ over positive integers $n$,
which are Borel because $\mathfrak a_\pi$ is a Borel function,
is $E\cap\supp\pi$ and has measure $w_E>0$.
At least one of those sets, say the one with index $n_0$, has positive
measure. Since the integrand is positive on $E\cap\supp\pi$ and the
complement of $\supp\pi$ is null, integrating
$\mathfrak a_\pi-\bar{\mathfrak a}_E$ over $E$ would give at least $n_0^{-1}$
times that positive measure,
contradicting
$\int_E(\mathfrak a_\pi-\bar{\mathfrak a}_E)\,d\pi=0$, which is the definition
of $\bar{\mathfrak a}_E$. Thus the requested point exists.
There are only finitely many cells, so all choices can be made
one cell at a time.

Apply Lemma~\ref{lem:p2-edge-cover} to this finite graph, with the
weights $w_E$ and the costs $\bar{\mathfrak a}_E$. It gives
a set $\mathcal E_0$ of edges covering the singleton-leaf categories
and satisfying
\[
 \sum_{E\in\mathcal E_0}\bar{\mathfrak a}_E
 \leq\eta^{-1}\sum_Ew_E\bar{\mathfrak a}_E
 =\eta^{-1}C_\varphi(\pi);
\]
the last equality holds because $w_E\bar{\mathfrak a}_E=\int_E\mathfrak a_\pi\,d\pi$,
the cells partition $T\times G$ up to the null cells, and
\eqref{rt:p2:profile-integral} holds.
Let $R=\{\xi_E:E\in\mathcal E_0\}$. It covers every source and
target leaf. Its points are distinct because the partition cells
are disjoint, and, since $\mathfrak a_\pi(\xi_E)\leq\bar{\mathfrak a}_E$ for each selected cell,
\begin{equation}
 \sum_{\xi\in R}\mathfrak a_\pi(\xi)\leq\eta^{-1}C_\varphi(\pi).
 \label{rt:p2:borel-budget}
\end{equation}
For two distinct points $\xi,\zeta$ of $R$, their two profiles are distinct
summands of this nonnegative sum, so
$\mathfrak a_\pi(\xi)+\mathfrak a_\pi(\zeta)\leq\eta^{-1}C_\varphi(\pi)$.
Apply
\eqref{rt:p2:borel-two-profile} and multiply by $\eta$. For a repeated point $\xi=(x,y)$, the kernels take the diagonal values
$U(x,x)=h_T(x)$ and $V(y,y)=h_G(y)$; apply
\eqref{rt:p2:borel-diagonal-profile} and then the same budget,
without counting that profile twice. Both cases give
\[
 \eta^2\varphi(|U(x,z)-V(y,w)|)\leq C_\varphi(\pi)
 \quad((x,y),(z,w)\in R).
\]
The finite nonempty set $R\times R$ contains a maximizer of the
discrepancy, so the second assertion of
\eqref{rt:p2:borel-relation} follows. Treat the finitely many
coordinates occurring in $R$ as geometric labels and apply
Lemma~\ref{lem:p2-relation-interleaving}. Its proof uses only leaf
coverage and the displayed pointwise discrepancy bound, so it
constructs a $\rho(R)$-interleaving. This proves the first assertion.
Finally monotonicity of $\varphi$ gives the claimed estimate at
$d_I(T,G)$.
\end{proof}

\begin{corollary}[Borel power and endpoint comparisons]
\label{rt:p2:borel-leaf-powers}
Under the assumptions of Theorem~\ref{rt:p2:borel-leaf-comparison},
\begin{gather*}
 d_I(T,G)\leq2\eta^{-2/q}\GW_q(T,\mu;G,\nu)
 \quad(0<q<\infty),\\
 d_I(T,G)\leq2\GW_\infty(T,\mu;G,\nu).
\end{gather*}
\end{corollary}
\begin{proof}
For finite $q$, apply the theorem to $\varphi(t)=t^q$, take the
positive $q$th root, divide by $\eta^{2/q}$, and take the infimum
over couplings. For the endpoint, fix a coupling and put $\lambda_\pi=\Lambda(\pi)$.
If $\lambda_\pi=+\infty$, then $d_I\leq \lambda_\pi$ is immediate. Suppose $\lambda_\pi<\infty$.
Then
the set of thresholds having zero tail probability is nonempty and
upward closed. Since its infimum is $\lambda_\pi$, every number strictly
larger than $\lambda_\pi$ has zero tail probability. Consequently
$(\pi\otimes\pi)(\Delta>\lambda_\pi)=0$: the sets
$\{\Delta>\lambda_\pi+1/n\}$ all have measure zero, and their union is
$\{\Delta>\lambda_\pi\}$. The admissible loss
$\varphi(t)=\mathbf1_{\{t>\lambda_\pi\}}$ has energy zero. The theorem
therefore gives $\eta^2\mathbf1_{\{d_I(T,G)>\lambda_\pi\}}=0$, whence
$d_I(T,G)\leq \lambda_\pi$. Taking the infimum over couplings proves the
endpoint comparison. This argument also covers $\lambda_\pi=0$.
\end{proof}

\section{Length erasure and the sharp lifting bound}
\label{rt:p2:erasure}

Length erasure at scale $s$ removes from a compact-core tree every point that does not have a descendant at least $s$ below it. It turns a tree with infinitely many leaves into a finite merge tree and moves every point upward by at most $s$. This section proves its basic properties and the sharp bound for how much it can decrease the interleaving distance.

Return to a possibly infinitely branching compact core $K_T$ with
upper ray. Fix a real scale $s>0$ and define
\begin{equation}
 T_s=\{x\in T:\text{there is }z\preceq x
                   \text{ with }h_T(x)-h_T(z)\geq s\}.
 \label{rt:p2:erased-tree}
\end{equation}
The inherited height function
and metric are used on $T_s$.

\begin{lemma}[Finite erasure and projection]
\label{rt:p2:erasure-geometry}
For every $s>0$ the set $T_s$ is an ancestor-closed finite geometric
merge tree with an upper ray and a finite nonempty leaf set $L(T_s)$.
Every $x\in T$ has a first ancestor in $T_s$, denoted $P_s^T(x)$.
This projection is $1$-Lipschitz, preserves ancestors and LCAs, and
satisfies
\begin{equation}
 0\leq h_T(P_s^T(x))-h_T(x)\leq s,
 \qquad
 P_s^T(x\vee z)=P_s^T(x)\vee P_s^T(z).
 \label{rt:p2:projection-properties}
\end{equation}
For every leaf $v\in L(T_s)$, the descendant set
$T_{\preceq v}=\{x\in T:x\preceq v\}$ satisfies
\begin{equation}
 (P_s^T)^{-1}(\{v\})=T_{\preceq v}.
 \label{rt:p2:leaf-fiber}
\end{equation}
The same notation $G_{\preceq w}$ is used for descendant sets in $G$.
\end{lemma}
\begin{proof}
Call $z$ a \emph{witness} for $x$ if $z\preceq x$ and $h_T(x)-h_T(z)\ge s$; thus $T_s$ is the set of points that have a witness.

\emph{Step 1: $T_s$ is ancestor closed and nonempty, and witnesses can be chosen in $K_T$.} If $z$ is a witness for $x$ and $x\preceq x'$, then $z\preceq x'$ and
\[
 h_T(x')-h_T(z)\ge h_T(x)-h_T(z)\ge s ,
\]
so $z$ is a witness for $x'$. Let $z_0\in K_T$ with $h_T(z_0)=m_T$. Every point of the upper ray of height $\theta\ge\max\{H_T,m_T+s\}$ is an ancestor of $z_0$ with $\theta-h_T(z_0)\ge s$, so it lies in $T_s$. If a witness $z$ for $x$ lies on the upper ray outside $K_T$, then $o\preceq z$ and $h_T(o)=H_T\le h_T(z)$, so
\[
 h_T(x)-h_T(o)\ge h_T(x)-h_T(z)\ge s ,
\]
and $o\in K_T$ is also a witness for $x$.

\emph{Step 2: $T_s$ is closed.} Let $x_n\in T_s$ converge to $x$, with witnesses $z_n\in K_T$. By compactness a subsequence of $(z_n)$ converges to some $z\in K_T$. The ancestor relation is closed, so $z\preceq x$, and by continuity of the height, along that subsequence,
\[
 h_T(x)-h_T(z)=\lim_n\bigl(h_T(x_n)-h_T(z_n)\bigr)\ge s .
\]
Hence $x\in T_s$.

\emph{Step 3: every point of $T_s$ has a descendant leaf of $T_s$.} Let $o_s$ be the point of the upper ray at height $H_s=\max\{H_T,m_T+s\}$. It belongs to $T_s$ by Step~1 and is an ancestor of every point of height at most $H_s$. The set $K_s=T_s\cap\{h_T\le H_s\}$ is a closed subset of the compact tree obtained by adjoining the segment $[o,o_s]$ to $K_T$, hence compact. For $x\in T_s$ the set $\{y\in K_s:y\preceq x\}$ is nonempty, since it contains $x$ or $o_s$, and compact, since the ancestor relation is closed. Let $y$ be a point of minimum height in it. If some $y'\in T_s$ were a descendant of $y$ other than $y$, then $y'\preceq x$ and $h_T(y')<h_T(y)\le H_s$, so $y'$ would belong to the same set and contradict the minimality of $y$. Thus $y$ is a leaf of $T_s$ below $x$.

\emph{Step 4: $T_s$ has finitely many leaves and is a finite geometric tree.} Let $v\ne w$ be leaves of $T_s$, with witnesses $z_v,z_w\in K_T$. A leaf of $T_s$ has no descendant in $T_s$ other than itself, so $v$ and $w$ are incomparable. Part~(3) of Lemma~\ref{lem:p3-common-height}, applied to $z_v\preceq v$ and $z_w\preceq w$, gives $z_v\vee z_w=v\vee w$ and $h_T(v\vee w)\ge\max\{h_T(v),h_T(w)\}$. By the path-metric formula,
\begin{align*}
 d_T(z_v,z_w)
 &=2h_T(v\vee w)-h_T(z_v)-h_T(z_w)\\
 &\geq(h_T(v)-h_T(z_v))+(h_T(w)-h_T(z_w))
 \geq2s.
\end{align*}
Cover the compact set $K_T$ by finitely many open balls of radius $s/2$. Two points of one ball are at distance less than $s$, so each ball contains the witness of at most one leaf, and $T_s$ has at most as many leaves as there are balls. By Step~3 every point of $K_s$ lies on the segment $[v,o_s]$ for some leaf $v$, so
\[
 K_s=\bigcup_{v\in L(T_s)}[v,o_s]
\]
is a finite union of segments ending at $o_s$. By Lemma~\ref{lem:p3-common-height}(2) the segments $[v,o_s]$ and $[w,o_s]$ meet exactly in $[v\vee w,o_s]$. Subdividing at the finitely many points $v\vee w$ exhibits $K_s$ as a finite geometric tree, and $T_s$ is this tree together with the part of the upper ray above $o_s$.

\emph{Step 5: the projection and its height bound.} Fix $x\in T$. The set of $t\ge0$ with $x^{\uparrow t}\in T_s$ contains $s$, because $x$ is a witness for $x^{\uparrow s}$; it is upward closed, because $T_s$ is ancestor closed; and it is closed, because $T_s$ is closed and $t\mapsto x^{\uparrow t}$ is an isometric embedding. Hence it is a half-line $[\operatorname{lift}_s(x),\infty)$ with $0\le\operatorname{lift}_s(x)\le s$, and the first ancestor of $x$ in $T_s$ exists, is unique, and satisfies
\[
 P_s^T(x)=x^{\uparrow\operatorname{lift}_s(x)},\qquad
 h_T\bigl(P_s^T(x)\bigr)-h_T(x)=\operatorname{lift}_s(x)\in[0,s].
\]
This is the height bound in \eqref{rt:p2:projection-properties}. If $x\in T_s$, then $\operatorname{lift}_s(x)=0$ and $P_s^T(x)=x$.

\emph{Step 6: the projection preserves ancestors.} Let $x\preceq z$, so that $z=x^{\uparrow r}$ with $r=h_T(z)-h_T(x)$. By Lemma~\ref{lem:p3-common-height}(1), $z^{\uparrow t}=x^{\uparrow(r+t)}$, so $z^{\uparrow t}\in T_s$ if and only if $r+t\ge\operatorname{lift}_s(x)$. Therefore $\operatorname{lift}_s(z)=(\operatorname{lift}_s(x)-r)_+$ and
\[
 P_s^T(z)=x^{\uparrow(r+\operatorname{lift}_s(z))}=x^{\uparrow\max\{\operatorname{lift}_s(x),\,r\}}
 \succeq x^{\uparrow\operatorname{lift}_s(x)}=P_s^T(x),
\]
with $P_s^T(z)=P_s^T(x)$ whenever $r\le\operatorname{lift}_s(x)$, that is, whenever $z\preceq P_s^T(x)$.

\emph{Step 7: the projection preserves least common ancestors.} Put $c=x\vee z$ and $c'=P_s^T(x)\vee P_s^T(z)$. By Step~6, $P_s^T(c)$ is a common ancestor of $P_s^T(x)$ and $P_s^T(z)$, so $c'\preceq P_s^T(c)$ by Lemma~\ref{lem:p3-common-height}(2). Conversely, $c'$ is a common ancestor of $x$ and $z$, hence an ancestor of $c$, and $c'\in T_s$ because it is an ancestor of $P_s^T(x)\in T_s$. Since $P_s^T(c)$ is the first ancestor of $c$ in $T_s$, this gives $P_s^T(c)\preceq c'$. Hence
\[
 P_s^T(x\vee z)=P_s^T(c)=c'=P_s^T(x)\vee P_s^T(z).
\]

\emph{Step 8: the projection is $1$-Lipschitz.} By Step~7 and the path-metric formula,
\[
 d_T\bigl(P_s^T(x),P_s^T(z)\bigr)=2h_T\bigl(P_s^T(c)\bigr)-h_T\bigl(P_s^T(x)\bigr)-h_T\bigl(P_s^T(z)\bigr).
\]
If $c\in T_s$, then $P_s^T(c)=c$, and since the projection does not lower heights,
\begin{align*}
 d_T(P_s^T(x),P_s^T(z))
 &=2h_T(c)-h_T(P_s^T(x))-h_T(P_s^T(z))\\
 &\leq2h_T(c)-h_T(x)-h_T(z)=d_T(x,z).
\end{align*}
If $c\notin T_s$, write $c=x^{\uparrow r}$; then $r<\operatorname{lift}_s(x)$, and Step~6 gives $P_s^T(c)=P_s^T(x)$. In the same way $P_s^T(c)=P_s^T(z)$, so the projected distance is $0\le d_T(x,z)$. Thus the projection is $1$-Lipschitz, hence continuous and Borel measurable.

\emph{Step 9: the fibers over leaves.} If $P_s^T(x)=v$, then $x\preceq v$. Conversely, let $x\preceq v$, where $v$ is a leaf of $T_s$. Step~6 gives $P_s^T(x)\preceq P_s^T(v)=v$, and $P_s^T(x)\in T_s$. A leaf of $T_s$ has no descendant in $T_s$ other than itself, so $P_s^T(x)=v$. This proves \eqref{rt:p2:leaf-fiber}.
\end{proof}

\begin{lemma}[Sharp lifting bound for common length erasure]
\label{rt:p2:erasure-lift}
For two compact-core real merge trees and every $s>0$,
\begin{equation}
 0\leq d_I(T,G)-d_I(T_s,G_s)\leq\frac{s}{2}.
 \label{rt:p2:erasure-interleaving}
\end{equation}
The coefficient $1/2$ of $s$ cannot be decreased uniformly.
\end{lemma}
\begin{proof}
\textbf{Restriction gives the lower inequality.}\quad
Let $(A,B)$ be an $e$-interleaving of $T$ and $G$.
The forward map sends $T_s$ into $G_s$. Indeed, if $z\preceq x$
witnesses $x\in T_s$, its forward images preserve the ancestor
relation and have the same height difference:
\[
 h_G(A(x))-h_G(A(z))=h_T(x)-h_T(z)\geq s.
\]
Thus $A(z)$ witnesses $A(x)\in G_s$. The backward map sends
$G_s$ into $T_s$ by the identical equality with $B$ and the
height functions interchanged. The restricted maps are still
continuous, ancestor preserving and of exact height shift $e$.
Both return identities restrict: for $x\in T_s$ the point
$B(A(x))=x^{\uparrow2e}$ is an ancestor of $x$ and therefore lies in
the ancestor-closed set $T_s$, where it is again the ancestor of $x$
at height $h_T(x)+2e$; the same holds in $G_s$.
Hence every original $e$-interleaving restricts to an
$e$-interleaving of the erasures. Taking infima gives
$d_I(T_s,G_s)\leq d_I(T,G)$.

\textbf{Deepest representatives of erased leaves.}\quad
Enumerate the finite nonempty leaf sets of the erased trees as
$L(T_s)=\{v_1,\ldots,v_n\}$ and
$L(G_s)=\{w_1,\ldots,w_m\}$. Put
\[
 u_i=h_T(v_i),\quad t_j=h_G(w_j),\quad
 U^s_{ik}=h_T(v_i\vee v_k),\quad
 V^s_{j\ell}=h_G(w_j\vee w_\ell).
\]
The set of points of the compact core below $v_i$ is nonempty
and compact. Choose a point $a_i$ of minimum height in that set.
It is an original leaf: a strict descendant would lie in the
same set and have smaller height. The erasure definition gives
$u_i-h_T(a_i)\geq s$. Equality must hold. Otherwise choose a
point $v'$ strictly between $a_i$ and $v_i$ with
$h_T(v')-h_T(a_i)\geq s$. Such a point exists if the displayed
inequality is strict, by the real-interval parametrization of
the ancestral segment. It would be a point of $T_s$ strictly
below its leaf $v_i$, a contradiction. Thus
\[
 h_T(a_i)=u_i-s,\qquad P_s^T(a_i)=v_i.
\]
The projection equality follows also from the leaf-fiber identity.
Construct original target leaves $b_j$ in exactly the same way,
by minimizing height below $w_j$. The same strict-descendant
contradiction gives
\[
 h_G(b_j)=t_j-s,\qquad P_s^G(b_j)=w_j.
\]

Define the matrices of their original LCA heights by
$\overline U_{ik}=h_T(a_i\vee a_k)$ and
$\overline V_{j\ell}=h_G(b_j\vee b_\ell)$. For $i\ne k$ the
erased leaves $v_i,v_k$ are incomparable, and $a_i\preceq v_i$,
$a_k\preceq v_k$; Lemma~\ref{lem:p3-common-height}(3) gives
$a_i\vee a_k=v_i\vee v_k$. A repeated representative has itself as
LCA, so $\overline U_{ii}=h_T(a_i)=u_i-s$. The target matrices are
treated identically. Hence
\begin{equation}
 \overline U_{ik}=\begin{cases}U^s_{ik},&i\ne k,\\u_i-s,&i=k,
 \end{cases}\qquad
 \overline V_{j\ell}=\begin{cases}V^s_{j\ell},&j\ne\ell,\\t_j-s,&j=\ell.
 \end{cases}
 \label{rt:p2:canonical-erasure-matrices}
\end{equation}

\textbf{Assigning every original leaf to a representative.}\quad
Every original point has a descendant original leaf. Indeed, the
core points below it form a nonempty compact set, and a
minimum-height point in this set has no strict descendant.
The original leaf sets may be infinite; denote them by
$\mathcal L_T$ and $\mathcal L_G$.
For $x\in\mathcal L_T$, let $i(x)$ be the smallest index $i$
such that $v_i\preceq P_s^T(x)$. Such an index exists because
every point of $T_s$ has a descendant erased leaf. This
deterministic rule depends only on $P_s^T(x)$, and
$i(a_i)=i$, since the only erased leaf below $v_i$ is $v_i$.
Similarly let $j(y)$ be the smallest index of an erased target
leaf below $P_s^G(y)$; then $j(b_j)=j$.

The projection height bound yields, for every original source leaf,
\begin{equation}
 \begin{gathered}
 h_T(a_{i(x)})
 =u_{i(x)}-s
 \leq h_T(P_s^T(x))-s\leq h_T(x),\\
 h_T(x\vee a_{i(x)})\leq h_T(P_s^T(x))\leq h_T(x)+s.
 \end{gathered}
 \label{rt:p2:canonical-leaf-height}
\end{equation}
For two original leaves $x,z$, we also have the height inequality
\begin{equation}
 \overline U_{i(x),i(z)}\leq h_T(x\vee z).
 \label{rt:p2:canonical-lca-height}
\end{equation}
To prove it, put $c=x\vee z$. If $c\in T_s$, ancestor
preservation of the projection gives
$P_s^T(x),P_s^T(z)\preceq P_s^T(c)=c$; the chosen
representatives satisfy $a_{i(x)}\preceq v_{i(x)}\preceq P_s^T(x)$
and $a_{i(z)}\preceq v_{i(z)}\preceq P_s^T(z)$, so both lie below $c$,
and $c$ is a common ancestor of them. Hence
$\overline U_{i(x),i(z)}\leq h_T(c)$ by Lemma~\ref{lem:p3-common-height}(2).
If $c\notin T_s$, no point of either ancestral segment up to
$c$ lies in $T_s$, since such a point would force its ancestor
$c$ into the ancestor-closed set. Both first projections are
therefore $P_s^T(c)$. The deterministic rule gives
$i(x)=i(z)$, and
$\overline U_{i(x),i(z)}=h_T(a_{i(x)})\leq h_T(x)
\leq h_T(c)$ by \eqref{rt:p2:canonical-leaf-height}.
This case proves an inequality of heights; it need not put the
representative below $u$ in the ancestor order.
For target leaves, the identical two cases give
\begin{equation}
 h_G(b_{j(y)})\leq h_G(y),\quad
 h_G(y\vee b_{j(y)})\leq h_G(y)+s,\quad
 \overline V_{j(y),j(w)}\leq h_G(y\vee w).
 \label{rt:p2:target-canonical-heights}
\end{equation}

\textbf{Leaf maps lifted from the erased trees.}\quad
The erased trees have finitely many leaves by
Lemma~\ref{rt:p2:erasure-geometry}. Let $e=d_I(T_s,G_s)$.
The finite leaf-map characterization of~\cite[Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026},
reproduced with proof in~\cite{compI,compII} (see also
\cite[Theorem~6]{beurskens2026}), gives the constraints below;
we justify the needed passage to the infimum directly.
For every positive integer $r$, choose an $e_r$-interleaving
$(A_r,B_r)$ with $e\leq e_r<e+1/r$, as permitted by the
definition of the infimum. Choose a descendant target leaf
$w_{\sigma_r(i)}\preceq A_r(v_i)$ for each $i$, and a
descendant source leaf $v_{\tau_r(j)}\preceq B_r(w_j)$ for
each $j$. There are only finitely many pairs of maps
$(\sigma_r,\tau_r)$. One pair therefore occurs along an
infinite subsequence; denote it by $(\sigma,\tau)$.

For each member of this subsequence, descendant heights give
$t_{\sigma(i)}\leq u_i+e_r$ and
$u_{\tau(j)}\leq t_j+e_r$.
The point $A_r(v_i\vee v_k)$ is an ancestor of both
$w_{\sigma(i)}$ and $w_{\sigma(k)}$, so
$V^s_{\sigma(i),\sigma(k)}\leq U^s_{ik}+e_r$.
Likewise $B_r(w_j\vee w_\ell)$ is an ancestor of both
$v_{\tau(j)}$ and $v_{\tau(\ell)}$, giving
$U^s_{\tau(j),\tau(\ell)}\leq V^s_{j\ell}+e_r$.
For the source return, ancestor preservation and the return identity
give
\[
 v_{\tau(\sigma(i))}\preceq B_r(w_{\sigma(i)})
 \preceq B_r(A_r(v_i))=v_i^{\uparrow2e_r}.
\]
This last point is a common ancestor of $v_i$ and
$v_{\tau(\sigma(i))}$, proving
$U^s_{i,\tau(\sigma(i))}\leq u_i+2e_r$.
For the target return use
$w_{\sigma(\tau(j))}\preceq A_r(v_{\tau(j)})
\preceq A_r(B_r(w_j))=w_j^{\uparrow2e_r}$ to obtain
$V^s_{j,\sigma(\tau(j))}\leq t_j+2e_r$.
The maps and all matrix entries are fixed along the subsequence,
and $e_r\to e$. Passing to the limit in these finitely many
real inequalities gives
\begin{align}
 t_{\sigma(i)}-u_i&\leq e,&
 u_{\tau(j)}-t_j&\leq e,\notag\\
 V^s_{\sigma(i),\sigma(k)}&\leq U^s_{ik}+e,&
 U^s_{\tau(j),\tau(\ell)}&\leq V^s_{j\ell}+e,\notag\\
 U^s_{i,\tau(\sigma(i))}&\leq u_i+2e,&
 V^s_{j,\sigma(\tau(j))}&\leq t_j+2e.
 \label{rt:p2:erased-map-constraints}
\end{align}
The LCA inequalities in the second row of
\eqref{rt:p2:erased-map-constraints} remain true for the original
representative matrices:
\begin{equation}
 \overline V_{\sigma(i),\sigma(k)}\leq\overline U_{ik}+e,
 \qquad
 \overline U_{\tau(j),\tau(\ell)}\leq\overline V_{j\ell}+e.
 \label{rt:p2:canonical-map-lca}
\end{equation}
For the first inequality, if $i\ne k$, its right matrix entry
equals $U^s_{ik}$ by \eqref{rt:p2:canonical-erasure-matrices}, while
its left entry is no larger than the corresponding entry of $V^s$:
it equals that entry when $\sigma(i)\neq\sigma(k)$, and it equals
$t_{\sigma(i)}-s<t_{\sigma(i)}=V^s_{\sigma(i),\sigma(i)}$ when
$\sigma(i)=\sigma(k)$. If $i=k$, both corresponding
diagonal entries are lowered by exactly $s$, so the first
height inequality in \eqref{rt:p2:erased-map-constraints}
proves the claim. For the second inequality use $j\ne\ell$
and $j=\ell$ in the same manner, with the second height
inequality in the diagonal case.

Define maps between the full original leaf sets by
\[
 F_0(x)=b_{\sigma(i(x))}\quad(x\in\mathcal L_T),\qquad
 B_0(y)=a_{\tau(j(y))}\quad(y\in\mathcal L_G).
\]
Equations \eqref{rt:p2:canonical-leaf-height},
\eqref{rt:p2:target-canonical-heights}, and
\eqref{rt:p2:canonical-map-lca} give
\begin{align}
 h_G(F_0(x))&\leq h_T(x)+e,&
 h_T(B_0(y))&\leq h_G(y)+e,\notag\\
 h_G(F_0(x)\vee F_0(z))&\leq h_T(x\vee z)+e,&
 h_T(B_0(y)\vee B_0(w))&\leq h_G(y\vee w)+e.
 \label{rt:p2:original-leaf-forward}
\end{align}
For example, the first inequality is
$t_{\sigma(i(x))}-s\leq u_{i(x)}-s+e\leq h_T(x)+e$;
the first LCA inequality is
$\overline V_{\sigma(i(x)),\sigma(i(z))}
\leq\overline U_{i(x),i(z)}+e\leq h_T(x\vee z)+e$.
The second height inequality is
$u_{\tau(j(y))}-s\leq t_{j(y)}-s+e\leq h_G(y)+e$,
and the second LCA inequality follows from
$\overline U_{\tau(j(y)),\tau(j(w))}
\leq\overline V_{j(y),j(w)}+e\leq h_G(y\vee w)+e$.

Since $j(b_j)=j$, for $i=i(x)$ and $k=\tau(\sigma(i))$ we have
$F_0(x)=b_{\sigma(i)}$ and
$B_0(F_0(x))=a_{\tau(\sigma(i))}=a_k$. The three-point LCA inequality
\eqref{rt:p2:lca-inequality}, applied to $x$, $a_i$ and $a_k$, gives
\[
 h_T(x\vee a_k)
 \leq\max\{h_T(x\vee a_i),h_T(a_i\vee a_k)\}.
\]
Its first term is at most $h_T(x)+s$ by
\eqref{rt:p2:canonical-leaf-height}. Its second term
$\overline U_{ik}$ is at most
$U^s_{ik}\leq u_i+2e\leq h_T(x)+s+2e$ by
\eqref{rt:p2:canonical-erasure-matrices},
\eqref{rt:p2:erased-map-constraints}, and
$u_i\leq h_T(P_s^T(x))$. Hence
\begin{equation}
 h_T(x\vee B_0(F_0(x)))\leq h_T(x)+2e+s.
 \label{rt:p2:original-leaf-return-source}
\end{equation}
For $j=j(y)$ and $\ell=\sigma(\tau(j))$, the identity
$i(a_i)=i$ gives $F_0(B_0(y))=b_\ell$. Now
\begin{align*}
 h_G(y\vee b_\ell)
 &\leq\max\{h_G(y\vee b_j),h_G(b_j\vee b_\ell)\}\\
 &\leq\max\{h_G(y)+s,t_j+2e\}
 \leq h_G(y)+2e+s.
\end{align*}
Here $h_G(y\vee b_j)\leq h_G(y)+s$ is
\eqref{rt:p2:target-canonical-heights};
$h_G(b_j\vee b_\ell)=\overline V_{j\ell}\leq V^s_{j\ell}\leq t_j+2e$
follows from \eqref{rt:p2:canonical-erasure-matrices} and the last
inequality of \eqref{rt:p2:erased-map-constraints}, since
$\ell=\sigma(\tau(j))$; and $t_j\leq h_G(P_s^G(y))\leq h_G(y)+s$
because $w_j\preceq P_s^G(y)$.
This proves the target return inequality
\begin{equation}
 h_G(y\vee F_0(B_0(y)))\leq h_G(y)+2e+s.
 \label{rt:p2:original-leaf-return-target}
\end{equation}

\textbf{Extension to every original point.}\quad
The ancestors $\operatorname{anc}_T(z,\theta)$ and
$\operatorname{anc}_G(z,\theta)$ at absolute heights are those of
Section~\ref{rt:p2:setting}.
Put $\varepsilon=e+s/2$. For $x\in T$, choose an original
leaf $a\preceq x$ and set
\[
 F(x)=\operatorname{anc}_G(F_0(a),h_T(x)+\varepsilon).
\]
The point exists because
$h_G(F_0(a))\leq h_T(a)+e\leq h_T(x)+\varepsilon$.
For another leaf $a'\preceq x$,
\eqref{rt:p2:original-leaf-forward} gives
$h_G(F_0(a)\vee F_0(a'))\leq h_T(a\vee a')+e
\leq h_T(x)+\varepsilon$. The two candidate target ancestors
therefore agree by Lemma~\ref{lem:p3-common-height}(2). Thus $F$ is well defined without any assumption
that the original leaf set is finite. Using a descendant leaf of
the lower point to compute both images proves ancestor preservation.
The height shift is exactly $\varepsilon$.

For $y\in G$, choose a leaf $b\preceq y$ and set
$B(y)=\operatorname{anc}_T(B_0(b),h_G(y)+\varepsilon)$.
It exists because
$h_T(B_0(b))\leq h_G(b)+e\leq h_G(y)+\varepsilon$.
For two descendant choices $b,b'$, their source images have LCA
height at most $h_G(b\vee b')+e\leq h_G(y)+\varepsilon$,
so both definitions coincide. A common descendant choice for
comparable target points proves ancestor preservation, and the
height shift is again $\varepsilon$. Lemma~\ref{lem:p2-exact-shift-lipschitz}, applied to
\eqref{rt:p2:path-metric}, makes both $F$ and $B$ $1$-Lipschitz
and therefore continuous.

For a source leaf $a$, the target leaf $F_0(a)$ lies below $F(a)$,
so it may be used to evaluate $B(F(a))$. The resulting point is
the ancestor of $B_0(F_0(a))$ at height $h_T(a)+2\varepsilon$.
Equation \eqref{rt:p2:original-leaf-return-source} and
$2\varepsilon=2e+s$ show that $a$ has already merged with
that leaf by this height. Hence $B(F(a))=a^{\uparrow2\varepsilon}$
by Lemma~\ref{lem:p3-common-height}(2).
The target return inequality \eqref{rt:p2:original-leaf-return-target}
proves in the same way that
$F(B(b))=b^{\uparrow2\varepsilon}$ for every target leaf $b$:
use $B_0(b)$ to evaluate $F(B(b))$, and the bound
$h_G(b\vee F_0(B_0(b)))\leq h_G(b)+2\varepsilon$.
For an arbitrary $x\in T$, choose $a\preceq x$.
Ancestor preservation gives
$a^{\uparrow2\varepsilon}=B(F(a))\preceq B(F(x))$;
the last point has height $h_T(x)+2\varepsilon$. Both
$B(F(x))$ and $x^{\uparrow2\varepsilon}$ are ancestors of
$a$ at that same height. Uniqueness of an ancestor at a
prescribed height, Lemma~\ref{lem:p3-common-height}(1), therefore gives
$B(F(x))=x^{\uparrow2\varepsilon}$.
For an arbitrary $y\in G$, choose a target leaf $b\preceq y$.
Then $b^{\uparrow2\varepsilon}=F(B(b))\preceq F(B(y))$.
Both $F(B(y))$ and $y^{\uparrow2\varepsilon}$ are ancestors
of $b$ at height $h_G(y)+2\varepsilon$, and hence
$F(B(y))=y^{\uparrow2\varepsilon}$.
Thus $(F,B)$ is an $\varepsilon$-interleaving, which proves
\eqref{rt:p2:erasure-interleaving}.

\textbf{Sharpness of the lifting coefficient.}\quad
Fix $s>0$. Let $T$ have two leaves of height $0$ merging at
height $2s$, and let $G$ be the ray beginning at height $0$.
Then $d_I(T,G)=s$. Indeed, in an $\varepsilon$-interleaving
the two source leaves have the same image in the ray, because
the ray has one point at each height. Their
returns $B(A(\cdot))$ must therefore coincide; the returns are the
ancestors of the two leaves at height $2\varepsilon$, which are
distinct below the merger height $2s$ by
Lemma~\ref{lem:p3-common-height}(2), so $2\varepsilon\geq2s$. Conversely map every source point
to the ray at its height plus $s$, and map the ray into one
chosen source branch at height plus $s$, using the upper ray
above the merger. These maps have the required shifts and
both compositions, since source return heights are at least
$2s$.
After erasure the source leaves have height $s$ and still
merge at $2s$, while the target ray begins at height $s$.
The identical argument with this common starting height gives
$d_I(T_s,G_s)=s/2$: the returns of the two leaves must agree
by height $s+2\varepsilon$, requiring
$s+2\varepsilon\geq2s$, and a choice of one branch attains
$\varepsilon=s/2$. Thus
$d_I(T,G)-d_I(T_s,G_s)=s/2$. Any smaller uniform coefficient
would fail on this pair.
\end{proof}

\section{A sharp unit coefficient in the multiscale comparison}
\label{p3:section}

Combining the lifting bound of Lemma~\ref{rt:p2:erasure-lift} with the displacement of the kernels under projection gives a comparison at every scale $s$ with additive error $s+s/2=3s/2$. This section proves that the additive error can be reduced to $s$, and that $1$ is the smallest possible coefficient. The proof constructs leaf maps for the original trees directly from the profiles of the original coupling. It retains information that is lost when the kernel projection and the geometric lifting are estimated separately; the geometric lifting error $s/2$ of Lemma~\ref{rt:p2:erasure-lift} remains sharp.

\subsection{Setting and notation}
\label{p3:setting}

The conventions of Section~\ref{rt:p2:setting} are recalled in the form used by the construction, together with the descendant sets of the erased leaves and the profile $\eta(s)$; the subsection ends with the projection argument that gives the non-optimal error $3s/2$.

Let $T,G$ be real merge trees with compact rooted real-tree cores and
one upper ray attached to each root. Their height functions are
$h_T,h_G$, increasing at unit speed toward the upper rays.
For points in the same tree, $x\preceq z$ means that $z$ is an
ancestor of $x$, and $x\vee z$ denotes their least common ancestor.
The ancestors $x^{\uparrow r}$ and
$\operatorname{anc}_T(x,\theta)=x^{\uparrow(\theta-h_T(x))}$, and the
corresponding points of $G$, are those of Section~\ref{rt:p2:setting};
Lemma~\ref{lem:p3-common-height} records the facts about them that are
used below.
The path metrics satisfy
\begin{gather*}
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z),\\
 d_G(y,w)=2h_G(y\vee w)-h_G(y)-h_G(w).
\end{gather*}
The kernels throughout this section are
\[
 U(x,z)=h_T(x\vee z),\qquad V(y,w)=h_G(y\vee w),
\]
including their diagonal values $U(x,x)=h_T(x)$ and
$V(y,y)=h_G(y)$.

An $e$-interleaving consists of continuous ancestor-preserving maps
$F:T\to G$ and $B:G\to T$, both of exact height shift $e\geq0$,
such that $BF(x)=x^{\uparrow2e}$ and $FB(y)=y^{\uparrow2e}$.
The interleaving distance $d_I(T,G)$ is the infimum of its admissible
parameters. To verify finiteness, let $H_T,H_G$ be the heights of the
two core roots and $m_T,m_G$ the minimum heights. The minima exist
on the compact cores. Put $M=\max\{H_T,H_G\}$,
$m=\min\{m_T,m_G\}$, and $e_0=M-m\geq0$.
Send $x\in T$ to the target upper-ray point at height $h_T(x)+e_0$,
and $y\in G$ to the source upper-ray point at height $h_G(y)+e_0$.
Both requested heights are at least $M$, so the points exist.
The maps preserve ancestors and shift height by $e_0$.
By Lemma~\ref{lem:p2-exact-shift-lipschitz}, whose proof uses only
ancestor preservation, the exact shift and the path-metric formula,
these maps are $1$-Lipschitz and hence continuous. Their composites lie on the
appropriate upper rays at height increased by $2e_0$.
The ancestors $x^{\uparrow2e_0}$ and $y^{\uparrow2e_0}$ lie there
as well, because their heights are at least $M$.
Uniqueness of the ancestor at a fixed height,
Lemma~\ref{lem:p3-common-height}(1), gives both return identities.
This is an $e_0$-interleaving, so $d_I(T,G)<\infty$.

Let $\mu,\nu$ be arbitrary Borel probability measures on $T,G$.
They need not be supported in their compact cores. Let
$\Pi(\mu,\nu)$ denote the set of Borel couplings with these
marginals. Given $\pi\in\Pi(\mu,\nu)$ and a finite-valued,
nonnegative, nondecreasing function
$\varphi:[0,\infty)\to[0,\infty)$ with $\varphi(0)=0$, set
\begin{equation}
 C_\varphi(\pi)=
 \int_{(T\times G)^2}\varphi\bigl(|U(x,z)-V(y,w)|\bigr)
                  \,d\pi(x,y)\,d\pi(z,w)\in[0,\infty].
 \label{p3:energy}
\end{equation}
The kernels are continuous by the path-metric formula, and a monotone
real function is Borel measurable. Thus this nonnegative integral is
defined by Tonelli's theorem even when it is infinite.

Fix $s>0$. Recall the length erasure $T_s$ of
\eqref{rt:p2:erased-tree}, and $G_s$ defined in the same way. Denote their first-ancestor
projections by $P_T=P_s^T$ and $P_G=P_s^G$.
Lemma~\ref{rt:p2:erasure-geometry} shows that $T_s,G_s$ are finite
geometric merge trees with upper rays. The projections preserve
ancestor order and least common ancestors, and
\begin{equation}
 x\preceq P_Tx,\qquad
 0\leq h_T(P_Tx)-h_T(x)\leq s,
 \label{p3:projection}
\end{equation}
with the corresponding statements on $G$.
Every point of an original or erased tree has a descendant leaf.
Write
\begin{gather*}
 L(T_s)=\{v_1,\ldots,v_n\},\qquad
 L(G_s)=\{w_1,\ldots,w_m\},\\
 u_i=h_T(v_i),\qquad t_j=h_G(w_j).
\end{gather*}
These are finite nonempty leaf sets. The descendant sets of the erased leaves are
\[
 T_{\preceq v_i}=\{x\in T:x\preceq v_i\},\qquad
 G_{\preceq w_j}=\{y\in G:y\preceq w_j\},
\]
in the notation of Lemma~\ref{rt:p2:erasure-geometry}.
These descendant sets are closed, because the ancestor relation is
closed. Distinct sets $T_{\preceq v_i}$ are disjoint:
a point below two erased leaves would make those leaves comparable,
since the ancestors of one point are totally ordered by
Lemma~\ref{lem:p3-common-height}(1),
whereas distinct leaves of $T_s$ are incomparable. The same argument applies
to the sets $G_{\preceq w_j}$. Define
\begin{equation}
 \eta=\eta(s)=
 \min\bigl(\{\mu(T_{\preceq v_i}):1\leq i\leq n\}
       \cup\{\nu(G_{\preceq w_j}):1\leq j\leq m\}\bigr).
 \label{p3:eta}
\end{equation}
The construction below assumes $\eta>0$. The final loss
inequality also includes $\eta=0$, when its left side is zero.
For $a\in\mathbb R$ write $a_+=\max\{a,0\}$.

\paragraph{The comparison obtained from projection alone.}
The coefficient $3/2$ mentioned at the start of the section follows
without a convexity assumption on the loss. Put
$\mu_s=(P_T)_\#\mu$, $\nu_s=(P_G)_\#\nu$, and
$\pi_s=(P_T,P_G)_\#\pi$. The leaf-fiber identity in
Lemma~\ref{rt:p2:erasure-geometry} shows that every erased leaf
has mass at least $\eta$ under the corresponding projected measure.
LCA preservation and the displacement bound imply
\[
 0\leq U(P_Tx,P_Tz)-U(x,z)\leq s,\qquad
 0\leq V(P_Gy,P_Gw)-V(y,w)\leq s.
\]
Thus, if $\Delta_s$ is the discrepancy of the two projected
kernel values and $\Delta$ is the original discrepancy, then
$\Delta_s\leq\Delta+s$: subtract the two increments, whose
difference has absolute value at most $s$, and use the triangle
inequality in $\mathbb R$. The loss
$\psi(r)=\varphi((r-s)_+)$ is finite-valued, nonnegative,
nondecreasing and zero at zero. Consequently
$\psi(\Delta_s)\leq\varphi(\Delta)$ pointwise. Applying
Theorem~\ref{rt:p2:borel-leaf-comparison} to the projected trees,
measures and coupling therefore gives
\[
 \eta^2\varphi((d_I(T_s,G_s)-s)_+)
 \leq C_\psi(\pi_s)\leq C_\varphi(\pi).
\]
Finally Lemma~\ref{rt:p2:erasure-lift} gives
$d_I(T,G)-3s/2\leq d_I(T_s,G_s)-s$; applying the positive
part and the nondecreasing loss yields
$\eta^2\varphi((d_I(T,G)-3s/2)_+)\leq C_\varphi(\pi)$.
The direct construction below improves $3s/2$ to $s$.

\subsection{Canonical leaves and all-point estimates}
Each erased leaf is represented by an original leaf of minimal height below it. The estimates of this subsection control every point of the original tree through these representatives.

\begin{lemma}[Canonical representatives]
\label{p3:canonical}
For each $i$, choose an original leaf $a_i$ of minimum height below
$v_i$. For each $j$, choose an original leaf $b_j$ of minimum height
below $w_j$. Then
\begin{equation}
 h_T(a_i)=u_i-s,\quad P_Ta_i=v_i,\qquad
 h_G(b_j)=t_j-s,\quad P_Gb_j=w_j.
 \label{p3:canonical-height}
\end{equation}
For $x\in T$, let $\iota_T(x)$ be the smallest index $i$ such that
$v_i\preceq P_Tx$. Define $\iota_G(y)$ for $y\in G$ in the same
way. These index maps satisfy, for all original points,
\begin{align}
 h_T(a_{\iota_T(x)})&\leq h_T(x),&
 U(x,a_{\iota_T(x)})&\leq h_T(x)+s,
 \label{p3:canonical-source}\\
 U(a_{\iota_T(x)},a_{\iota_T(z)})&\leq U(x,z),
 \label{p3:canonical-source-lca}\\
 h_G(b_{\iota_G(y)})&\leq h_G(y),&
 V(y,b_{\iota_G(y)})&\leq h_G(y)+s,
 \label{p3:canonical-target}\\
 V(b_{\iota_G(y)},b_{\iota_G(w)})&\leq V(y,w).
 \label{p3:canonical-target-lca}
\end{align}
If $x\in T_{\preceq v_i}$, then $P_Tx=v_i$ and $\iota_T(x)=i$.
If $y\in G_{\preceq w_j}$, then $P_Gy=w_j$ and $\iota_G(y)=j$.
For $i\ne k$, $x\in T_{\preceq v_i}$, and $z\in T_{\preceq v_k}$, one has
\begin{equation}
 U(x,z)=U(v_i,v_k)=U(a_i,a_k).
 \label{p3:separate-fibers}
\end{equation}
The analogous equality holds for distinct target fibers.
\end{lemma}

\begin{proof}
\emph{Step 1: existence of the representatives.} For a point $v$ of $T$ the set $T_{\preceq v}$ is compact: by closedness of the ancestor relation it is a closed subset of the compact tree obtained from $K_T$ by adjoining, if necessary, the segment of the upper ray that ends at $v$. The height attains its minimum on it. A point of minimum height has no descendant other than itself, because a proper descendant would lie in $T_{\preceq v}$ and have smaller height; hence it is an original leaf. This gives $a_i$ and, on $G$, $b_j$.

\emph{Step 2: proof of \eqref{p3:canonical-height}.} Since $v_i\in T_s$, some $z\preceq v_i$ has $u_i-h_T(z)\ge s$, and $h_T(a_i)\le h_T(z)$ by minimality; thus
\[
 u_i-h_T(a_i)\ge u_i-h_T(z)\ge s .
\]
Suppose that $u_i-h_T(a_i)>s$. The point $a_i^{\uparrow s}$ belongs to $T_s$, because $a_i$ lies $s$ below it, and
\[
 h_T(a_i^{\uparrow s})=h_T(a_i)+s<u_i=h_T(v_i),
\]
so by Lemma~\ref{lem:p3-common-height}(1) it is an ancestor of $a_i$ strictly below the ancestor $v_i$ of $a_i$. This contradicts the fact that the leaf $v_i$ of $T_s$ has no descendant in $T_s$ other than itself. Hence $h_T(a_i)=u_i-s$. Since $a_i\preceq v_i$, the leaf-fiber identity \eqref{rt:p2:leaf-fiber} gives $P_Ta_i=v_i$. The same argument on $G$ gives $h_G(b_j)=t_j-s$ and $P_Gb_j=w_j$.

\emph{Step 3: proof of \eqref{p3:canonical-source} and \eqref{p3:canonical-target}.} Every point of $T_s$ has a descendant leaf of $T_s$, so the index maps are defined. Put $i=\iota_T(x)$. From $v_i\preceq P_Tx$, Step~2 and \eqref{p3:projection},
\[
 h_T(a_i)=u_i-s\le h_T(P_Tx)-s\le h_T(x).
\]
Moreover $x\preceq P_Tx$ and $a_i\preceq v_i\preceq P_Tx$, so $P_Tx$ is a common ancestor of $x$ and $a_i$, and Lemma~\ref{lem:p3-common-height}(2) gives
\[
 U(x,a_i)=h_T(x\vee a_i)\le h_T(P_Tx)\le h_T(x)+s .
\]
The same computation on $G$ gives \eqref{p3:canonical-target}.

\emph{Step 4: proof of \eqref{p3:canonical-source-lca} and \eqref{p3:canonical-target-lca}.} Put $c=x\vee z$, $i=\iota_T(x)$ and $k=\iota_T(z)$. If $c\in T_s$, then $P_Tx,P_Tz\preceq P_Tc=c$, because the projection preserves ancestors and fixes the points of $T_s$. Hence $a_i\preceq v_i\preceq P_Tx\preceq c$ and likewise $a_k\preceq c$, so $c$ is a common ancestor of $a_i$ and $a_k$, and
\[
 U(a_i,a_k)\le h_T(c)=U(x,z).
\]
If $c\notin T_s$, no point of the ancestral segments from $x$ to $c$ and from $z$ to $c$ lies in $T_s$, because its ancestor $c$ would then lie in the ancestor-closed set $T_s$. Hence $P_Tx=P_Tc=P_Tz$, so $i=k$, and by Step~3
\[
 U(a_i,a_k)=h_T(a_i)\le h_T(x)\le h_T(c)=U(x,z).
\]
The same two cases on $G$ give \eqref{p3:canonical-target-lca}.

\emph{Step 5: points of the fibers.} If $x\in T_{\preceq v_i}$, then $P_Tx=v_i$ by \eqref{rt:p2:leaf-fiber}. The only leaf of $T_s$ below $v_i$ is $v_i$ itself, so $\iota_T(x)=i$; in particular $\iota_T(a_i)=i$. The statement for $y\in G_{\preceq w_j}$ is proved in the same way, and $\iota_G(b_j)=j$.

\emph{Step 6: proof of \eqref{p3:separate-fibers}.} Let $i\ne k$, $x\in T_{\preceq v_i}$ and $z\in T_{\preceq v_k}$. The distinct leaves $v_i,v_k$ of $T_s$ are incomparable, so Lemma~\ref{lem:p3-common-height}(3), applied first to $x\preceq v_i$, $z\preceq v_k$ and then to $a_i\preceq v_i$, $a_k\preceq v_k$, gives
\[
 x\vee z=v_i\vee v_k=a_i\vee a_k ,
\]
and taking heights proves \eqref{p3:separate-fibers}. The identical argument applies to distinct target fibers.
\end{proof}

\subsection{Selection from the original coupling}

The coupling is reduced to finitely many of its pairs: one pair for every descendant set of an erased leaf in each tree, chosen so that the total profile of the chosen pairs is controlled by the energy.

Fix $\pi\in\Pi(\mu,\nu)$. If $C_\varphi(\pi)=\infty$, the
eventual loss inequality is automatic, because its left side
is finite. Assume henceforth during the construction that
$C_\varphi(\pi)<\infty$. Define the profile
\[
 \mathfrak a_\pi(x,y)=
 \int_{T\times G}\varphi(|U(x,z)-V(y,w)|)\,d\pi(z,w).
\]
Its integrand is a nonnegative Borel function of $(x,y,z,w)$, as
noted after \eqref{p3:energy}. Tonelli's theorem therefore shows
that $\mathfrak a_\pi$ is a Borel function with values in
$[0,\infty]$, and it gives
\begin{equation}
 \int\mathfrak a_\pi\,d\pi=C_\varphi(\pi)<\infty.
 \label{p3:profile-integral}
\end{equation}

\begin{lemma}[An exact finite profile budget]
\label{p3:selection}
There is a finite relation $R\subseteq\operatorname{supp}\pi$
whose source coordinates meet every $T_{\preceq v_i}$ and whose target
coordinates meet every $G_{\preceq w_j}$, such that
\begin{equation}
 \mathcal B:=\sum_{\xi\in R}\mathfrak a_\pi(\xi)
 \leq\eta^{-1}C_\varphi(\pi).
 \label{p3:budget}
\end{equation}
All selected profiles are finite.
\end{lemma}

\begin{proof}
Partition $T$ into its disjoint sets $T_{\preceq v_i}$ and their complement,
discarding an empty complement, and partition $G$ similarly
using the sets $G_{\preceq w_j}$. For each product cell $E$ with
weight $w_E:=\pi(E)>0$, put
\[
 \bar{\mathfrak a}_E=w_E^{-1}\int_E\mathfrak a_\pi\,d\pi .
\]
These averaged profiles are finite by \eqref{p3:profile-integral}.
The positive cells define a finite bipartite graph, with the
partition parts as vertices and one edge for each positive cell.
Designate the vertices $T_{\preceq v_i}$ and $G_{\preceq w_j}$
as required. The total edge weight incident to a required vertex
is its marginal mass, $\mu(T_{\preceq v_i})$ or $\nu(G_{\preceq w_j})$,
which is at least $\eta$ by \eqref{p3:eta}.
Lemma~\ref{lem:p2-edge-cover}, applied with the weights $w_E$ and the
costs $\bar{\mathfrak a}_E$, gives an edge set $\mathcal E_0$ incident to
every required vertex with
\begin{equation}
 \sum_{E\in\mathcal E_0}\bar{\mathfrak a}_E
 \leq\eta^{-1}\sum_Ew_E\bar{\mathfrak a}_E
 =\eta^{-1}C_\varphi(\pi).
 \label{p3:cover-cost}
\end{equation}
The equality holds because $w_E\bar{\mathfrak a}_E=\int_E\mathfrak a_\pi\,d\pi$
and the positive cells exhaust $T\times G$ up to a $\pi$-null set.
The cover is nonempty because the required leaf sets are
nonempty and have positive incident masses.

For each selected cell $E$, choose
$\xi_E\in E\cap\operatorname{supp}\pi$ with
$\mathfrak a_\pi(\xi_E)\leq \bar{\mathfrak a}_E$.
To justify the choice without continuity of the loss, note
that $T\times G$ is a separable metric space. Its support
complement is a union of zero-measure elements of a countable
base and has measure zero. Hence
$\pi(E\cap\operatorname{supp}\pi)=w_E$.
If $\mathfrak a_\pi>\bar{\mathfrak a}_E$ throughout that set, the union of
the sets $E\cap\operatorname{supp}\pi\cap\{\mathfrak a_\pi-\bar{\mathfrak a}_E\geq1/k\}$,
over positive integers $k$, which are Borel because $\mathfrak a_\pi$ is, would be $E\cap\operatorname{supp}\pi$ and
would have positive measure. One such set would
therefore have positive measure. Integration would give
$\int_E(\mathfrak a_\pi-\bar{\mathfrak a}_E)\,d\pi>0$, contrary to the
definition of $\bar{\mathfrak a}_E$. Thus the claimed point exists;
this is the argument already used in the proof of
Theorem~\ref{rt:p2:borel-leaf-comparison}.

The selected points in distinct cells are distinct. Set
$R=\{\xi_E:E\in\mathcal E_0\}$. Edge coverage supplies
both coordinate coverage assertions: an edge incident to the
required vertex $T_{\preceq v_i}$ is a cell $T_{\preceq v_i}\times Q$,
so its selected point has source coordinate in $T_{\preceq v_i}$, and
similarly for target vertices. Summing the inequalities
$\mathfrak a_\pi(\xi_E)\leq\bar{\mathfrak a}_E$ over $E\in\mathcal E_0$
and applying \eqref{p3:cover-cost} proves \eqref{p3:budget}; in
particular every selected profile is finite.
\end{proof}

Choose, for each $i$, a point
$\xi_i=(x_i,y_i)\in R$ with $x_i\in T_{\preceq v_i}$, and, for each $j$,
a point $\zeta_j=(x'_j,y'_j)\in R$ with $y'_j\in G_{\preceq w_j}$.
Distinct source indices give distinct selected points, because the
sets $T_{\preceq v_i}$ are disjoint; distinct target indices do also. A source-selected and a target-selected
point can coincide. This case will use one profile, not two.
The index maps $\sigma$ and $\tau$ below transport erased leaves
through the selected pairs, and the heights $\hat h^G_i$, $\hat h^T_j$
record the projections of the selected partners. Set
\begin{equation}
 \sigma(i)=\iota_G(y_i),\qquad \tau(j)=\iota_T(x'_j),\qquad
 \hat h^G_i=h_G(P_Gy_i),\qquad \hat h^T_j=h_T(P_Tx'_j).
 \label{p3:index-maps}
\end{equation}

\subsection{Three profile estimates}
The coupling enters through the profiles of the selected pairs. Three estimates are needed: one for pairs of selected representatives, one for heights, and one for the return compositions.

\begin{lemma}[Pair, height, and return estimates]
\label{p3:profiles}
For arbitrary pairs $\xi=(x,y)$ and $\zeta=(z,w)$,
\begin{equation}
 \eta\varphi((|U(x,z)-V(y,w)|-s)_+)
 \leq\mathfrak a_\pi(\xi)+\mathfrak a_\pi(\zeta).
 \label{p3:pair-profile}
\end{equation}
For the selected pairs,
\begin{align}
 \eta\varphi((h_G(y_i)-u_i)_+)&\leq\mathfrak a_\pi(\xi_i),
 \label{p3:source-height-profile}\\
 \eta\varphi((h_T(x'_j)-t_j)_+)&\leq\mathfrak a_\pi(\zeta_j).
 \label{p3:target-height-profile}
\end{align}
If $j=\sigma(i)$, then
\begin{equation}
 \eta\varphi((U(x_i,x'_j)-\hat h^G_i)_+)
 \leq
 \begin{cases}
 \mathfrak a_\pi(\xi_i)+\mathfrak a_\pi(\zeta_j),
                  &\xi_i\ne\zeta_j,\\
 \mathfrak a_\pi(\xi_i),&\xi_i=\zeta_j.
 \end{cases}
 \label{p3:source-return-profile}
\end{equation}
If $i=\tau(j)$, then
\begin{equation}
 \eta\varphi((V(y'_j,y_i)-\hat h^T_j)_+)
 \leq
 \begin{cases}
 \mathfrak a_\pi(\zeta_j)+\mathfrak a_\pi(\xi_i),
                  &\zeta_j\ne\xi_i,\\
 \mathfrak a_\pi(\zeta_j),&\zeta_j=\xi_i.
 \end{cases}
 \label{p3:target-return-profile}
\end{equation}
\end{lemma}

\begin{proof}
Put $\theta_T=U(x,z)$ and $\theta_G=V(y,w)$. First suppose $\theta_T\geq\theta_G$.
Choose a target erased leaf $w_j\preceq P_Gy$.
For $\bar y\in G_{\preceq w_j}$, both $y$ and $\bar y$ lie below $P_Gy$, so
\[
 V(y,\bar y)\leq h_G(P_Gy)\leq h_G(y)+s\leq\theta_G+s.
\]
The three-point LCA inequality \eqref{rt:p2:lca-inequality} and
$V(w,y)=\theta_G$ give
\[
 V(w,\bar y)\leq\max\{V(w,y),V(y,\bar y)\}\leq\theta_G+s.
\]
For each source point $\bar x$, the same inequality
\eqref{rt:p2:lca-inequality}, applied to $x$, $\bar x$ and $z$, gives
$\max\{U(x,\bar x),U(z,\bar x)\}\geq\theta_T$.
If $\theta_T-\theta_G-s>0$, at least one discrepancy against $(\bar x,\bar y)$
is at least $\theta_T-\theta_G-s$, because the corresponding source
kernel is at least $\theta_T$ while both target kernels are at most
$\theta_G+s$. If $\theta_T-\theta_G-s\leq0$, the desired lower
loss is $\varphi(0)=0$. In either case,
\[
 \varphi(|U(x,\bar x)-V(y,\bar y)|)
 +\varphi(|U(z,\bar x)-V(w,\bar y)|)
 \geq\varphi((\theta_T-\theta_G-s)_+).
\]
Integrate over $T\times G_{\preceq w_j}$, which has mass
$\nu(G_{\preceq w_j})\geq\eta$, and bound the two integrated terms by the full
profiles. This proves \eqref{p3:pair-profile} for $\theta_T\geq\theta_G$.
If $\theta_G\geq\theta_T$, choose a source erased leaf $v_i\preceq P_Tx$.
For every $\bar x\in T_{\preceq v_i}$, both $x$ and $\bar x$ lie below
$P_Tx$, so $U(x,\bar x)\leq h_T(P_Tx)\leq h_T(x)+s\leq\theta_T+s$, and
\eqref{rt:p2:lca-inequality} gives
$U(z,\bar x)\leq\max\{U(z,x),U(x,\bar x)\}\leq\theta_T+s$.
For every target point $\bar y$, the maximum of the two target
LCAs $V(y,\bar y)$, $V(w,\bar y)$ is at least $\theta_G$, again by
\eqref{rt:p2:lca-inequality}. Integration
over $T_{\preceq v_i}\times G$, whose mass is $\mu(T_{\preceq v_i})\geq\eta$,
proves the other case.

For \eqref{p3:source-height-profile}, all $\bar x\in T_{\preceq v_i}$
satisfy $U(x_i,\bar x)\leq u_i$, because $v_i$ is a common ancestor of
$x_i$ and $\bar x$, and every target point $\bar y$
satisfies $V(y_i,\bar y)\geq h_G(y_i)$. Hence
$|U(x_i,\bar x)-V(y_i,\bar y)|\geq(h_G(y_i)-u_i)_+$.
Integrating the resulting single-loss lower bound over
$T_{\preceq v_i}\times G$ proves the assertion. For
\eqref{p3:target-height-profile}, all $\bar y\in G_{\preceq w_j}$ satisfy
$V(y'_j,\bar y)\leq t_j$, because $w_j$ is a common ancestor of $y'_j$
and $\bar y$, and every source point $\bar x$ satisfies
$U(x'_j,\bar x)\geq h_T(x'_j)$. Integrate over $T\times G_{\preceq w_j}$.

Fix $i$ and put $j=\sigma(i)$.
The point $w_j$ lies below $P_Gy_i$ by the index choice
$j=\iota_G(y_i)$.
Thus $y_i$, $y'_j$, and every $\bar y\in G_{\preceq w_j}$ lie below
$P_Gy_i$, and $P_Gy_i$ is a common ancestor of each pair of them. In
particular
\[
 V(y_i,\bar y)\leq \hat h^G_i,\qquad V(y'_j,\bar y)\leq \hat h^G_i.
\]
For every source point $\bar x$,
$\max\{U(x_i,\bar x),U(x'_j,\bar x)\}\geq U(x_i,x'_j)$ by
\eqref{rt:p2:lca-inequality}. Hence one of the two discrepancies
$|U(x_i,\bar x)-V(y_i,\bar y)|$ and $|U(x'_j,\bar x)-V(y'_j,\bar y)|$
is at least $(U(x_i,x'_j)-\hat h^G_i)_+$ whenever $\bar y\in G_{\preceq w_j}$.
If the selected pairs are distinct, integration over
$T\times G_{\preceq w_j}$ of the sum of their two loss terms gives
the first case of \eqref{p3:source-return-profile}.
If they coincide, then $U(x_i,x'_j)=h_T(x_i)$, and
$U(x_i,\bar x)\geq h_T(x_i)$ for every $\bar x$.
The single discrepancy against $V(y_i,\bar y)\leq \hat h^G_i$
therefore supplies the same loss lower bound.
Integration gives the second, one-profile case.

Fix $j$ and put $i=\tau(j)$.
Now $v_i\preceq P_Tx'_j$, and $x'_j$, $x_i$, and
every $\bar x\in T_{\preceq v_i}$ lie below $P_Tx'_j$.
Both source LCAs against such a $\bar x$ are at most $\hat h^T_j$.
The maximum of the two target LCAs against an arbitrary
target point $\bar y$ is at least $V(y'_j,y_i)$.
For distinct pairs, integrate their two losses over
$T_{\preceq v_i}\times G$. For coincident pairs, use the one target
height $V(y'_j,y_i)=h_G(y'_j)$ and the single corresponding
loss. This proves both cases of
\eqref{p3:target-return-profile}.
\end{proof}

The projection heights in \eqref{p3:index-maps} satisfy
\begin{equation}
 \hat h^G_i\leq h_G(y_i)+s,\qquad \hat h^T_j\leq h_T(x'_j)+s.
 \label{p3:return-height-slack}
\end{equation}
Using these projection heights is necessary. For example,
$\max\{h_G(y_i),t_{\sigma(i)}\}$ need not bound the LCA
when $y_i$ lies in a short removed branch and the selected
erased leaf lies in another branch below its projection.

\subsection{The finite certificate and the original-tree maps}

The profile estimates are collected into one finite number $\kappa$, whose loss is controlled by the energy, and leaf maps of the original trees are built from the selected pairs; the next lemma verifies the inequalities that turn these leaf maps into an interleaving with parameter $s+\kappa$.

Define $\kappa$ as the maximum of zero and the following finite
collection of nonnegative numbers:
\begin{align}
 &(|U(x,z)-V(y,w)|-s)_+
       &&((x,y),(z,w)\in R,\ (x,y)\ne(z,w)),\notag\\
 &(h_G(y_i)-u_i)_+&&(1\leq i\leq n),\notag\\
 &(h_T(x'_j)-t_j)_+&&(1\leq j\leq m),\notag\\
 &(U(x_i,x'_{\sigma(i)})-\hat h^G_i)_+&&(1\leq i\leq n),\notag\\
 &(V(y'_j,y_{\tau(j)})-\hat h^T_j)_+&&(1\leq j\leq m).
 \label{p3:certificate}
\end{align}
Every listed number is finite. By Lemma~\ref{p3:profiles},
each number $\vartheta$ in the list satisfies
$\eta\varphi(\vartheta)\leq\mathcal B$:
the pair estimate uses distinct members of $R$, the height
estimates use one profile, and each return estimate uses
two distinct profiles or its explicit one-profile case.
The maximum is attained in this finite list, unless it is
zero, when $\varphi(\kappa)=0$. Combining
$\eta\varphi(\kappa)\leq\mathcal B$ with \eqref{p3:budget} gives
\begin{equation}
 \eta^2\varphi(\kappa)\leq C_\varphi(\pi).
 \label{p3:certificate-energy}
\end{equation}
No inverse function, limiting argument, or continuity of
$\varphi$ is used in this conclusion.

Put $e=s+\kappa$. On the full original leaf sets, define
\begin{equation}
 F_0(a)=b_{\sigma(\iota_T(a))},\qquad
 B_0(b)=a_{\tau(\iota_G(b))}.
 \label{p3:leaf-maps}
\end{equation}
The original leaf sets may be infinite; the image sets in
\eqref{p3:leaf-maps} are finite.

\begin{lemma}[All leaf-map inequalities]
\label{p3:leaf-inequalities}
For original source leaves $a,c$ and target leaves $b,b'$,
\begin{align}
 h_G(F_0(a))&\leq h_T(a)+e,&
 h_T(B_0(b))&\leq h_G(b)+e,
 \label{p3:leaf-heights}\\
 V(F_0(a),F_0(c))&\leq U(a,c)+e,&
 U(B_0(b),B_0(b'))&\leq V(b,b')+e,
 \label{p3:leaf-forward}\\
 U(a,B_0(F_0(a)))&\leq h_T(a)+2e,&
 V(b,F_0(B_0(b)))&\leq h_G(b)+2e.
 \label{p3:leaf-return}
\end{align}
\end{lemma}

\begin{proof}
Let $i=\iota_T(a)$. Using the canonical height inequality,
the second class of certificate values, and
\eqref{p3:canonical-height}, gives
\[
 \begin{split}
 h_G(F_0(a))
 &=h_G(b_{\iota_G(y_i)})\leq h_G(y_i)
 \leq u_i+\kappa\\
 &=h_T(a_i)+s+\kappa\leq h_T(a)+e.
 \end{split}
\]
For $j=\iota_G(b)$, the corresponding calculation is
\[
 \begin{split}
 h_T(B_0(b))
 &=h_T(a_{\iota_T(x'_j)})\leq h_T(x'_j)
 \leq t_j+\kappa\\
 &=h_G(b_j)+s+\kappa\leq h_G(b)+e.
 \end{split}
\]
This proves \eqref{p3:leaf-heights}.

Let $i=\iota_T(a)$ and $k=\iota_T(c)$.
If $i=k$, the two target images coincide; their LCA height
is their common height, bounded by $h_T(a)+e\leq U(a,c)+e$, where
the first inequality is \eqref{p3:leaf-heights} and the second holds
because $a\vee c$ is an ancestor of $a$.
If $i\ne k$, the selected points $\xi_i,\xi_k$ are
distinct. By the canonical LCA inequality, the first
certificate class, and \eqref{p3:separate-fibers},
\[
 \begin{split}
 V(F_0(a),F_0(c))
 &=V(b_{\iota_G(y_i)},b_{\iota_G(y_k)})
 \leq V(y_i,y_k)\\
 &\leq U(x_i,x_k)+s+\kappa
 =U(a_i,a_k)+e\leq U(a,c)+e.
 \end{split}
\]
For target leaves, let $j=\iota_G(b)$ and
$\ell=\iota_G(b')$. If $j=\ell$, the height inequality
just proved gives the required LCA inequality. Otherwise
$\zeta_j,\zeta_\ell$ are distinct, and
\[
 \begin{split}
 U(B_0(b),B_0(b'))
 &=U(a_{\iota_T(x'_j)},a_{\iota_T(x'_\ell)})
 \leq U(x'_j,x'_\ell)\\
 &\leq V(y'_j,y'_\ell)+s+\kappa
 =V(b_j,b_\ell)+e\leq V(b,b')+e.
 \end{split}
\]
This proves \eqref{p3:leaf-forward} in all cases.

For the source return, put
$i=\iota_T(a)$, $j=\sigma(i)$, and $k=\tau(j)$.
Since $\iota_G(b_j)=j$, one has $B_0(F_0(a))=a_k$.
The three-point LCA inequality \eqref{rt:p2:lca-inequality} gives
\[
 U(a,a_k)\leq\max\{U(a,a_i),U(a_i,a_k)\}.
\]
The first term is at most $h_T(a)+s$ by
\eqref{p3:canonical-source}.
For the second, use $\iota_T(x_i)=i$, the fourth
certificate class, \eqref{p3:return-height-slack},
and the second certificate class:
\[
 \begin{split}
 U(a_i,a_k)
 &=U(a_{\iota_T(x_i)},a_{\iota_T(x'_j)})
 \leq U(x_i,x'_j)\\
 &\leq \hat h^G_i+\kappa
 \leq h_G(y_i)+s+\kappa
 \leq u_i+s+2\kappa\\
 &\leq h_T(a)+2s+2\kappa=h_T(a)+2e.
 \end{split}
\]
Here $u_i\leq h_T(P_Ta)\leq h_T(a)+s$ proves the
penultimate inequality. Since $s\leq2e$, both terms
in the maximum satisfy the asserted source return bound.

For the target return, put
$j=\iota_G(b)$, $i=\tau(j)$, and $\ell=\sigma(i)$.
The equality $\iota_T(a_i)=i$ gives
$F_0(B_0(b))=b_\ell$, and
\[
 V(b,b_\ell)\leq\max\{V(b,b_j),V(b_j,b_\ell)\}.
\]
The first term is at most $h_G(b)+s$ by \eqref{p3:canonical-target},
since $j=\iota_G(b)$.
The second satisfies
\[
 \begin{split}
 V(b_j,b_\ell)
 &=V(b_{\iota_G(y'_j)},b_{\iota_G(y_i)})
 \leq V(y'_j,y_i)\\
 &\leq \hat h^T_j+\kappa
 \leq h_T(x'_j)+s+\kappa
 \leq t_j+s+2\kappa\\
 &\leq h_G(b)+2s+2\kappa=h_G(b)+2e.
 \end{split}
\]
The last line uses $t_j\leq h_G(P_Gb)\leq h_G(b)+s$.
The fifth and third certificate classes supplied the
two preceding bounds. Both terms in the maximum are
therefore at most $h_G(b)+2e$. This proves the target
return inequality and completes the lemma.
\end{proof}

\begin{theorem}[Sharp multiscale comparison for every monotone loss]
\label{p3:multiscale-loss}
For every $s>0$, every coupling
$\pi\in\Pi(\mu,\nu)$, and every finite-valued nonnegative
nondecreasing loss $\varphi$ with $\varphi(0)=0$,
\begin{equation}
 \eta(s)^2\varphi\bigl((d_I(T,G)-s)_+\bigr)
 \leq C_\varphi(\pi).
 \label{p3:unit-scale-bound}
\end{equation}
This holds for arbitrary Borel probabilities on the whole
compact-core trees, with infinite energies allowed.
The coefficient $1$ multiplying $s$ is the smallest
uniform coefficient valid in this statement.
\end{theorem}

\begin{proof}
If $\eta(s)=0$, the left side is zero: its loss value is finite
because $d_I(T,G)<\infty$ and $\varphi$ is finite-valued.
Nonnegativity of the energy proves the inequality in this case.
Assume henceforth that $\eta(s)>0$.
The infinite-energy case is automatic, as observed before
the profile construction. In the finite-energy case we
construct an $e$-interleaving for $e=s+\kappa$.
For $x\in T$, choose an original leaf $a\preceq x$ and set
\[
 F(x)=\operatorname{anc}_G(F_0(a),h_T(x)+e).
\]
The requested ancestor exists by \eqref{p3:leaf-heights}.
If $c\preceq x$ is a second leaf, then
\eqref{p3:leaf-forward} gives
\[
 V(F_0(a),F_0(c))\leq U(a,c)+e\leq h_T(x)+e.
\]
The two candidate target ancestors have consequently
merged by their prescribed common height and are equal, by
Lemma~\ref{lem:p3-common-height}(2).
Thus the definition is independent of the chosen leaf.
A descendant leaf of the lower point can be used for
both points of an ancestral pair; hence $F$ preserves
ancestors. Its height shift is exactly $e$.

For $y\in G$, choose an original leaf $b\preceq y$ and put
\[
 B(y)=\operatorname{anc}_T(B_0(b),h_G(y)+e).
\]
Its existence follows from \eqref{p3:leaf-heights}.
For another leaf $b'\preceq y$, the second inequality
of \eqref{p3:leaf-forward} puts the LCA of their proposed
source leaves at height at most
$V(b,b')+e\leq h_G(y)+e$. Their ancestors at that height
therefore agree by Lemma~\ref{lem:p3-common-height}(2). Using a common descendant leaf for two
comparable target points proves ancestor preservation.
The height shift of $B$ is also exactly $e$.

Both maps are automatically $1$-Lipschitz. For example,
$F(x\vee z)$ is a common ancestor of $Fx,Fz$, so
\[
 \begin{split}
 d_G(Fx,Fz)
 &\leq2h_G(F(x\vee z))-h_G(Fx)-h_G(Fz)\\
 &=2(h_T(x\vee z)+e)-(h_T(x)+e)-(h_T(z)+e)\\
 &=d_T(x,z).
 \end{split}
\]
The identical calculation on $B$ proves its Lipschitz
bound. Thus both maps are continuous.

For an original source leaf $a$, the target leaf
$F_0(a)$ lies below $F(a)$ and can be used to evaluate
$B(F(a))$. This value is the ancestor of $B_0(F_0(a))$
at height $h_T(a)+2e$. The first inequality in
\eqref{p3:leaf-return} says that this leaf and $a$
have already merged by that height. Consequently
$B(F(a))=a^{\uparrow2e}$ by Lemma~\ref{lem:p3-common-height}(2).
For a target leaf $b$, use $B_0(b)$ to evaluate
$F(B(b))$; the second inequality in
\eqref{p3:leaf-return} puts its merger with $b$
below height $h_G(b)+2e$. Hence
$F(B(b))=b^{\uparrow2e}$.

For a general $x\in T$, choose $a\preceq x$.
Ancestor preservation gives
$a^{\uparrow2e}=B(F(a))\preceq B(F(x))$.
The latter point has height $h_T(x)+2e$.
It and $x^{\uparrow2e}$ are ancestors of $a$ at
the same height, so uniqueness, Lemma~\ref{lem:p3-common-height}(1),
gives their equality.
For $y\in G$, choose $b\preceq y$ and apply the
same reasoning to
$b^{\uparrow2e}=F(B(b))\preceq F(B(y))$,
whose height is $h_G(y)+2e$. This gives
$F(B(y))=y^{\uparrow2e}$.
We have constructed an $e$-interleaving, and therefore
$d_I(T,G)\leq s+\kappa$.

It follows that $(d_I(T,G)-s)_+\leq \kappa$.
Since $\varphi$ is nondecreasing, \eqref{p3:certificate-energy} gives
\[
 \eta(s)^2\varphi\bigl((d_I(T,G)-s)_+\bigr)
 \leq\eta(s)^2\varphi(\kappa)\leq C_\varphi(\pi),
\]
which is \eqref{p3:unit-scale-bound}. The argument uses an
attained finite maximum and exact conditional-mean
choices, so discontinuous losses are included.
The optimality assertion is proved below in
Proposition~\ref{p3:unit-optimality}.
\end{proof}

\subsection{Power bounds, inverse moduli, and optimal constants}

The loss theorem is now specialized to powers and to the essential supremum, and the two constants that appear, the coefficient $1$ of the scale and the transport prefactor $2$, are shown to be optimal.

For $q>0$ recall the normalization
\[
 \operatorname{GW}_q(T,\mu;G,\nu)
 =\frac12\inf_{\pi\in\Pi(\mu,\nu)}C_{r\mapsto r^q}(\pi)^{1/q}.
\]
When $0<q<1$ this denotes the displayed functional; no
additional metric assertion is made. Recall also, from
\eqref{rt:p2:endpoint-functional} and \eqref{rt:p2:borel-gwinfty},
\[
 \Lambda(\pi)=\operatorname*{ess\,sup}_{\pi\otimes\pi}|U-V|,
 \qquad
 \operatorname{GW}_\infty=\frac12\inf_\pi \Lambda(\pi).
\]

\begin{corollary}[Improved power and endpoint comparisons]
\label{p3:power-bounds}
At every scale with $\eta(s)>0$,
\begin{align}
 d_I(T,G)&\leq s+2\eta(s)^{-2/q}\operatorname{GW}_q(T,\mu;G,\nu)
       &&(q>0),\label{p3:power-bound}\\
 d_I(T,G)&\leq s+2\operatorname{GW}_\infty(T,\mu;G,\nu).
       \label{p3:infinity-bound}
\end{align}
In particular the infimum of the right side of
\eqref{p3:power-bound} over all admissible scales is
also an upper bound. No coupling attainment assumption
is needed.
\end{corollary}

\begin{proof}
Choose $\varphi(r)=r^q$ in
\eqref{p3:unit-scale-bound} and take positive roots:
\[
 (d_I-s)_+\leq\eta(s)^{-2/q}C_{r\mapsto r^q}(\pi)^{1/q}.
\]
Since $d_I\leq s+(d_I-s)_+$, taking the infimum over
couplings proves \eqref{p3:power-bound}, with the factor
$2$ supplied by the exterior normalization of
$\operatorname{GW}_q$. Infinite right sides cause
no difficulty.

For a coupling with finite $\lambda_\pi=\Lambda(\pi)$, the loss
$\varphi(r)=\mathbf1_{\{r>\lambda_\pi\}}$ has zero energy.
Indeed the sets $\{|U-V|>\lambda_\pi+1/k\}$ have zero measure
and their countable union is $\{|U-V|>\lambda_\pi\}$.
The loss theorem gives $(d_I-s)_+\leq \lambda_\pi$.
For infinite $\lambda_\pi$ the same resulting inequality is
automatic. Taking the infimum proves
\eqref{p3:infinity-bound}. Finally every admissible
scale bounds the same nonnegative number, so their
infimum is an upper bound as claimed.
\end{proof}

\begin{proposition}[Optimality of the unit scale coefficient]
\label{p3:unit-optimality}
The coefficient $1$ multiplying $s$ in
\eqref{p3:unit-scale-bound} and
\eqref{p3:power-bound} cannot be reduced uniformly.
This remains true for the power bound even if the
probabilities are required to have full support on
their respective compact cores.
The transport prefactor $2$ also cannot be reduced
uniformly while retaining any fixed finite scale
coefficient.
\end{proposition}

\begin{proof}
Fix $s>0$. Let $T$ be the ray beginning at absolute
height $0$, and $G$ the ray beginning at absolute
height $s$, with height equal to the coordinate.
Use compact cores $[0,s]$ and $\{s\}$, respectively.
Put $\mu=\delta_s$ and $\nu=\delta_s$ on their
respective trees. The unique coupling pairs the two
height-$s$ points. Both LCA kernels have the value
$s$ on this coupling, so all its loss energies and
all the displayed GW quantities are zero.

The erased source ray begins at $s$ and its leaf has the
descendant fiber $[0,s]$; the erased target ray begins at $2s$
and its leaf has the descendant fiber $[s,2s]$. Thus
\[
 \eta(s)=\min\bigl\{\delta_s([0,s]),\ \delta_s([s,2s])\bigr\}=1 .
\]
Any $e$-interleaving $(F,B)$ sends the source point $0$, of
height zero, to a target point of height $e$, and every target
height is at least $s$:
\[
 e=h_G(F(0))\geq\min_{y\in G}h_G(y)=s .
\]
Conversely, the two maps adding $s$ to the absolute
height are well defined, preserve ancestors, and
have composites adding $2s$. They form an
$s$-interleaving. Therefore $d_I(T,G)=s$.
An inequality with additive term $c_1s$ for a coefficient $c_1<1$
would give $s\leq c_1s$ because its transport term
vanishes. This is false. In the loss statement use,
for example, $\varphi(r)=r$ to reach the same
contradiction. Hence the coefficient $1$ is optimal.

To retain full support on the chosen compact cores,
replace the source measure by
\[
 \mu_\theta=(1-\theta)\delta_s
              +\theta\operatorname{Unif}[0,s],
 \qquad 0<\theta<1,
\]
where $\operatorname{Unif}[0,s]$ is normalized Lebesgue
measure on $[0,s]$, and keep the target singleton core and its unit
point mass. The geometry and scale masses remain
$d_I=s$ and $\eta(s)=1$. The coupling is unique.
Its discrepancy is zero unless both independent
source draws come from the uniform part, an event
of probability $\theta^2$. Conditional on that
event, their maximum has distribution function
$x^2/s^2$ for $0\leq x\leq s$ and density
$2x/s^2$. Thus
\[
 \begin{split}
 C_q(\pi_\theta)
 &=\theta^2\frac2{s^2}
       \int_0^s x(s-x)^q\,dx\\
 &=\theta^2\frac{2s^q}{(q+1)(q+2)}.
 \end{split}
\]
For the last equality substitute $x=su$ and use
\[
 \int_0^1u(1-u)^q\,du
 =\int_0^1(1-v)v^q\,dv
 =\frac1{q+1}-\frac1{q+2}
 =\frac1{(q+1)(q+2)}.
\]
For fixed $q>0$ its $q$th root tends to zero as
$\theta\downarrow0$. Any coefficient $c_1<1$ with a fixed
finite transport coefficient would therefore fail
for sufficiently small positive $\theta$.
Both measures have full support on their specified
compact cores. No assertion of full support on
their entire upper rays is needed.

Finally, consider rays beginning at heights $0$
and $\delta>0$, with unit point masses at their respective
births. Then $\eta(s)=1$ for every $s>0$, because the descendant
set of each erased leaf contains the birth,
$d_I=\delta$ by the birth-height argument above, and
$\operatorname{GW}_q=\delta/2$, since the unique coupling has
constant discrepancy $\delta$;
this holds also for the endpoint $q=\infty$.
A proposed bound $d_I\leq c_1s+c_2\operatorname{GW}_q$
with fixed finite $c_1$ would imply
$\delta\leq c_1s+c_2\delta/2$ for every $s>0$.
Letting $s\downarrow0$ gives $\delta\leq c_2\delta/2$,
and division by $\delta>0$ gives $c_2\geq2$.
\end{proof}

Theorem~\ref{p3:multiscale-loss} applies to indicator
losses as well as power losses. It therefore also
supplies a tail bound at every admissible scale.
Integrating those tail bounds can improve a
H\"older prefactor beyond the result obtained by
minimizing a single-scale upper bound.

\subsection{Full support}
\label{rt:p2:mass-moduli}

Full support of the two measures on their cores guarantees that every scale is admissible, and the endpoint comparison then loses its additive term.

\begin{proposition}[Full support supplies positive scale masses]
\label{rt:p2:full-support}
If $K_T\subseteq\supp\mu$ and $K_G\subseteq\supp\nu$,
then $\eta(s)>0$ for
every $s>0$. More generally, if $\eta(s_n)>0$ along a sequence
$s_n\downarrow0$, then
\begin{equation}
 d_I(T,G)\leq2\GW_\infty(T,\mu;G,\nu).
 \label{rt:p2:full-support-infinity}
\end{equation}
\end{proposition}
\begin{proof}
Take a leaf $v\in L(T_s)$ and a witness $z\in K_T$ with
$z\preceq v$ and $h_T(v)-h_T(z)\geq s$. If
$w\in T$ satisfies $d_T(z,w)<s/2$, then the ancestral
segment from $z$ to $z\vee w$ has length at most $d_T(z,w)$.
Consequently
\[
 h_T(z\vee w)<h_T(z)+s/2<h_T(v).
\]
Both $z\vee w$ and $v$ are ancestors of $z$. The height
inequality puts $z\vee w$ below $v$, and hence $w\preceq v$.
Thus the ambient open ball $B_T(z,s/2)$ is contained in
$T_{\preceq v}$. Since $z\in K_T\subseteq\supp\mu$, its
measure is positive.
There are finitely many erased leaves, so the minimum of their
positive descendant masses is positive. The same proof applies
to $G$ and establishes $\eta(s)>0$.

Under the more general sequential assumption, the claim is
automatic if $\GW_\infty=+\infty$. Otherwise apply
\eqref{p3:infinity-bound} at $s=s_n$ and let
$n\to\infty$. The GW quantity is fixed and finite, so the
right side tends to $2\GW_\infty$, proving
\eqref{rt:p2:full-support-infinity}. No limit in the exponent
and no interchange of an infimum with a limit is involved.
\end{proof}

\section{Exact inverse moduli}
\label{sec:p3-inverse}

The loss theorem of Section~\ref{p3:section} holds for indicator losses, which control the whole distribution of the kernel discrepancy. Integrating the resulting tail bound gives the best possible inverse modulus for every positive lower mass profile; polynomial profiles then give the sharp H\"older constants.

\subsection{The exact inverse modulus for an arbitrary lower mass profile}
\label{inv:general-profile}

Theorem~\ref{p3:multiscale-loss} has a stronger consequence than
optimization of its power-loss specialization. Its indicator losses
control the entire distribution of the distortion of every coupling.
Integrating that distribution gives an exact inverse modulus. Throughout
this subsection, the geometric and measure hypotheses are those of
Theorem~\ref{p3:multiscale-loss}: the trees have compact real-tree cores
and upper rays, and their probability measures are arbitrary Borel
probabilities on the whole trees. In particular, their measure supports
need not be bounded.

Write
\[
 D=d_I(T,G),\qquad
 \Delta((x,y),(z,w))
 =|h_T(x\vee z)-h_G(y\vee w)|.
\]
For a coupling \(\pi\in\Pi(\mu,\nu)\), the notation
\(\mathbb P_\pi\) refers to the product probability
\(\pi\otimes\pi\) on \((T\times G)^2\).
Thus \(\Delta\) is a nonnegative, finite-valued measurable random
variable under \(\mathbb P_\pi\), although its moments may be infinite.
For \(q>0\), write
\[
 C_q(\pi)=\mathbb E_\pi[\Delta^q],\qquad
 W_q=\frac12\inf_{\pi\in\Pi(\mu,\nu)}C_q(\pi)^{1/q}.
\]
Here \(\mathbb E_\pi\) denotes integration against
\(\mathbb P_\pi\). The symbol \(W_q\) therefore denotes exactly
the previously defined \(\GW_q\), including its exterior factor
\(1/2\). For \(0<q<1\), no metric assertion is made.

Fix a scale cutoff \(s_0>0\) and a function
\(b:(0,s_0]\to(0,1]\). Assume that the pair has the lower mass
profile
\begin{equation}
 \eta(s)\geq b(s)\qquad(0<s\leq s_0).
 \label{inv:profile-assumption}
\end{equation}
Neither monotonicity nor measurability of the prescribed function
\(b\) is required. Its relevant envelope is
\begin{equation}
 \widehat b(u)=
 \begin{cases}
  \displaystyle\sup\{b(s):0<s\leq s_0,\ s<u\},&u>0,\\
 0,&u\leq0.
 \end{cases}
 \label{inv:strict-envelope}
\end{equation}
For \(u>0\), the set in the supremum is nonempty: for example,
one can choose \(s=\min\{u,s_0\}/2\).
Consequently \(0<\widehat b(u)\leq1\) for \(u>0\).
The strict inequality \(s<u\) in this definition is essential
when the prescribed profile has a jump.

\begin{lemma}[Regularity of the profile envelope]
\label{inv:envelope-regularity}
The function \(\widehat b\) is nondecreasing, Borel measurable, and
left continuous. For \(x\geq0\), define its right limit by
\[
 \widehat b_+(x)=\inf_{u>x}\widehat b(u).
\]
Then \(\widehat b_+\) is nondecreasing and right continuous, takes values
in \([0,1]\), and satisfies
\[
 \widehat b_+(s)\geq b(s)\quad(0<s\leq s_0),\qquad
 \sup_{0\leq x<u}\widehat b_+(x)=\widehat b(u)\quad(u>0).
\]
\end{lemma}
\begin{proof}
A scale $s$ is called \emph{admissible for} $\widehat b(u)$ if $0<s\le s_0$ and $s<u$.

\emph{Monotonicity and measurability of $\widehat b$.} If $u\le u'$, every scale admissible for $\widehat b(u)$ is admissible for $\widehat b(u')$, so $\widehat b(u)\le\widehat b(u')$. A monotone real function is Borel measurable, because each of its strict upper level sets is an interval.

\emph{Left continuity of $\widehat b$.} On $(-\infty,0]$ the function vanishes. Let $u>0$ and $u_n\uparrow u$ with $u_n<u$. Monotonicity gives $\sup_n\widehat b(u_n)\le\widehat b(u)$. Conversely, every $s$ admissible for $\widehat b(u)$ satisfies $s<u_n$ for all large $n$, so
\[
 b(s)\le\widehat b(u_n)\le\sup_n\widehat b(u_n),
 \qquad\text{and hence}\qquad
 \widehat b(u)\le\sup_n\widehat b(u_n).
\]

\emph{Monotonicity, bounds and right continuity of $\widehat b_+$.} The function $\widehat b_+(x)=\inf_{u>x}\widehat b(u)$ is an infimum over a set that shrinks as $x$ grows, so it is nondecreasing, and its values lie in $[0,1]$ like those of $\widehat b$. Let $x_n\downarrow x$. Monotonicity gives $\widehat b_+(x)\le\inf_n\widehat b_+(x_n)$. For every $u>x$ one has $x_n<u$ for all large $n$, hence $\widehat b_+(x_n)\le\widehat b(u)$, and
\[
 \inf_n\widehat b_+(x_n)\le\inf_{u>x}\widehat b(u)=\widehat b_+(x).
\]

\emph{The two relations with $b$ and $\widehat b$.} Let $0<s\le s_0$. For every $u>s$ the scale $s$ is admissible for $\widehat b(u)$, so
\[
 \widehat b(u)\ge b(s)\quad(u>s),
 \qquad\text{and}\qquad
 \widehat b_+(s)=\inf_{u>s}\widehat b(u)\ge b(s).
\]
Fix $u>0$. If $0\le x<u$, choose $u'$ with $x<u'<u$; then
\[
 \widehat b_+(x)\le\widehat b(u')\le\widehat b(u),
 \qquad\text{so}\qquad
 \sup_{0\le x<u}\widehat b_+(x)\le\widehat b(u).
\]
Conversely, for each $s$ admissible for $\widehat b(u)$ choose $x$ with $s\le x<u$. By the monotonicity of $\widehat b_+$ and the inequality $\widehat b_+(s)\ge b(s)$,
\[
 \sup_{0\le x'<u}\widehat b_+(x')\ge\widehat b_+(x)\ge\widehat b_+(s)\ge b(s),
\]
and the supremum over the admissible $s$ gives $\sup_{0\le x<u}\widehat b_+(x)\ge\widehat b(u)$.
\end{proof}

\begin{theorem}[Sharp distortion-tail bound]
\label{inv:tail}
Under \eqref{inv:profile-assumption}, every coupling satisfies
\begin{equation}
 \mathbb P_\pi(\Delta>t)\geq \widehat b(D-t)^2
 \qquad(t\geq0).
 \label{inv:tail-bound}
\end{equation}
For every prescribed \(b\) and every \(D\geq0\), a pair of
measured rays satisfying \eqref{inv:profile-assumption} has
interleaving distance \(D\), a unique coupling, and equality
in \eqref{inv:tail-bound} for every \(t\geq0\).
\end{theorem}
\begin{proof}
If \(t\geq D\), the right side is zero, so the assertion is
automatic. Suppose \(0\leq t<D\), and take any scale
\(s\) with \(0<s\leq s_0\) and \(s<D-t\). The loss
\(\varphi_t(v)=\mathbf 1_{\{v>t\}}\) is finite,
nonnegative and nondecreasing, with \(\varphi_t(0)=0\).
Theorem~\ref{p3:multiscale-loss} gives
\[
 \eta(s)^2\mathbf1_{\{(D-s)_+>t\}}
 \leq\mathbb P_\pi(\Delta>t).
\]
Since \(D-s>t\geq0\), the indicator equals one. Hence
\(\mathbb P_\pi(\Delta>t)\geq b(s)^2\).
This holds for every admissible scale. Taking their supremum
gives \eqref{inv:tail-bound}. No maximizing scale is needed,
and no claim is made at the excluded boundary \(s=D-t\).

We now construct the equality examples. If \(D=0\), take both
trees to be the ray \([0,\infty)\), both measures to be
\(\delta_0\), and use height equal to the ray coordinate.
The distortion and interleaving distance are zero, and every
scale mass equals one.

Suppose \(D>0\). Define a probability measure \(\varpi_D\)
on \([0,D]\) by its cumulative distribution function on
the real line:
\begin{equation}
 F_D(x)=
 \begin{cases}
 0,&x<0,\\
 \widehat b_+(x),&0\leq x<D,\\
 1,&x\geq D.
 \end{cases}
 \label{inv:extremal-cdf}
\end{equation}
Lemma~\ref{inv:envelope-regularity} shows that this function is
nondecreasing and right continuous. It takes values in
\([0,1]\), tends to zero at \(-\infty\), and tends to one at
\(+\infty\). One can construct the required probability directly.
Give \((0,1)\) Lebesgue probability measure and define
\[
 Q_D(v)=\inf\{x\in[0,D]:F_D(x)\geq v\}
 \qquad(0<v<1).
\]
The set is nonempty because \(F_D(D)=1\).
Its infimum belongs to it: if the infimum is smaller than
\(D\), points of the set approach it from above, and right
continuity implies that its \(F_D\)-value is at least \(v\);
if the infimum is \(D\), the same conclusion follows from
\(F_D(D)=1\). Therefore, for \(0\leq x\leq D\),
\(Q_D(v)\leq x\) holds if and only if \(v\leq F_D(x)\).
These equivalences make \(Q_D\) measurable and show that its
pushforward probability \(\varpi_D\) has cumulative
distribution \(F_D\). Its support is contained in \([0,D]\).
For \(0<u\leq D\), continuity from below of the measure and
Lemma~\ref{inv:envelope-regularity} give
\begin{equation}
 \varpi_D([0,u))
 =\sup_{0\leq x<u}F_D(x)
 =\sup_{0\leq x<u}\widehat b_+(x)
 =\widehat b(u).
 \label{inv:open-cdf}
\end{equation}

Let \(T=[0,\infty)\) and \(G=[D,\infty)\), with the usual
ray metrics, ancestor order given by the usual order of real
numbers, and heights \(h_T(x)=x\), \(h_G(y)=y\).
They fit the required geometric setting: choose compact cores
\([0,D]\) and \(\{D\}\), respectively, and attach their
upper rays at height \(D\). Put \(\mu=\varpi_D\) and
\(\nu=\delta_D\).

An \(e\)-interleaving must send the source point of height zero
to a target point of height \(e\). Every target height is at
least \(D\), so \(e\geq D\). Conversely, the maps
\(A(x)=x+D\) and \(B(y)=y+D\) are continuous,
ancestor preserving, and have exact height shift \(D\).
Both compositions add \(2D\). They form a
\(D\)-interleaving, proving \(d_I(T,G)=D\).

The erased source ray starts at height \(s\), and the erased
target ray starts at \(D+s\). Each has one erased leaf. Their
descendant masses are
\(\varpi_D([0,s])\) and one. Thus
\(\eta(s)=\varpi_D([0,s])\).
If \(0<s<D\) and \(s\leq s_0\), this quantity is
\(\widehat b_+(s)\geq b(s)\). If \(s\geq D\), it is one and is
again at least \(b(s)\). Hence the required profile holds at
every prescribed scale, including all endpoints.

Every coupling with second marginal \(\delta_D\) is
\(\varpi_D\otimes\delta_D\). Indeed, it gives mass zero
to the complement of \(T\times\{D\}\), and its mass on
each set \(Y_0\times\{D\}\), with \(Y_0\subseteq T\) Borel, is its first
marginal mass \(\varpi_D(Y_0)\). These values determine the coupling.
Under the product of this coupling with itself, let \(X,X'\)
denote the two independent source coordinates. The source
LCA kernel is \(\max\{X,X'\}\), and the target LCA kernel
is \(D\). Since \(0\leq X,X'\leq D\), their discrepancy is
\[
 Z_D=D-\max\{X,X'\}.
\]
For \(0\leq t<D\), independence and
\eqref{inv:open-cdf} show
\[
 \mathbb P(Z_D>t)
 =\mathbb P(X<D-t,\ X'<D-t)
 =\varpi_D([0,D-t))^2
 =\widehat b(D-t)^2.
\]
For \(t\geq D\), both sides are zero. This proves all
claimed equalities.
\end{proof}

\begin{corollary}[Sharp domination for every monotone loss]
\label{inv:all-losses}
Let \(Z_D\) be the bounded random variable constructed in the
proof of Theorem~\ref{inv:tail}. For every finite-valued,
nonnegative, nondecreasing loss \(\varphi\) with
\(\varphi(0)=0\), every coupling of every pair satisfying
\eqref{inv:profile-assumption} obeys
\begin{equation}
 C_\varphi(\pi)\geq\mathbb E[\varphi(Z_D)].
 \label{inv:all-loss-bound}
\end{equation}
The expectation on the right is finite. The measured rays in
Theorem~\ref{inv:tail} attain equality simultaneously for all
these losses.
\end{corollary}
\begin{proof}
The tail inequality proves
\(\mathbb P_\pi(\Delta>a)\geq\mathbb P(Z_D>a)\)
for every \(a\geq0\).
For \(a>0\), choose integers \(n\) large enough that
\(a-1/n\geq0\). The events
\(\{\Delta>a-1/n\}\) decrease to \(\{\Delta\geq a\}\),
and the corresponding events for \(Z_D\) decrease to
\(\{Z_D\geq a\}\). Continuity from above of probability
therefore also gives
\(\mathbb P_\pi(\Delta\geq a)\geq\mathbb P(Z_D\geq a)\).

Fix \(v\geq0\). By monotonicity of \(\varphi\), its
superlevel set \(\{x\geq0:\varphi(x)>v\}\) is an upper
interval. It does not contain zero because \(\varphi(0)=0\).
If it is nonempty, its infimum is some \(a\geq0\), and the
set is either \((a,\infty)\) or \([a,\infty)\). In the
second case \(a>0\). This assertion follows directly from
upward closure: each point greater than the infimum lies above
some point of the set, so it too belongs to the set; the infimum
itself may or may not belong. The open- and closed-tail
inequalities just proved consequently imply
\[
 \mathbb P_\pi(\varphi(\Delta)>v)
 \geq\mathbb P(\varphi(Z_D)>v).
\]
The same inequality is automatic when the superlevel set is
empty. Finally the identity
\(r=\int_0^\infty\mathbf1_{\{v<r\}}\,dv\), valid for
every \(r\in[0,\infty]\), and Tonelli's theorem give
\[
 C_\varphi(\pi)
 =\int_0^\infty\mathbb P_\pi(\varphi(\Delta)>v)\,dv
 \geq\int_0^\infty\mathbb P(\varphi(Z_D)>v)\,dv
 =\mathbb E[\varphi(Z_D)].
\]
Since \(0\leq Z_D\leq D\), this last expectation is at
most \(\varphi(D)<\infty\). Equality for the measured rays
follows because their discrepancy has exactly the law of \(Z_D\).
No continuity convention for \(\varphi\) has been imposed.
\end{proof}

\begin{theorem}[The exact inverse modulus]
\label{inv:sharp-inverse}
For \(q>0\) and \(\ell\geq0\), define
\begin{equation}
 \mathcal F_{q,b}(\ell)
 =q\int_0^\ell t^{q-1}\widehat b(\ell-t)^2\,dt.
 \label{inv:general-energy-modulus}
\end{equation}
This is a continuous, strictly increasing bijection from
\([0,\infty)\) onto \([0,\infty)\), with
\(\mathcal F_{q,b}(0)=0\). Every pair satisfying
\eqref{inv:profile-assumption} obeys
\begin{equation}
 d_I(T,G)\leq
 \mathcal F_{q,b}^{-1}\bigl((2W_q)^q\bigr).
 \label{inv:exact-inverse}
\end{equation}
For an infinite argument, the inverse is understood to equal
\(+\infty\). For every finite value of its argument, equality
is attained by a pair of rays satisfying the same prescribed
lower-profile bounds.
Thus no smaller bound depending only on \(q\), \(b\),
\(s_0\), and \(W_q\) is valid for this class.
\end{theorem}
\begin{proof}
\emph{Step 1: the energy of every coupling.} For a nonnegative number \(z\) and \(q>0\) one has \(z^q=\int_0^z q t^{q-1}\,dt=\int_0^\infty qt^{q-1}\mathbf1_{\{z>t\}}\,dt\); the integrand is locally integrable even for \(q<1\), because \(\int_0^Mqt^{q-1}\,dt=M^q<\infty\). Applying this to \(z=\Delta\), then Tonelli's theorem and Theorem~\ref{inv:tail},
\begin{align*}
 C_q(\pi)
 &=\mathbb E_\pi\Bigl[\int_0^\infty qt^{q-1}\mathbf1_{\{\Delta>t\}}\,dt\Bigr]
 =q\int_0^\infty t^{q-1}\mathbb P_\pi(\Delta>t)\,dt\\
 &\geq q\int_0^D t^{q-1}\widehat b(D-t)^2\,dt
 =\mathcal F_{q,b}(D).
\end{align*}
The left side may be infinite.

\emph{Step 2: \(\mathcal F_{q,b}\) is finite and strictly increasing.} Since \(0\le\widehat b\le1\),
\[
 0\le\mathcal F_{q,b}(\ell)\le q\int_0^\ell t^{q-1}\,dt=\ell^q .
\]
Let \(0\leq \ell_1<\ell_2\). Then
\[
 \mathcal F_{q,b}(\ell_2)-\mathcal F_{q,b}(\ell_1)
 =q\int_0^{\ell_1}t^{q-1}\bigl(\widehat b(\ell_2-t)^2-\widehat b(\ell_1-t)^2\bigr)\,dt
 +q\int_{\ell_1}^{\ell_2}t^{q-1}\widehat b(\ell_2-t)^2\,dt .
\]
The first integral is nonnegative because \(\widehat b\) is nondecreasing. In the second, \(t>0\) and \(\widehat b(\ell_2-t)>0\) at every point of the open interval \((\ell_1,\ell_2)\), and a nonnegative measurable function that is positive on an interval of positive length has positive integral: the sets on which it is at least \(1/n\) cover the interval, so one of them has positive measure. Hence \(\mathcal F_{q,b}(\ell_2)>\mathcal F_{q,b}(\ell_1)\).

\emph{Step 3: continuity.} Let \(\ell_n\to\ell\) and choose a finite \(M\) larger than \(\ell\) and than all \(\ell_n\). Since \(\widehat b(u)=0\) for \(u\leq0\),
\[
 \mathcal F_{q,b}(\ell_n)=q\int_0^M t^{q-1}\widehat b(\ell_n-t)^2\,dt .
\]
A monotone function has at most countably many discontinuities: each discontinuity has a positive jump, its open jump interval contains a rational number, and disjoint jump intervals contain distinct rationals. Thus \(\widehat b(\ell_n-t)\to \widehat b(\ell-t)\) for all \(t\) outside a countable set. The integrands are dominated by the integrable function \(qt^{q-1}\) on \((0,M)\), and dominated convergence gives \(\mathcal F_{q,b}(\ell_n)\to\mathcal F_{q,b}(\ell)\).

\emph{Step 4: \(\mathcal F_{q,b}\) is a bijection of \([0,\infty)\).} For \(\ell>s_0\) and \(0<t<\ell-s_0\), the scale \(s_0\) is admissible in the supremum defining \(\widehat b(\ell-t)\), so \(\widehat b(\ell-t)\ge b(s_0)\) and
\[
 \mathcal F_{q,b}(\ell)
 \geq b(s_0)^2q\int_0^{\ell-s_0}t^{q-1}\,dt
 =b(s_0)^2(\ell-s_0)^q .
\]
Since \(b(s_0)>0\), the right side tends to infinity with \(\ell\). Together with \(\mathcal F_{q,b}(0)=0\), continuity and strict increase, the intermediate value theorem shows that \(\mathcal F_{q,b}\) is a bijection of \([0,\infty)\) onto itself.

\emph{Step 5: the inverse bound.} Taking the positive \(q\)th root is increasing and continuous, so it commutes with the infimum of a nonempty set of numbers in \([0,\infty]\); hence
\[
 (2W_q)^q=\inf_{\pi\in\Pi(\mu,\nu)}C_q(\pi)\geq\mathcal F_{q,b}(D)
\]
by Step~1. If \(W_q\) is finite, applying the increasing inverse gives \eqref{inv:exact-inverse}; the infinite case is automatic.

\emph{Step 6: equality.} For the measured rays of Theorem~\ref{inv:tail} the coupling is unique and \(\mathbb P(\Delta>t)=\widehat b(D-t)^2\) for \(0\le t<D\), while \(\mathbb P(\Delta>t)=0\) for \(t\ge D\). The computation of Step~1 therefore gives
\[
 (2W_q)^q=C_q(\pi)=q\int_0^D t^{q-1}\widehat b(D-t)^2\,dt=\mathcal F_{q,b}(D),
 \qquad d_I(T,G)=D=\mathcal F_{q,b}^{-1}\bigl((2W_q)^q\bigr).
\]
Since \(\mathcal F_{q,b}\) is onto, these examples attain every finite argument of the inverse, and a smaller value at any argument would fail for the corresponding example.
\end{proof}

\paragraph{Relation to optimization at one scale.}
For each \(0<s\leq s_0\) and \(\ell>s\), the preceding
argument over \(0<t<\ell-s\) gives
\[
 \mathcal F_{q,b}(\ell)\geq b(s)^2(\ell-s)^q.
\]
For \(\ell\leq s\) the same statement with \((\ell-s)_+\) is
automatic. Consequently the exact inverse bound implies every
one-scale bound
\(D\leq s+2b(s)^{-2/q}W_q\), and hence their infimum.
The new modulus uses the compatible tail bounds for all scales
of the same coupling before taking the infimum over couplings.
It is not obtained by adding inequalities having the same energy
on their right sides.

\subsection{Polynomial profiles: sharp constants and the exact cutoff}
\label{inv:polynomial}

For a power-law profile the envelope is explicit, the modulus becomes an incomplete beta integral, and inverting it gives a H\"older bound whose constant is optimal below an explicit cutoff.

Let \(c>0\), \(\alpha>0\), and \(s_0>0\), and assume
\[
 \eta(s)\geq c s^\alpha\qquad(0<s\leq s_0).
\]
Necessarily \(c s_0^\alpha\leq1\), since \(\eta(s_0)\leq1\).
Put \(r=2\alpha\), and for positive \(a_1,a_2\) define the
beta integral by
\[
 \operatorname{Beta}(a_1,a_2)=\int_0^1u^{a_1-1}(1-u)^{a_2-1}\,du.
\]
Both endpoint singularities are integrable because the two
parameters are positive.

\begin{corollary}[Exact polynomial-profile energy and inverse]
\label{inv:polynomial-inverse}
Define
\begin{equation}
 \mathcal F(\ell)
 =c^2q\int_0^\ell t^{q-1}\min\{s_0,\ell-t\}^{r}\,dt.
 \label{inv:polynomial-energy}
\end{equation}
Then \(D\leq\mathcal F^{-1}((2W_q)^q)\), and this inverse
bound is sharp at every finite argument. More explicitly,
\begin{equation}
 \mathcal F(\ell)=
 \begin{cases}
 c^2q\operatorname{Beta}(q,r+1)\ell^{q+r},&0\leq\ell\leq s_0,\\[2pt]
 \displaystyle
 c^2s_0^r(\ell-s_0)^q+
 c^2q \ell^{q+r}\int_{1-s_0/\ell}^1u^{q-1}(1-u)^r\,du,
 &\ell>s_0.
 \end{cases}
 \label{inv:cutoff-beta}
\end{equation}
Every coupling also satisfies, for every finite nonnegative
nondecreasing loss \(\varphi\) with \(\varphi(0)=0\),
\begin{equation}
 C_\varphi(\pi)
 \geq c^2r\int_0^{\min\{D,s_0\}}
             \varphi(D-u)u^{r-1}\,du.
 \label{inv:polynomial-all-loss}
\end{equation}
Equality is attained simultaneously in these energy formulas
by the ray examples described below.
\end{corollary}
\begin{proof}
For the profile \(b(s)=cs^\alpha\), continuity and increase
give
\(\widehat b(u)=c\min\{u,s_0\}^\alpha\) for \(u>0\).
Inserting this formula into \eqref{inv:general-energy-modulus}
gives \eqref{inv:polynomial-energy}. Theorem~\ref{inv:sharp-inverse}
proves the inverse assertion and its sharpness.

If \(0<\ell\leq s_0\), then \(\ell-t\leq s_0\) throughout
the integral. Substitution \(u=t/\ell\), with
\(dt=\ell\,du\), gives
\[
 q\int_0^\ell t^{q-1}(\ell-t)^r\,dt
 =q \ell^{q+r}\int_0^1u^{q-1}(1-u)^r\,du
 =q\operatorname{Beta}(q,r+1)\ell^{q+r}.
\]
At \(\ell=0\), both sides are zero.
If \(\ell>s_0\), split the integral at \(t=\ell-s_0\).
The first part is
\(q s_0^r\int_0^{\ell-s_0}t^{q-1}\,dt=s_0^r(\ell-s_0)^q\).
In the second part \(\ell-t\leq s_0\), and the same substitution
\(u=t/\ell\) gives the incomplete beta integral in
\eqref{inv:cutoff-beta}. This proves the displayed formula in
both regimes and at their common boundary.

To make equality and the all-loss formula explicit, put
\(a=\min\{D,s_0\}\). For \(D>0\), the source measure in
the ray construction is
\begin{equation}
 d\mu(x)=c\alpha x^{\alpha-1}\mathbf1_{(0,a)}(x)\,dx
              +(1-ca^\alpha)\,d\delta_D(x),
 \qquad \nu=\delta_D.
 \label{inv:polynomial-rays}
\end{equation}
The density has mass
\(c\alpha\int_0^a x^{\alpha-1}\,dx=ca^\alpha\leq1\),
so this is a probability. Its discrepancy \(Z_D\) has tail
\(c^2\min\{s_0,D-t\}^r\) for \(0\leq t<D\).
It has an atom of mass \(1-c^2a^r\) at zero and, on
\(D-a<t<D\), the density
\(c^2r(D-t)^{r-1}\). These statements follow by
differentiating the continuous tail on that interval; the total
density mass is
\(c^2r\int_0^a u^{r-1}\,du=c^2a^r\), so there is no
additional mass. The endpoint \(t=D-a\) has no atom because
the two tail formulas agree there, and the endpoint \(D\)
has no atom because \(r>0\).
Since \(\varphi(0)=0\), the expectation of \(\varphi(Z_D)\)
is therefore
\[
 c^2r\int_{D-a}^D\varphi(t)(D-t)^{r-1}\,dt
 =c^2r\int_0^a\varphi(D-u)u^{r-1}\,du.
\]
Corollary~\ref{inv:all-losses} proves
\eqref{inv:polynomial-all-loss}. The ray construction attains
equality for every such loss. The case \(D=0\) again has
zero distortion and a zero integral.
\end{proof}

\begin{corollary}[The sharp H\"older prefactor]
\label{inv:sharp-holder}
Let \(q>0\), \(\alpha>0\), \(r=2\alpha\), and define
\begin{align}
 W_0&=\frac12c^{2/q}s_0^{1+r/q}
                       \bigl(q\operatorname{Beta}(q,r+1)\bigr)^{1/q},
 \label{inv:holder-threshold}\\
 \Theta_{q,\alpha}&=
 \left(\frac{2^q}{q\operatorname{Beta}(q,2\alpha+1)}\right)^{1/(q+2\alpha)}.
 \label{inv:holder-constant}
\end{align}
Whenever \(0\leq W_q\leq W_0\),
\begin{equation}
 D\leq \Theta_{q,\alpha}\,
 c^{-2/(q+2\alpha)}W_q^{q/(q+2\alpha)}.
 \label{inv:sharp-holder-bound}
\end{equation}
For every fixed admissible \(c,s_0\), equality is attained
for every \(0\leq W_q\leq W_0\). In particular the
prefactor in \eqref{inv:holder-constant} cannot be decreased.
For \(W_q>W_0\), the exact statement is the inverse of the
second branch in \eqref{inv:cutoff-beta}, rather than an
unqualified continuation of the power formula.
\end{corollary}
\begin{proof}
The first branch of \eqref{inv:cutoff-beta} gives
\[
 \mathcal F(s_0)
 =c^2q\operatorname{Beta}(q,r+1)s_0^{q+r}
 =(2W_0)^q.
\]
If \(W_q\leq W_0\), monotonicity of \(\mathcal F^{-1}\)
gives
\(D\leq\mathcal F^{-1}((2W_q)^q)\leq s_0\).
The applicable branch is therefore the first one, and
\[
 c^2q\operatorname{Beta}(q,r+1)D^{q+r}\leq(2W_q)^q.
\]
Taking the positive \((q+r)\)th root, and substituting
\(r=2\alpha\), gives exactly
\eqref{inv:sharp-holder-bound}. If \(W_q=0\), the same
inequality forces \(D=0\), so no positive-power division
has been used in that case.

For \(0<D\leq s_0\), the ray example
\eqref{inv:polynomial-rays} has exactly
\(W_q=\mathcal F(D)^{1/q}/2\), and hence equality in the
displayed H\"older bound. Strict increase and continuity of
\(\mathcal F\) imply that these values range over
\((0,W_0]\); \(D=0\) supplies the remaining endpoint.
If a smaller prefactor were valid, any positive equality
example would contradict it. If \(W_q>W_0\), the argument
of the inverse exceeds \(\mathcal F(s_0)\), so its unique
preimage lies above \(s_0\), where the second branch applies.
\end{proof}

\paragraph{Why tail integration strictly improves one-scale optimization.}
For comparison, the exact minimization of
\(s+2c^{-2/q}W_qs^{-r/q}\) over all positive scales, when
its minimizer is allowed, gives the coefficient
\[
 \Theta^{\mathrm{one}}_{q,r}
 =\left(
 \frac{2^q(q+r)^{q+r}}{q^q r^r}
 \right)^{1/(q+r)}.
\]
This can also be seen by maximizing the one-scale energy lower
bound \(c^2s^r(D-s)^q\) for \(0<s<D\): after setting
\(u=s/D\), differentiation of
\(u^r(1-u)^q\) shows that its unique maximum is
\(r^r q^q/(q+r)^{q+r}\), at \(u=r/(q+r)\).
The new coefficient is strictly smaller because
\begin{equation}
 q\operatorname{Beta}(q,r+1)>
 \frac{q^q r^r}{(q+r)^{q+r}}.
 \label{inv:strict-beta-improvement}
\end{equation}
To verify this strict inequality without estimating special
functions, put \(v=q/(q+r)\in(0,1)\). Since
\((1-t)^r>(1-v)^r\) for \(0<t<v\),
\[
 \begin{split}
 q\operatorname{Beta}(q,r+1)
 &=\int_0^1qt^{q-1}(1-t)^r\,dt\\
 &>\int_0^vqt^{q-1}(1-v)^r\,dt
 =v^q(1-v)^r
 =\frac{q^q r^r}{(q+r)^{q+r}}.
 \end{split}
\]
The strict sign follows already on \((0,v)\), whose weight
\(qt^{q-1}\) is positive and integrable; the omitted part is
also nonnegative. The coefficient obtained in the same way from the
additive error \(3s/2\) of the projection route of
Section~\ref{p3:section} contains the additional factor
\((3/2)^{r/(q+r)}\), so it is larger still.

\paragraph{A closed-form example.}
When \(q=2\) and \(\alpha=1\), one has
\(2\operatorname{Beta}(2,3)=2\cdot\frac{1!\,2!}{4!}=1/6\), and
\[
 \mathcal F(\ell)=
 \begin{cases}
 c^2\ell^4/6,&0\leq\ell\leq s_0,\\
 c^2\bigl(s_0^2\ell^2-\tfrac43s_0^3\ell+\tfrac12s_0^4\bigr),
       &\ell>s_0.
 \end{cases}
\]
The second formula follows by integrating
\(2\int_0^{s_0}(\ell-u)u^2\,du
=2\ell s_0^3/3-s_0^4/2\) and adding
\(s_0^2(\ell-s_0)^2\). Thus the exact inverse is
\[
 D\leq
 \begin{cases}
 24^{1/4}c^{-1/2}W_2^{1/2},
       &0\leq W_2\leq c s_0^2/(2\sqrt6),\\[2pt]
 \displaystyle
 s_0\left(\frac23+
       \sqrt{\frac{4W_2^2}{c^2s_0^4}-\frac1{18}}\right),
       &W_2>c s_0^2/(2\sqrt6).
 \end{cases}
\]
In the second regime, dividing the quadratic energy equation
by \(c^2s_0^4\) and completing the square gives
\((D/s_0-2/3)^2=4W_2^2/(c^2s_0^4)-1/18\).
The positive square root is the appropriate one because
\(D/s_0>1\). Both branches equal \(s_0\) at the boundary.
The sharp local prefactor is \(24^{1/4}\), compared with
\(2\sqrt2\) from one-scale optimization of
Corollary~\ref{p3:power-bounds}, and \(2\sqrt3\) from the same
optimization with the additive coefficient \(3/2\) of the projection route.

\subsection{Endpoint statements and the scope of sharpness}
\label{inv:endpoints}

Two endpoints of the theory deserve separate statements: the mass exponent $\alpha=0$ and the essential supremum $q=\infty$. The subsection ends with the extension of sharpness to non-atomic measures.

\begin{corollary}[The zero mass exponent]
\label{inv:alpha-zero}
If \(\eta(s)\geq c\) on \((0,s_0]\), where
\(0<c\leq1\), then for every \(q>0\),
\[
 D\leq2c^{-2/q}W_q.
\]
The constant is sharp, and for every monotone loss allowed above,
\(C_\varphi(\pi)\geq c^2\varphi(D)\).
\end{corollary}
\begin{proof}
The constant profile has \(\widehat b(u)=c\) for every \(u>0\).
Hence \(\mathcal F_{q,b}(\ell)=c^2\ell^q\), proving the power
bound by Theorem~\ref{inv:sharp-inverse}. In the equality
construction, \(\mu=c\delta_0+(1-c)\delta_D\) and
\(\nu=\delta_D\). Its discrepancy equals \(D\) with
probability \(c^2\) and zero otherwise. Its energy is
therefore \(c^2\varphi(D)\) for every allowed loss.
Corollary~\ref{inv:all-losses} proves the general lower bound,
and the same example proves sharpness.
\end{proof}

\begin{corollary}[The essential-supremum endpoint]
\label{inv:infinity}
Under \eqref{inv:profile-assumption},
\[
 D\leq2\GW_\infty(T,\mu;G,\nu),
\]
and the coefficient two is sharp.
\end{corollary}
\begin{proof}
If \(D>0\), then for every \(0\leq t<D\),
Theorem~\ref{inv:tail} gives
\(\mathbb P_\pi(\Delta>t)\geq \widehat b(D-t)^2>0\).
By the definition of essential supremum, this implies
\(\operatorname{ess\,sup}_{\mathbb P_\pi}\Delta\geq D\)
for every coupling. Taking the infimum over couplings and
retaining the exterior factor \(1/2\) proves the claim.
The case \(D=0\) is immediate. In the ray examples,
\(0\leq Z_D\leq D\), and its tail is positive below
\(D\); hence its essential supremum is exactly \(D\).
The unique coupling therefore gives
\(\GW_\infty=D/2\), proving sharpness for \(D>0\).
\end{proof}

\begin{proposition}[Sharpness persists with non-atomic measures]
\label{inv:nonatomic-sharpness}
Fix \(c>0\), \(\alpha>0\), \(s_0>0\) with
\(c s_0^\alpha\leq1\), and fix \(q>0\).
For every \(D>0\), there are pairs of rays with interleaving
distance exactly \(D\), non-atomic probabilities having full
support on their respective compact cores, and profile at least
\(cs^\alpha\) on \((0,s_0]\), for which
\[
 \GW_q\longrightarrow\frac12\mathcal F(D)^{1/q}.
\]
In particular, the sharp H\"older prefactor in
Corollary~\ref{inv:sharp-holder} cannot be decreased even after
requiring both probabilities to be non-atomic and to have full
support on their chosen compact cores. This statement does not
require a common underlying measure, a common height range, or
fixed compact cores across the approximating sequence.
\end{proposition}
\begin{proof}
Put \(a=\min\{D,s_0\}\) and \(p=ca^\alpha\).
The equality source measure is the density
\(c\alpha x^{\alpha-1}\) on \((0,a)\), together with an
atom of mass \(1-p\) at \(D\).
If \(p<1\), replace this atom by \((1-p)\upsilon_n\), for
integers \(n\geq2\), where
\[
 \upsilon_n=(1-1/n)\,\mathrm{Unif}[D-D/n,D]
                    +(1/n)\,\mathrm{Unif}[0,D].
\]
Here \(\mathrm{Unif}[a_1,a_2]\), for \(a_1<a_2\), denotes
Lebesgue measure on that interval divided by its length.
The resulting \(\mu_n\) is non-atomic and has full support
on the compact core \([0,D]\), because its last uniform
component has positive density there. For \(s<D\), moving
mass from \(D\) into \([0,D]\) cannot decrease
\(\mu_n([0,s])\) relative to the equality source measure.
For \(s\geq D\), that mass is one. Hence all the required
source profile inequalities remain valid.

If \(p=1\), no atom needs to be replaced. Keep the source
measure fixed and choose its compact core to be \([0,a]\).
The density is positive at every point of \((0,a)\), so it
has full support on this core and is non-atomic. This choice is
allowed also when \(a=s_0<D\): adjoining the upper ray to
the core still gives the same entire source tree
\([0,\infty)\). Thus this boundary case does not require
putting artificial mass into the interval \((s_0,D)\).

For the target, put \(\sigma_n=c^{-1/\alpha}/n\)
and use the probability \(\nu_n\) on
\([D,D+\sigma_n]\) with density
\[
 \alpha\sigma_n^{-\alpha}(y-D)^{\alpha-1}
              \mathbf1_{(D,D+\sigma_n)}(y).
\]
It is non-atomic and has full support on the indicated compact
core. For \(0<s\le\sigma_n\) its mass below height \(D+s\) is
\[
 \int_D^{D+s}\alpha\sigma_n^{-\alpha}(y-D)^{\alpha-1}\,dy=\Bigl(\frac s{\sigma_n}\Bigr)^\alpha ,
\]
and for \(s\ge\sigma_n\) it is one; in both cases it equals
\(\min\{(s/\sigma_n)^\alpha,1\}\).
If \(s\leq\sigma_n\), this is at least
\(cs^\alpha\), because \(\sigma_n^{-\alpha}\geq c\).
If \(s\geq\sigma_n\) and \(s\leq s_0\), it is
one, which is at least \(cs^\alpha\). This verifies all
target scale inequalities. The underlying target tree is still
the ray \([D,\infty)\), so the distance of each pair is
exactly \(D\), independently of its measures.

The measures \(\upsilon_n\) converge weakly to \(\delta_D\).
To check this directly, integrate a continuous function on
\([0,D]\). Its oscillation on \([D-D/n,D]\) tends to
zero by uniform continuity, while the weight of the other
component is \(1/n\) and its integral is uniformly bounded.
Thus its \(\upsilon_n\)-integral tends to its value at \(D\).
It follows that \(\mu_n\) converges weakly to the equality
source measure \(\mu\), including the case where the source
measure was kept fixed. The same uniform-continuity argument
on the shrinking interval \([D,D+\sigma_n]\) gives
\(\nu_n\to\delta_D\) weakly.

Let \(\pi_n=\mu_n\otimes\nu_n\).
All these measures are supported in a fixed compact rectangle,
and \(\pi_n\otimes\pi_n\) converges weakly to
\((\mu\otimes\delta_D)\otimes(\mu\otimes\delta_D)\).
For completeness, convergence first holds for finite products
of continuous functions of the four separate coordinates,
because their integrals factor into convergent marginal
integrals. Finite sums of these products form an algebra
containing constants and separating points of the compact
rectangle. The Stone--Weierstrass theorem approximates every
continuous function uniformly by such sums; the approximation
error bounds the integral error against every probability.
This proves the stated product convergence.
The function
\( |\max\{x,x'\}-\max\{y,y'\}|^q\) is bounded and
continuous on this fixed compact rectangle for every \(q>0\).
Consequently
\[
 C_q(\pi_n)\longrightarrow\mathcal F(D).
\]
The universal bound already proved gives
\(\mathcal F(D)^{1/q}/2\leq\GW_q(T,\mu_n;G,\nu_n)\),
whereas the explicit admissible coupling \(\pi_n\) gives
\(\GW_q(T,\mu_n;G,\nu_n)\leq C_q(\pi_n)^{1/q}/2\).
The squeeze theorem proves the asserted limit.

Finally choose \(0<D<s_0\). The limiting value of \(\GW_q\)
is strictly below \(W_0\), so the sequence lies in the
H\"older regime for all sufficiently large \(n\).
If a smaller prefactor held for the stated non-atomic class,
apply it to this sequence and pass to the limit. The limit is
the positive equality example of Corollary~\ref{inv:sharp-holder},
which would then satisfy the same inequality with a strictly
smaller prefactor, a contradiction.
\end{proof}

\subsection{Sharpness in a fixed normalized functional class}
\label{inv:normalized}

The ray examples identify the exact modulus in the general
profile class. A different construction shows that the sharp
local H\"older prefactor persists under considerably stronger
simultaneous restrictions: both trees can come from functions
on the same interval, their input probability can be fixed,
their height ranges can both be \([0,1]\), their Lipschitz
constants can be at most two, and both induced probabilities
can be non-atomic and have full support on their compact cores.
The two leaf births and the merger can also have distinct
heights. In the case \(\alpha=1\), the fixed input
probability below is exactly Lebesgue probability.

\begin{theorem}[Sharp normalized prefactor with non-atomic measures]
\label{inv:normalized-sharp-holder}
Fix \(\alpha>0\). There is a fixed non-atomic full-support
probability \(\omega_\alpha^*\) on \([0,1]\), a fixed
piecewise-linear function \(f_*:[0,1]\to[0,1]\), and
piecewise-linear functions \(g_{\delta,\lambda}:[0,1]\to[0,1]\)
for
\[
 0<\delta<1/8,\qquad 0<\lambda\leq1/2,
\]
with the following properties. Every function is
\(2\)-Lipschitz and has range exactly \([0,1]\).
The induced merge trees, with their upper rays, have two leaves
and one merger, with distinct critical heights, and
\begin{equation}
 d_I(T_*,T_{\delta,\lambda})=\delta,\qquad
 \eta_{\delta,\lambda}(s)=\frac12s^\alpha
                    \quad(0<s\leq1/4).
 \label{inv:normalized-geometry}
\end{equation}
Both probabilities induced by the same \(\omega_\alpha^*\)
are non-atomic and have full support on their compact cores.
The coupling induced by matching each input point with itself,
denoted \(\pi_{\delta,\lambda}\), satisfies, for every
\(q>0\),
\begin{equation}
 C_q(\pi_{\delta,\lambda})
 =\frac14(1-\lambda)^{-2\alpha}
       q\operatorname{Beta}(q,2\alpha+1)\delta^{q+2\alpha}.
 \label{inv:normalized-energy}
\end{equation}
Consequently, for each fixed \(\delta\) and \(q>0\),
\begin{equation}
 \lim_{\lambda\downarrow0}
 \GW_q(T_*,T_{\delta,\lambda})
 =\frac12\left(\frac14q\operatorname{Beta}(q,2\alpha+1)\right)^{1/q}
                  \delta^{1+2\alpha/q}.
 \label{inv:normalized-gw-limit}
\end{equation}
Thus the prefactor \(\Theta_{q,\alpha}\) in
\eqref{inv:holder-constant} is optimal even within this fixed
normalized functional class, with \(c=1/2\) and
\(s_0=1/4\). The exponent \(q/(q+2\alpha)\) is also
optimal in this class. At the essential-supremum endpoint,
\begin{equation}
 \GW_\infty(T_*,T_{\delta,\lambda})=\delta/2
 \label{inv:normalized-infinity}
\end{equation}
for every displayed pair of parameters.
\end{theorem}
\begin{proof}
\textbf{A fixed common probability and the functions.}
Define \(\omega_\alpha^*\) by its Lebesgue density
\[
 \frac{d\omega_\alpha^*}{dx}(x)=
 \begin{cases}
 \alpha2^{\alpha-1}x^{\alpha-1},&0<x<1/2,\\
 \alpha2^{\alpha-1}(1-x)^{\alpha-1},&1/2<x<1.
 \end{cases}
\]
Each half has mass
\(2^{\alpha-1}(1/2)^\alpha=1/2\), so this is a
probability. Its absolute continuity makes it non-atomic.
Its density is positive on the interiors of both halves;
therefore every nonempty relatively open interval has positive
mass, proving full support. When \(\alpha=1\), both
density formulas equal one. None of these definitions depends
on \(\delta\), \(\lambda\), or \(q\).

Put \(h_*=1/4\), and for \(0\leq t\leq1\) set
\[
 \chi(t)=
 \begin{cases}
 h_*+t,&0\leq t\leq1/4,\\
 (2/3)t+1/3,&1/4\leq t\leq1.
 \end{cases}
\]
The two values at \(t=1/4\) are both \(1/2\),
so \(\chi\) is continuous. Both slopes are positive,
\(\chi(0)=h_*\), and \(\chi(1)=1\).
Define
\[
 f_*(x)=
 \begin{cases}
 2x,&0\leq x\leq1/2,\\
 \chi(2(1-x)),&1/2\leq x\leq1.
 \end{cases}
\]
At \(x=1/2\), both values are one.
For the displayed \(\delta,\lambda\), put
\(a=\delta/(1-\lambda)\). Since
\(1-\lambda\geq1/2\) and \(\delta<1/8\),
one has \(0<a\leq2\delta<1/4\).
Define the strictly increasing function
\[
 \chi_{\delta,\lambda}(t)=
 \begin{cases}
 h_*+\delta+\lambda t,&0\leq t\leq a,\\
 \chi(t),&a\leq t\leq1,
 \end{cases}
\]
and set
\[
 g_{\delta,\lambda}(x)=
 \begin{cases}
 2x,&0\leq x\leq1/2,\\
 \chi_{\delta,\lambda}(2(1-x)),&1/2\leq x\leq1.
 \end{cases}
\]
At \(t=a\), the first formula is
\(h_*+\delta+\lambda a=h_*+a=\chi(a)\), because
\((1-\lambda)a=\delta\) and \(a<1/4\).
Thus the new function is continuous as well. It is strictly
increasing as a function of \(t\), since each slope is
positive and the formulas agree at their joins.

The slopes in the input variable \(x\) are drawn from
\(2,-4/3,-2\) for \(f_*\), and from
\(2,-4/3,-2,-2\lambda\) for \(g_{\delta,\lambda}\).
Each has absolute value at most two. Partitioning any input
interval at the finitely many breakpoints and adding the
absolute changes proves the global \(2\)-Lipschitz bound.
The common left branch runs from zero to one. The right branch
runs strictly downward from one to \(h_*\), or to
\(h_*+\delta<1\), respectively. Hence both ranges are
exactly \([0,1]\).

\textbf{The induced trees and measures.}
Strict monotonicity on the two sides of the unique maximum
at \(x=1/2\) gives two possible sublevel components,
one born at each endpoint. They merge at height one.
Thus the source leaves have heights \(0,h_*\), the target
leaves have heights \(0,h_*+\delta\), and both mergers
have height one. These three critical heights are distinct
in each tree. The branches coming from the left and right halves
of the input interval are called the left and the right branch.
Points on each branch are parametrized by their heights until
the common root at height one; above it lies the upper ray.

The natural map from an input point to its branch point of
height equal to its function value is continuous: it is
continuous on each closed half interval, and their values
agree at the root. It is one-to-one on each half away from
the common root, because the branch functions are strictly
monotone. In particular each geometric point has a finite
input preimage. Pushing forward the non-atomic measure
\(\omega_\alpha^*\) therefore gives a non-atomic measure.
For any relatively open neighborhood of a point in the
compact core, the preimage under this continuous map is
nonempty and relatively open in the input interval.
It has positive \(\omega_\alpha^*\)-mass. This proves
full support of both induced probabilities on their cores.

\textbf{The distance is exactly \(\delta\).}
There is a \(\delta\)-interleaving obtained by sending
every point to the branch with the same name at height
increased by \(\delta\), using the common upper ray
when that height is at least one. The forward map exists
on the source right branch because its minimum height
\(h_*\) is sent to \(h_*+\delta\), the target right birth.
It exists on the left branch because both left births
are zero. The reverse map exists because a target right
height is at least \(h_*+\delta\), whose increase is still
at least the source right birth \(h_*\); the left case is
immediate. These maps agree at the roots and preserve
ancestors. Their exact height shifts make them continuous
by the path-metric calculation used earlier. Until a point
reaches height one, both maps retain its branch. If it
reaches the upper ray, all further ancestors lie on that
common ray. Each composition is therefore precisely the
ancestor at height increased by \(2\delta\). This proves
the upper distance bound.

For the reverse inequality, suppose an \(e\)-interleaving
existed with \(0\leq e<\delta\). The images of the two
source leaves have heights \(e\) and \(h_*+e\), both
strictly below the target right birth \(h_*+\delta\).
Both images must consequently lie on the target left
branch, where they are comparable in the ancestor order.
The reverse map preserves that order. By the return
identities, their images under the reverse map are the
source ancestors of the two leaves at heights \(2e\)
and \(h_*+2e\). These lie strictly below height one, since
\(e<\delta<1/8\) and \(h_*=1/4\). They lie on distinct
source branches and are therefore incomparable. This
contradiction rules out every \(e<\delta\), and proves
the distance equality.

\textbf{The scale masses.}
For \(0\leq u\leq1\), the input measure satisfies
\begin{align*}
 \omega_\alpha^*([0,u/2])
 &=2^{\alpha-1}(u/2)^\alpha=\tfrac12u^\alpha,\\
 \omega_\alpha^*([1-u/2,1])
 &=2^{\alpha-1}(u/2)^\alpha=\tfrac12u^\alpha.
\end{align*}
Fix \(0<s\leq1/4\). In both trees the two branches
remain distinct after erasure: the source right branch
has length \(1-h_*=3/4\), the target right branch has
length \(1-h_*-\delta>5/8\), and the left branch has
length one. The erased leaf on each branch lies exactly
\(s\) above its original leaf. Its descendant fiber is
the segment from that leaf to this height.

On the left branch, the fiber corresponds to
\([0,s/2]\) in the input, in both trees, and has mass
\(s^\alpha/2\). On the source right branch, the fiber
condition is \(\chi(t)\leq h_*+s\), where
\(t=2(1-x)\). Since \(s\leq1/4\), the definition
and strict increase of \(\chi\) make this equivalent
to \(t\leq s\). Its mass is also \(s^\alpha/2\).
For the target right branch, every \(0\leq t\leq s\)
lies in its fiber. Indeed, if \(t\leq a\), then
\(\chi_{\delta,\lambda}(t)-(h_*+\delta)=\lambda t\leq s\).
If \(a\leq t\leq s\leq1/4\), then
\(\chi_{\delta,\lambda}(t)-(h_*+\delta)=t-\delta\leq s\).
This fiber therefore has mass at least \(s^\alpha/2\).
Taking the minimum of the four masses gives exactly
\(\eta_{\delta,\lambda}(s)=s^\alpha/2\).

\textbf{Exact energy of the common-input coupling.}
Couple the two tree points induced by each input point
\(x\), and push forward \(\omega_\alpha^*\) by that
pair of maps. This is a coupling with the claimed
marginals. Two independent draws from it correspond to
two independent input points \(x,x'\).
If both lie on the left half, their kernel values are
unchanged. If they lie on different halves, both kernel
values equal the merger height one. Thus the discrepancy
can be nonzero only when both inputs lie on the right.

In that case put \(t=2(1-x)\) and \(t'=2(1-x')\).
On a single ancestral branch the LCA is the higher of
the two points. Since \(\chi\) and
\(\chi_{\delta,\lambda}\) are strictly increasing,
the two kernel values are
\(\chi(\max\{t,t'\})\) and
\(\chi_{\delta,\lambda}(\max\{t,t'\})\).
Their difference is
\[
 \Delta=\bigl(\delta-(1-\lambda)\max\{t,t'\}\bigr)_+.
\]
To check this formula, when the maximum is at most
\(a<1/4\), the difference of the two branch formulas
is \(\delta-(1-\lambda)\max\{t,t'\}\geq0\).
When it exceeds \(a\), the formulas agree and both
sides of the displayed equality are zero.

For \(0\leq z<\delta\), the event \(\Delta>z\)
is consequently the event that both inputs lie on the
right and both of their \(t\)-coordinates are strictly
below \((\delta-z)/(1-\lambda)\).
This threshold is at most \(a<1/4\).
The preceding input-mass formula, non-atomicity, and
independence therefore give
\begin{equation}
 \mathbb P_{\pi_{\delta,\lambda}}(\Delta>z)
 =\frac14(1-\lambda)^{-2\alpha}
                         (\delta-z)^{2\alpha}.
 \label{inv:normalized-tail}
\end{equation}
The tail is zero for \(z\geq\delta\).
Integrating this exact tail against \(qz^{q-1}\,dz\)
and substituting \(z=\delta u\) gives, for every \(q>0\),
\begin{align*}
 C_q(\pi_{\delta,\lambda})
 &=q\int_0^\delta z^{q-1}\,\frac14(1-\lambda)^{-2\alpha}(\delta-z)^{2\alpha}\,dz\\
 &=\frac14(1-\lambda)^{-2\alpha}\,\delta^{q+2\alpha}\,q\int_0^1u^{q-1}(1-u)^{2\alpha}\,du\\
 &=\frac14(1-\lambda)^{-2\alpha}\,q\operatorname{Beta}(q,2\alpha+1)\,\delta^{q+2\alpha},
\end{align*}
which is \eqref{inv:normalized-energy}.

\textbf{Optimality of the prefactor and exponent.}
Apply the universal lower energy bound to this pair with
\(c=1/2\), \(s_0=1/4\), and
\(D=\delta<s_0\). Since it bounds every coupling,
\[
 \frac12\left(\frac14q\operatorname{Beta}(q,2\alpha+1)\right)^{1/q}
       \delta^{1+2\alpha/q}
 \leq\GW_q(T_*,T_{\delta,\lambda}).
\]
The particular coupling just constructed gives, by
\eqref{inv:normalized-energy},
\[
 \GW_q(T_*,T_{\delta,\lambda})\leq\frac12C_q(\pi_{\delta,\lambda})^{1/q}
 =(1-\lambda)^{-2\alpha/q}\,
 \frac12\left(\frac14q\operatorname{Beta}(q,2\alpha+1)\right)^{1/q}
       \delta^{1+2\alpha/q},
\]
that is, the preceding lower bound multiplied by
\((1-\lambda)^{-2\alpha/q}\).
That factor tends to one as \(\lambda\downarrow0\).
The squeeze theorem proves \eqref{inv:normalized-gw-limit}.

For each fixed \(0<\delta<1/8\), this limit is strictly
below the threshold \(W_0\) for \(c=1/2,s_0=1/4\),
because \(\delta<s_0\) and the first branch of the energy
modulus is strictly increasing. The values of \(\GW_q\)
are therefore in the H\"older regime for sufficiently
small \(\lambda\). If a smaller prefactor than
\(\Theta_{q,\alpha}\) held throughout this normalized class,
apply it to these values and let \(\lambda\downarrow0\).
Equation~\eqref{inv:normalized-gw-limit} would give the
strictly smaller prefactor in a positive equality case of
the sharp formula, a contradiction. This proves optimality
under all the stated simultaneous restrictions.

To verify the exponent assertion directly, hold, for example,
\(\lambda=1/2\) fixed and let \(\delta\downarrow0\).
The explicit coupling gives
\(\GW_q\leq\Gamma_{q,\alpha}\delta^{1+2\alpha/q}\), where the
finite positive constant
\(\Gamma_{q,\alpha}=2^{2\alpha/q}\cdot\frac12\bigl(\frac14q\operatorname{Beta}(q,2\alpha+1)\bigr)^{1/q}\)
depends only on \(q,\alpha\). If an exponent
\(\gamma>q/(q+2\alpha)\) and a finite constant \(M\)
gave \(\delta\leq M\GW_q^\gamma\) for all these
pairs, then
\[
 1\leq M\Gamma_{q,\alpha}^\gamma
        \delta^{\gamma(1+2\alpha/q)-1}.
\]
The exponent on the right is positive by the displayed
assumption on \(\gamma\), so that right side tends to
zero, which is impossible.

Finally \eqref{inv:normalized-tail} is positive at every
\(0\leq z<\delta\) and zero for \(z\geq\delta\).
The essential supremum of the explicit coupling's
discrepancy is exactly \(\delta\), proving
\(\GW_\infty\leq\delta/2\).
Corollary~\ref{inv:infinity} and the already proved
distance equality give the reverse inequality. This
establishes \eqref{inv:normalized-infinity}.
\end{proof}

\paragraph{Scope.}
The exact arbitrary-profile inverse is attained by measured
rays, and its polynomial local prefactor is also optimal in
the fixed normalized functional class of
Theorem~\ref{inv:normalized-sharp-holder}. The latter proof
uses a family of explicit couplings approaching the universal
lower bound; it does not claim that each coupling at a
positive \(\lambda\) is already a global GW optimizer.
Noncompact geometric cores remain outside the stated
geometric assumptions. No floating-point computation enters
any of these sharpness proofs. The following table separates
exact equality, sharpness in the limit, and the finite
computations of Section~\ref{sec:p3-computation}.
\begin{center}
\small
\begin{tabular}{@{}p{0.40\textwidth}p{0.54\textwidth}@{}}
\hline
Construction & What it establishes\\
\hline
Measured rays (Theorem~\ref{inv:sharp-inverse}, Corollaries~\ref{inv:polynomial-inverse} and~\ref{inv:sharp-holder}) &
equality in the inverse modulus at every finite value of \(\GW_q\), for the prescribed profile\\
Non-atomic approximations of the rays (Proposition~\ref{inv:nonatomic-sharpness}) &
the same value of \(\GW_q\) as a limit, with non-atomic measures of full support; no equality is claimed along the sequence\\
Normalized two-leaf functions (Theorem~\ref{inv:normalized-sharp-holder}) &
optimality of the local prefactor \(\Theta_{q,\alpha}\) and of the exponent, through the limit \(\lambda\downarrow0\); no coupling of the family is claimed to be a global optimizer\\
Computations of Section~\ref{sec:p3-computation} &
checks of finite instances and explicit couplings; they prove neither the theorems nor any optimality statement\\
\hline
\end{tabular}
\end{center}

\section{Lipschitz functions on compact geodesic probability spaces}
\label{geo:section}

This section turns a lower bound for the measure of metric balls in
the input space into the descendant-mass hypothesis of
Section~\ref{p3:section}.  The input spaces need not be intervals,
manifolds, simplicial complexes, or equal to one another.  The functions
need not have finitely many critical points.  The resulting merge trees
can have infinitely many branches, but have compact real-tree cores.
We first specify and verify the component convention needed for that
statement.  The construction of trees from functions is established
background; see, for example, the construction with the opposite
filtration direction in \cite[Section 2.1]{perez2022}.  Its details are
included below to fix the quotient, metric, and measure used in the
comparison.

\subsection{The connected-component construction and its metric}

The merge tree of a Lipschitz function is built as a quotient of its epigraph, with the merger height of two input points as the basic quantity; the construction is verified in detail because the component convention and the topology matter for the measure-theoretic statements.

A metric space $(X,d_X)$ is \emph{geodesic} if, for every $x,y\in X$,
there is an isometric map from $[0,d_X(x,y)]$ to $X$ taking its endpoints
to $x$ and $y$.  In particular, a nonempty geodesic space is path
connected.  Throughout this subsection, $X$ is a nonempty compact
geodesic metric space, $f:X\to\mathbb R$ is $L$-Lipschitz for some
$L\geq0$, and
\[
 \underline f=\min_{x\in X}f(x),\qquad
 \overline f=\max_{x\in X}f(x),\qquad
 X_t=\{x\in X:f(x)\leq t\}.
\]
The two extrema exist because a Lipschitz function is continuous and
$X$ is compact.  Each $X_t$ is compact.  By a component of $X_t$ we
always mean a \emph{connected component}.  We do not silently replace
connected components by path components.  The distinction matters for
continuous functions even on well-behaved ambient spaces; compare the
component convention in \cite{beersLeygonie2025}.

For $x,y\in X$, define the merger height
\begin{equation}
 \begin{split}
 M_f(x,y)=\inf\bigl\{t\geq\max\{f(x),f(y)\}:{}&x,y\text{ belong to}\\
   &\text{the same component of }X_t\bigr\}.
 \end{split}
 \label{geo:merge-height}
\end{equation}
The defining set is nonempty: it contains $\overline f$, because
$X_{\overline f}=X$ is connected.  Thus $M_f(x,y)$ is a finite real
number between $\max\{f(x),f(y)\}$ and $\overline f$.

\begin{lemma}[Merger heights and geodesic bounds]
\label{geo:merger-lemma}
The infimum in \eqref{geo:merge-height} is attained.  For all
$x,y,z,x',y'\in X$,
\begin{align}
 M_f(x,x)&=f(x),\qquad M_f(x,y)=M_f(y,x),
 \label{geo:merger-diagonal}\\
 M_f(x,z)&\leq\max\{M_f(x,y),M_f(y,z)\},
 \label{geo:merger-ultrametric}\\
 |M_f(x,y)-M_f(x',y')|
 &\leq L\max\{d_X(x,x'),d_X(y,y')\},
 \label{geo:merger-continuity}\\
 M_f(x,y)&\leq
       \frac{f(x)+f(y)+L d_X(x,y)}2.
 \label{geo:geodesic-cone}
\end{align}
\end{lemma}
\begin{proof}
\emph{Step 1: the infimum is attained.} Put $a=M_f(x,y)$. If $x$ and $y$ lie in one component of $X_t$ and $t'\ge t$, that component is a connected subset of $X_{t'}$, so $x$ and $y$ lie in one component of $X_{t'}$. Hence the defining set in \eqref{geo:merge-height} is upward closed, and by the definition of the infimum it contains $a+1/n$ for every positive integer $n$. Let $C_n$ be the component of $X_{a+1/n}$ containing $x$ and $y$. A component of a compact space is closed, hence compact, and $C_{n+1}\subseteq C_n$ because $C_{n+1}$ is a connected subset of $X_{a+1/n}$ containing $x$. The intersection
\[
 C=\bigcap_{n\ge1}C_n\subseteq\bigcap_{n\ge1}X_{a+1/n}=X_a
\]
is compact and contains $x$ and $y$. It is connected. Otherwise $C$ is the disjoint union of two nonempty compact sets $Y_1$ and $Y_2$, which have disjoint open neighborhoods $O_1$ and $O_2$ because their distance is positive. Then $C_n\subseteq O_1\cup O_2$ for all large $n$: if not, points of $C_n\setminus(O_1\cup O_2)$ would have a subsequence converging in the compact set $C_1$, and by nestedness its limit would lie in $C\setminus(O_1\cup O_2)=\varnothing$. Such a $C_n$ meets both $O_1$ and $O_2$, since it contains $Y_1$ and $Y_2$, and would be disconnected by them. Hence $C$ is a connected subset of $X_a$ containing $x$ and $y$, and $a$ belongs to the defining set.

\emph{Step 2: \eqref{geo:merger-diagonal} and \eqref{geo:merger-ultrametric}.} The point $x$ lies in a component of $X_{f(x)}$, and every admissible level is at least $f(x)$, so $M_f(x,x)=f(x)$; the symmetry is clear from the definition. Put $b=\max\{M_f(x,y),M_f(y,z)\}$. By Step~1 and upward closedness, $x,y$ lie in one component of $X_b$ and $y,z$ lie in one component of $X_b$; both components contain $y$, so they coincide. Moreover $b\ge\max\{f(x),f(z)\}$. Hence
\[
 M_f(x,z)\le b=\max\{M_f(x,y),M_f(y,z)\}.
\]

\emph{Step 3: \eqref{geo:merger-continuity}.} Let $b'=M_f(x',y')$ and $\delta=\max\{d_X(x,x'),d_X(y,y')\}$. Every point $z$ of a geodesic from $x'$ to $x$ has $d_X(x',z)\le d_X(x',x)\le\delta$, and every point $z$ of a geodesic from $y'$ to $y$ has $d_X(y',z)\le\delta$; by the Lipschitz inequality,
\[
 f(z)\le f(x')+L\delta\le b'+L\delta
 \qquad\text{or}\qquad
 f(z)\le f(y')+L\delta\le b'+L\delta ,
\]
respectively. The union of the component of $X_{b'}$ containing $x'$ and $y'$ with the two geodesic images is connected, because each geodesic meets that component; it lies in $X_{b'+L\delta}$ and contains $x$ and $y$. Consequently
\[
 M_f(x,y)\le M_f(x',y')+L\delta .
\]
Interchanging the primed and unprimed points gives the opposite inequality.

\emph{Step 4: \eqref{geo:geodesic-cone}.} Set $\ell=d_X(x,y)$ and let $\gamma:[0,\ell]\to X$ be a geodesic from $x$ to $y$. For $0\le r\le\ell$ the Lipschitz property gives
\[
 f(\gamma(r))\leq f(x)+Lr,
 \qquad
 f(\gamma(r))\leq f(y)+L(\ell-r),
\]
and a number bounded by two numbers is bounded by their average:
\[
 f(\gamma(r))\le\frac{f(x)+Lr+f(y)+L(\ell-r)}2=\frac{f(x)+f(y)+L\ell}2 .
\]
The right side is at least $\max\{f(x),f(y)\}$, since $|f(x)-f(y)|\le L\ell$. The connected geodesic image therefore lies in the sublevel of that height and contains $x$ and $y$, which proves \eqref{geo:geodesic-cone}. For $x=y$ the inequality is the diagonal identity.
\end{proof}

Define
\[
 E_f=\{(x,t)\in X\times\mathbb R:t\geq f(x)\}.
\]
Declare $(x,t)\sim_f(y,u)$ if $t=u$ and $M_f(x,y)\leq t$.
This is an equivalence relation: reflexivity and symmetry follow from
\eqref{geo:merger-diagonal}, and transitivity follows from
\eqref{geo:merger-ultrametric}.  Write
\[
 T_f=E_f/\!\sim_f,
 \qquad [x,t]_f\in T_f,
 \qquad h_f([x,t]_f)=t.
\]
For $p=[x,t]_f$ and $z=[y,u]_f$, put
\begin{equation}
 J_f(p,z)=\max\{t,u,M_f(x,y)\},\qquad
 d_f(p,z)=2J_f(p,z)-t-u.
 \label{geo:quotient-metric}
\end{equation}
We give $T_f$ the metric topology from $d_f$; the theorem below
verifies that this is indeed a metric and identifies its real-tree
structure.

\begin{theorem}[The input function defines a compact real-tree core]
\label{geo:construction}
The function $d_f$ in \eqref{geo:quotient-metric} is well defined and
makes $T_f$ a real tree with a compact core
\[
 K_f=\{p\in T_f:h_f(p)\leq\overline f\}
\]
and an upper ray attached to its unique point $o_f$ of height
$\overline f$.  Its metric topology is the quotient topology of
$E_f$ with its subspace topology in $X\times\mathbb R$.  On the core,
$h_f(p)=\overline f-d_f(o_f,p)$.  The canonical map
\begin{equation}
 \vartheta_f:X\longrightarrow K_f,
 \qquad \vartheta_f(x)=[x,f(x)]_f,
 \label{geo:domain-map}
\end{equation}
is onto and $L$-Lipschitz.  In particular, every original leaf of
$T_f$ is represented by a point of $X$ at the same height.  The LCA
height kernel satisfies
\begin{equation}
 h_f(\vartheta_f(x)\vee\vartheta_f(y))=M_f(x,y).
 \label{geo:input-kernel}
\end{equation}
No finite-branching or finite-critical-value assumption is needed.
\end{theorem}
\begin{proof}
\textbf{The metric and ancestors.}
Suppose $[x,t]_f=[x',t]_f$.  Then $M_f(x,x')\leq t$, and
\eqref{geo:merger-ultrametric} gives
\[
 M_f(x',y)\leq\max\{M_f(x',x),M_f(x,y)\}
             \leq\max\{t,M_f(x,y)\}.
\]
Taking the maximum with $t,u$ shows that replacing $x$ by $x'$ cannot
increase $J_f(p,z)$.  The reverse replacement gives the reverse
inequality, so the value is unchanged.  Replacing the representative
of $z$ works identically.  Thus $J_f$ and $d_f$ are well defined.
They are symmetric.  Also $J_f(p,z)\geq\max\{h_f(p),h_f(z)\}$,
so $d_f(p,z)\geq|h_f(p)-h_f(z)|\geq0$.  Equality $d_f(p,z)=0$
forces $h_f(p)=h_f(z)=J_f(p,z)$; then the equivalence relation says
$p=z$.  Conversely $d_f(p,p)=0$.

For $p,z,w\in T_f$, the merger inequality and the definition by
maxima imply
\begin{equation}
 J_f(p,w)\leq\max\{J_f(p,z),J_f(z,w)\}.
 \label{geo:J-ultrametric}
\end{equation}
Indeed, the right side bounds all three representatives' heights and
bounds the two merger heights joining the first representative to the
second and the second to the third; \eqref{geo:merger-ultrametric}
then bounds the remaining merger height.  If
$J_f(p,z)\geq J_f(z,w)$, it follows that
\begin{align*}
 d_f(p,w)&\leq2J_f(p,z)-h_f(p)-h_f(w),\\
 d_f(p,z)+d_f(z,w)
 &=2J_f(p,z)-h_f(p)-h_f(w)
          +2\bigl(J_f(z,w)-h_f(z)\bigr)\\
 &\geq2J_f(p,z)-h_f(p)-h_f(w).
\end{align*}
This proves the triangle inequality in this case.  In the other case,
interchange the roles of the two maxima and use
$J_f(p,z)\geq h_f(z)$.  Thus $d_f$ is a metric.  The inequality
$|h_f(p)-h_f(z)|\leq d_f(p,z)$ also proves that height is
$1$-Lipschitz.

We also verify the assertion about the quotient topology.  Let
$Q_f:E_f\to T_f$ be the surjection $(x,t)\mapsto[x,t]_f$.
From \eqref{geo:quotient-metric},
\[
 d_f(Q_f(x,t),Q_f(y,u))
   =\max\{|t-u|,\,2M_f(x,y)-t-u\}.
\]
Since $t\geq f(x)$ and $u\geq f(y)$, the geodesic bound
\eqref{geo:geodesic-cone} gives
$2M_f(x,y)-t-u\leq Ld_X(x,y)$.  Hence
\[
 d_f(Q_f(x,t),Q_f(y,u))
       \leq\max\{|t-u|,L d_X(x,y)\},
\]
which proves continuity of $Q_f$ for the subspace product topology,
including $L=0$.

The map $Q_f$ is closed as well.  Let $Z$ be closed in $E_f$,
and suppose a sequence $p_n\in Q_f(Z)$ converges in $T_f$ to
$p$.  Choose $(x_n,t_n)\in Z$ with $Q_f(x_n,t_n)=p_n$.
Then $t_n=h_f(p_n)\to h_f(p)$, so all the $t_n$ lie in a
bounded interval $[\underline f,\bar t]$ for some finite $\bar t$.
The set $E_f$ is closed in $X\times\mathbb R$, since it is
defined by the closed inequality $t\geq f(x)$.  Consequently
$E_f\cap(X\times[\underline f,\bar t])$ is compact, and a subsequence
of $(x_n,t_n)$ converges to some $(x,t)\in E_f$.  Closedness of
$Z$ in $E_f$ puts this limit in $Z$.  Continuity of $Q_f$ gives
$Q_f(x,t)=p$.  Thus $Q_f(Z)$ contains all its sequential limits;
it is closed because $T_f$ is a metric space.  A continuous closed
surjection is a quotient map: if $Q_f^{-1}(O)$ is open, then the
image of its closed complement is exactly $T_f\setminus O$,
which is closed, so $O$ is open.  This proves that the metric
topology agrees with the epigraph quotient topology.

The ancestor of $p=[x,t]_f$ at height $v\geq t$ is $[x,v]_f$.
This is independent of the representative, because equivalence at
height $t$ implies equivalence at every higher height.  Two ancestral
rays first coincide at height $J_f(p,z)$, directly from the
equivalence relation.  Thus their first common point is their LCA,
and its height is $J_f(p,z)$.  In particular the ancestor relation is
unambiguous and each point has exactly one ancestor at each higher
height.

\textbf{Geodesics and uniqueness of arcs.}
Join $p$ upwards to its LCA with $z$, then join that LCA downwards to
$z$.  Each ancestral segment is isometric to its height interval,
since the metric between comparable points is their height
difference.  If both segments have positive length, points in their
respective interiors still have LCA equal to $p\vee z$: their
heights are below $J_f(p,z)$, while the merger height of the two
representatives is $J_f(p,z)$.  The distance between such points is
therefore the sum of their distances to the LCA.  This proves that
the concatenation, parameterized by distance from $p$, is an
isometric copy of $[0,d_f(p,z)]$.  If one segment has length zero,
the same conclusion is just the single ancestral-segment statement.

We verify uniqueness of the arc, rather than only uniqueness among
the paths just constructed.  Let $w$ be strictly between $p$ and
$p\vee z$ on the first segment, and write $b=h_f(w)$.  Thus
$h_f(p)<b<J_f(p,z)$.  Consider
\[
 A_w=\{r\in T_f:J_f(p,r)<b\}.
\]
The function $J_f(p,r)=(d_f(p,r)+h_f(p)+h_f(r))/2$ is continuous.
Hence $A_w$ is open, contains $p$, and does not contain $z$ or $w$.
Its boundary is contained in $\{w\}$.  To check the latter assertion,
let $r_n\in A_w$ converge to $r\notin A_w$.  Continuity gives
$J_f(p,r)=b$.  Applying \eqref{geo:J-ultrametric} in both
directions to $p,r_n,r$, and using $J_f(p,r_n)<b$, gives
$J_f(r_n,r)=b$.  Consequently
\[
 d_f(r_n,r)=2b-h_f(r_n)-h_f(r)
                \geq b-h_f(r),
\]
because $h_f(r_n)\leq J_f(p,r_n)<b$.  The left side tends to
zero.  Also $h_f(r)\leq J_f(p,r)=b$, so $h_f(r)=b$.  Therefore
$r$ is the unique ancestor of $p$ at height $b$, namely $w$.
This proves the boundary claim.

A continuous path from $p$ to $z$ that avoided $w$ would have a
nonempty proper preimage of $A_w$ that was both open and closed in
its parameter interval: openness follows from that of $A_w$;
closedness follows because the only possible boundary point of
$A_w$ is the avoided point $w$.  An interval is connected, so no
such preimage exists.  Every path from $p$ to $z$ therefore passes
through each point strictly between $p$ and their LCA.  The same
argument, starting at $z$, applies to the other ancestral segment.
The image of a path on a compact interval is closed in a metric
space; hence it also contains the LCA as the limit of these interior
points, whenever the LCA is not an endpoint already on the path.
Thus every such path contains the canonical geodesic.

Finally, an arc is the image of a continuous injective map from a
compact interval.  Such a map is a homeomorphism onto its image.
If an arc from $p$ to $z$ contains the canonical geodesic, the
preimage of that geodesic under this homeomorphism is connected,
because the geodesic is connected and the inverse map is continuous.
The preimage contains both endpoints of the interval, and must
therefore be the whole interval.  Thus the arc is exactly the
canonical geodesic.  This proves the real-tree property, including
uniqueness of the arc with its induced interval metric.

\textbf{The compact core and the input map.}
For the points in \eqref{geo:domain-map},
\eqref{geo:quotient-metric} and \eqref{geo:geodesic-cone} give
\[
 d_f(\vartheta_f(x),\vartheta_f(y))
  =2M_f(x,y)-f(x)-f(y)\leq Ld_X(x,y).
\]
Thus $\vartheta_f$ is $L$-Lipschitz.  To prove it is onto $K_f$,
take $[x,t]_f$ with $f(x)\leq t\leq\overline f$.  If $f(x)=t$,
this point already equals $\vartheta_f(x)$.  Otherwise $f(x)<t$.
Choose a maximizer $y$ of $f$, put $\ell=d_X(x,y)$, and let
$\gamma:[0,\ell]\to X$ be a geodesic from $x$ to $y$.  The set
\[
 J=\{r\in[0,\ell]:f(\gamma(r))\geq t\}
\]
is closed, as the preimage of $[t,\infty)$ under the continuous
function $f\circ\gamma$, and nonempty, because
$f(\gamma(\ell))=\overline f\geq t$.  Being a closed subset of
$[0,\ell]$, it has a least element $r_*$, and $r_*>0$ because
$f(\gamma(0))=f(x)<t$.  Every $r<r_*$ satisfies
$f(\gamma(r))<t$, so continuity gives $f(\gamma(r_*))\leq t$,
while $r_*\in J$ gives $f(\gamma(r_*))\geq t$.  Hence the point
$z=\gamma(r_*)$ satisfies $f(z)=t$.  The segment
$\gamma([0,r_*])$ is connected, contains $x$ and $z$, and lies in
$X_t$.  Hence $M_f(x,z)\leq t$ and
$[x,t]_f=[z,t]_f=\vartheta_f(z)$.  This proves surjectivity.

It follows that $K_f=\vartheta_f(X)$ is compact.  It is a subtree:
if both endpoints have height at most $\overline f$, their LCA
also has height at most $\overline f$, and the canonical geodesic
stays in $K_f$.  At each height $t\geq\overline f$ there is a
single point, since $X_t=X$ is connected.  These points form an
upper ray, meeting $K_f$ at its unique point $o_f$ of height
$\overline f$.  Every point in the core is below $o_f$, so
$d_f(o_f,p)=\overline f-h_f(p)$ as asserted.  All original leaves
lie in the core, because a point above $o_f$ has lower points on
the upper ray.  Surjectivity represents each leaf by some $x$,
with height $h_f(\vartheta_f(x))=f(x)$.  The LCA statement
\eqref{geo:input-kernel} follows from
$J_f(\vartheta_f(x),\vartheta_f(y))=M_f(x,y)$.
\end{proof}

\begin{remark}[Compatibility of conventions]
\label{geo:component-convention}
The construction above is the closed-sublevel connected-component
merge tree, with its natural height metric.  It agrees with the
path-component version whenever each connected component of every
closed sublevel is path connected; this includes piecewise-linear
functions on finite simplicial complexes.  No such coincidence is
assumed for a general Lipschitz function.  The theorem does not assert
finite branching, finitely many critical values, or the absence of
plateaux.  In particular, an atomless input probability need not induce
an atomless tree probability: a constant function sends the entire
input probability to one tree point.
\end{remark}

\subsection{Metric balls give descendant mass without loss of a factor}

A ball of radius $s/L$ around an input point that represents a deepest original leaf is mapped into the descendant set of the corresponding erased leaf. Lower bounds for ball masses therefore become lower bounds for the descendant-mass profile, with no loss in the constant.

Let $\omega_X$ be a Borel probability on $X$.  Its induced tree
probability is the pushforward
\[
 \mu_f=(\vartheta_f)_\#\omega_X,
 \qquad
 \mu_f(Q)=\omega_X(\vartheta_f^{-1}(Q))
 \quad\text{for Borel }Q\subseteq T_f.
\]
This is well defined because $\vartheta_f$ is continuous, and is
supported in $K_f$.  For $r>0$ write
\[
 B_X(x,r)=\{y\in X:d_X(x,y)<r\},\qquad
 \mathfrak b_X(r)=\inf_{x\in X}\omega_X(B_X(x,r)).
\]
These are open metric balls.  The function $\mathfrak b_X$ is
nondecreasing and takes values in $[0,1]$.  As in
\eqref{p3:eta}, let $\eta_f(s)$ denote the minimum
of $\mu_f((T_f)_{\preceq v})$ over the finite nonempty leaf set of
$(T_f)_s$, where
$(T_f)_{\preceq v}=\{p\in T_f:p\preceq v\}$ is the closed descendant
subtree of $v$, as in Lemma~\ref{rt:p2:erasure-geometry}.

\begin{theorem}[From metric-ball mass to erased-leaf mass]
\label{geo:profile}
For every $s>0$, if $L>0$ then
\begin{equation}
 \eta_f(s)\geq\mathfrak b_X(s/L).
 \label{geo:ball-profile}
\end{equation}
If $L=0$, the function $f$ is constant, its tree is a ray, and
$\eta_f(s)=1$ for every $s>0$.  If $\omega_X$ has full support
on $X$, then $\mu_f$ has full support on $K_f$ and
$\eta_f(s)>0$ at every positive scale.

In particular, suppose $\beta>0$, $m>0$, and $r_0>0$ satisfy
\begin{equation}
 \omega_X(B_X(x,r))\geq \beta r^m
 \qquad(x\in X,\ 0<r\leq r_0).
 \label{geo:ball-polynomial}
\end{equation}
For $L>0$ the following global bound holds:
\begin{equation}
 \eta_f(s)\geq \beta\min\{s/L,r_0\}^{m}
 \qquad(s>0).
 \label{geo:saturated-profile}
\end{equation}
In particular, $\eta_f(s)\geq \beta L^{-m}s^m$ for
$0<s\leq Lr_0$.
\end{theorem}
\begin{proof}
Fix a leaf $v$ of $(T_f)_s$.  By
Lemma~\ref{p3:canonical}, there is an original leaf $a_v\preceq v$
with $h_f(a_v)=h_f(v)-s$.  Theorem~\ref{geo:construction} provides
$x_v\in X$ with $\vartheta_f(x_v)=a_v$.  We claim that
\begin{equation}
 B_X(x_v,s/L)\subseteq
             \vartheta_f^{-1}((T_f)_{\preceq v})
 \quad\text{when }L>0.
 \label{geo:ball-in-fiber}
\end{equation}
Indeed, let $y$ belong to this ball and take a geodesic from $x_v$
to $y$.  Every point $z$ on it satisfies
\[
 f(z)\leq f(x_v)+L d_X(x_v,z)
       \leq f(x_v)+L d_X(x_v,y)
       <f(x_v)+s=h_f(v).
\]
The geodesic image is connected and lies in $X_{h_f(v)}$.
Consequently $M_f(x_v,y)\leq h_f(v)$.  Since
$f(y)\leq h_f(v)$, the point
$[x_v,h_f(v)]_f=[y,h_f(v)]_f$ is the ancestor of
$\vartheta_f(y)$ at that height.  It is also the unique ancestor
of $a_v=\vartheta_f(x_v)$ at height $h_f(v)$, and is therefore
$v$.  Thus $\vartheta_f(y)\preceq v$, proving
\eqref{geo:ball-in-fiber}.  The same argument works with
$d_X(x_v,y)\leq s/L$, replacing the strict inequality by a weak
one; the use of open balls in the stated estimate therefore causes
no boundary loss and no extra numerical factor.

Taking measures in \eqref{geo:ball-in-fiber} gives
\[
 \mu_f((T_f)_{\preceq v})
   \geq\omega_X(B_X(x_v,s/L))
   \geq\mathfrak b_X(s/L).
\]
This holds for every erased leaf, so taking their finite minimum
proves \eqref{geo:ball-profile}.

If $L=0$, then $|f(x)-f(y)|\leq0$ for all $x,y$, so
$f\equiv c_f$ for some real number $c_f$.  The quotient has
one point at every height at least $c_f$, and hence is the ray
$[c_f,\infty)$.  Its induced measure is $\delta_{c_f}$.
Its erased leaf is the point of height $c_f+s$, whose descendant
subtree contains $c_f$.  This gives $\eta_f(s)=1$.

Suppose next that $\omega_X$ has full support.  For any $r>0$,
compactness supplies finitely many balls $B_X(x_j,r/2)$ covering
$X$.  Every one has positive measure by full support.  Given $x$,
choose $j$ with $d_X(x,x_j)<r/2$.  The triangle inequality gives
$B_X(x_j,r/2)\subseteq B_X(x,r)$, because both distances in
the relevant sum are strictly less than $r/2$.  Thus
\[
 \mathfrak b_X(r)\geq
       \min_j\omega_X(B_X(x_j,r/2))>0.
\]
Together with \eqref{geo:ball-profile} and the constant case,
this proves positivity at every scale.  If $O$ is a nonempty
relatively open subset of $K_f$, its preimage under the continuous
surjection $\vartheta_f:X\to K_f$ is nonempty and open in $X$.
Full support therefore gives
$\mu_f(O)=\omega_X(\vartheta_f^{-1}(O))>0$.  This proves full
support on the core.

Finally, under \eqref{geo:ball-polynomial}, monotonicity of ball
mass gives
\[
 \mathfrak b_X(s/L)
 \geq\mathfrak b_X(\min\{s/L,r_0\})
 \geq \beta\min\{s/L,r_0\}^{m},
\]
which proves \eqref{geo:saturated-profile}.  The radius
$\min\{s/L,r_0\}$ is positive and lies in the permitted closed
radius range, including its endpoint $r_0$.  Also
$\beta r_0^m\leq1$, since \eqref{geo:ball-polynomial} at $r_0$
bounds a probability.  Thus the stated lower bound never exceeds
one.  These observations also cover a one-point input space.
\end{proof}

\subsection{Two inputs, the global inverse, and the sharp local constant}

Two functions on possibly different geodesic spaces are now compared. Their ball-mass data combine into one lower profile, to which the exact inverse modulus of Section~\ref{sec:p3-inverse} applies; common power data give the explicit H\"older bound.

Consider nonempty compact geodesic metric probability spaces
$(X,d_X,\omega_X)$ and $(Y,d_Y,\omega_Y)$, and Lipschitz functions
$f:X\to\mathbb R$ and $g:Y\to\mathbb R$.  The two input spaces,
metrics, and probabilities may differ.  Write $T_f,T_g$ for their
connected-component merge trees and $\mu_f,\mu_g$ for their induced
probabilities.  Fix $q>0$ and abbreviate
\[
 D=d_I(T_f,T_g),\qquad
 W=\GW_q(T_f,\mu_f;T_g,\mu_g).
\]
The kernels are absolute LCA heights, as throughout.
In particular, $W$ includes the exterior factor $1/2$ from
\eqref{rt:p2:borel-gw}.  The supports and kernels are compact and
bounded here, so $W$ is finite.  The case $0<q<1$ remains a
distortion functional, without an additional metric assertion.

\begin{corollary}[Different spaces and different ball exponents]
\label{geo:two-inputs}
Suppose $f$ and $g$ have positive Lipschitz upper bounds
$L_f,L_g$, respectively.  Assume that there are positive constants
$\beta_X,\beta_Y,m_X,m_Y,r_X,r_Y$ such that
\begin{align*}
 \omega_X(B_X(x,r))&\geq \beta_X r^{m_X}
       &&(x\in X,\ 0<r\leq r_X),\\
 \omega_Y(B_Y(y,r))&\geq \beta_Y r^{m_Y}
       &&(y\in Y,\ 0<r\leq r_Y).
\end{align*}
For $u\geq0$ put
\begin{equation}
 b_*(u)=\min\left\{
       \beta_X\min\{u/L_f,r_X\}^{m_X},
       \beta_Y\min\{u/L_g,r_Y\}^{m_Y}\right\}.
 \label{geo:heterogeneous-profile}
\end{equation}
Define
\begin{equation}
 \mathcal F_*(\ell)=q\int_0^\ell t^{q-1}b_*(\ell-t)^2\,dt
 \qquad(\ell\geq0).
 \label{geo:heterogeneous-inverse}
\end{equation}
Then $\mathcal F_*$ is a continuous strictly increasing bijection
of $[0,\infty)$ onto itself, and
\begin{equation}
 D\leq\mathcal F_*^{-1}((2W)^q).
 \label{geo:heterogeneous-bound}
\end{equation}
Moreover every tree coupling $\pi\in\Pi(\mu_f,\mu_g)$ satisfies
\begin{equation}
 (\pi\otimes\pi)(\Delta>t)\geq b_*((D-t)_+)^2
 \qquad(t\geq0),
 \label{geo:heterogeneous-tail}
\end{equation}
where $\Delta$ is its LCA-height discrepancy and
$u_+=\max\{u,0\}$.  If one function is known to be constant,
its term in \eqref{geo:heterogeneous-profile} can instead be
replaced by $1$ for $u>0$, with $b_*(0)=0$ retained.  If both
functions are constant, $D=2W$.
\end{corollary}
\begin{proof}
Theorem~\ref{geo:construction} places both measured trees in the
setting of Section~\ref{p3:section}.  By
\eqref{geo:saturated-profile} of Theorem~\ref{geo:profile}, applied to $f$ and to $g$, the joint erased-leaf mass
satisfies, for every $s>0$,
\[
 \eta(s)=\min\{\eta_f(s),\eta_g(s)\}
 \geq\min\left\{
       \beta_X\min\{s/L_f,r_X\}^{m_X},
       \beta_Y\min\{s/L_g,r_Y\}^{m_Y}\right\}=b_*(s).
\]  Each positive-radius
ball bound is at most one at its endpoint, so
$0<b_*(s)\leq1$ for $s>0$.  The function $b_*$ is continuous
and nondecreasing on $[0,\infty)$, equals zero at zero, and is
constant once the saturation scale
\[
 s_{\mathrm{sat}}=\max\{L_f r_X,L_g r_Y\}>0
\]
is reached.  Apply Section~\ref{inv:general-profile} to the
restriction $b=b_*|_{(0,s_{\mathrm{sat}}]}$, that is, with
$s_0=s_{\mathrm{sat}}$.  The strict envelope in
\eqref{inv:strict-envelope} is exactly $\widehat b(u)=b_*(u)$ for
$u>0$: when $u\leq s_{\mathrm{sat}}$, continuity and monotonicity of
$b_*$ allow scales below $u$ to increase to $u$; when
$u>s_{\mathrm{sat}}$, the defining supremum includes
$s_{\mathrm{sat}}$ and the profile has already saturated.  At $u=0$ both sides
are zero.  Theorem~\ref{inv:tail} therefore gives
\eqref{geo:heterogeneous-tail}, and
Theorem~\ref{inv:sharp-inverse} gives all the assertions about
$\mathcal F_*$ and \eqref{geo:heterogeneous-bound}.

If one function is constant, its descendant mass is identically
one by Theorem~\ref{geo:profile}.  Replacing its lower-profile
term by one is therefore valid.  The minimum with the other
profile is just the latter profile, so it is still continuous
at zero and saturates at a positive scale.  The same argument
applies with that remaining saturation scale.  If both functions
are constants $c_f,c_g$, both trees are rays and both measures
are point masses at their respective births.  Their only coupling
has constant discrepancy $|c_f-c_g|$, so $2W=|c_f-c_g|$.
An interleaving of parameter $|c_f-c_g|$ is obtained by upward
height shifts.  Conversely the lower birth must map to a point
in the higher-birth ray at its birth height plus the interleaving
parameter, forcing that parameter to be at least
$|c_f-c_g|$.  Hence $D=|c_f-c_g|=2W$.
\end{proof}

\begin{corollary}[The quantitative bound with common ball data]
\label{geo:common-power}
Suppose both functions have a common positive Lipschitz upper bound
$L$, and that both input measures obey
\eqref{geo:ball-polynomial} with the same constants $\beta,m,r_0>0$.
The spaces and measures need not otherwise coincide.  Set
\begin{equation}
 c=\beta L^{-m},\qquad s_0=Lr_0,
 \qquad
 W_0=\frac L2\,\beta^{2/q}r_0^{1+2m/q}
                    \bigl(q\operatorname{Beta}(q,2m+1)\bigr)^{1/q}.
 \label{geo:common-threshold}
\end{equation}
For $0\leq W\leq W_0$,
\begin{equation}
 D\leq \Theta_{q,m}\,
       \beta^{-2/(q+2m)}L^{2m/(q+2m)}W^{q/(q+2m)},
 \label{geo:common-holder}
\end{equation}
where
\[
 \Theta_{q,m}=\left(\frac{2^q}{q\operatorname{Beta}(q,2m+1)}\right)^{1/(q+2m)}.
\]
For every $W\geq0$, including $W>W_0$, the valid global statement is
\begin{equation}
 D\leq\mathcal F^{-1}((2W)^q),\qquad
 \mathcal F(\ell)=\beta^2L^{-2m}q\int_0^\ell
                   t^{q-1}\min\{Lr_0,\ell-t\}^{2m}\,dt.
 \label{geo:common-global}
\end{equation}
The piecewise explicit expression for this integral is
\eqref{inv:cutoff-beta} with $c=\beta L^{-m}$ and $r=2m$.
For the essential-supremum endpoint,
\begin{equation}
 d_I(T_f,T_g)\leq2\GW_\infty(T_f,\mu_f;T_g,\mu_g).
 \label{geo:infinite-bound}
\end{equation}
If the common Lipschitz bound is $L=0$, both functions are constant
and equality $d_I=2\GW_q$ holds for every $q>0$, as well as for
$q=\infty$.
\end{corollary}
\begin{proof}
Theorem~\ref{geo:profile} gives
$\eta(s)\geq \beta L^{-m}s^m=cs^m$ for $0<s\leq Lr_0=s_0$.
The admissibility condition is
$cs_0^m=\beta r_0^m\leq1$, already verified from the ball bound.
Corollaries~\ref{inv:polynomial-inverse} and
\ref{inv:sharp-holder} therefore apply with $\alpha=m$.
Their threshold becomes
\begin{align*}
 &\frac12c^{2/q}s_0^{1+2m/q}
                   \bigl(q\operatorname{Beta}(q,2m+1)\bigr)^{1/q}\\
 &\qquad=\frac12\beta^{2/q}L^{-2m/q}(Lr_0)^{1+2m/q}
                   \bigl(q\operatorname{Beta}(q,2m+1)\bigr)^{1/q}\\
 &\qquad=\frac L2\beta^{2/q}r_0^{1+2m/q}
                   \bigl(q\operatorname{Beta}(q,2m+1)\bigr)^{1/q}=W_0.
\end{align*}
Also
$c^{-2/(q+2m)}=\beta^{-2/(q+2m)}L^{2m/(q+2m)}$.
These substitutions prove \eqref{geo:common-holder} and
\eqref{geo:common-global}, including $W=0$.  The threshold is
needed to justify use of the pure power branch; it is not dropped
when the bound is transferred to the input spaces.

The same mass estimate is positive at arbitrarily small scales,
so Corollary~\ref{inv:infinity} proves
\eqref{geo:infinite-bound}.  Finally, if $L=0$, both functions
are constant.  The ray and point-mass calculation at the end of
the preceding proof applies to every finite power and, since
its discrepancy is constant, also to the essential supremum.
\end{proof}

\begin{remark}[Unequal exponents and non-polynomial mass information]
\label{geo:profile-generality}
The heterogeneous inverse \eqref{geo:heterogeneous-bound} retains
the different exponents and constants; replacing them by common
data is unnecessary.  If a single power is nevertheless desired,
choose
\[
 \begin{gathered}
 0<s_0\leq\min\{L_f r_X,L_g r_Y\},\qquad
 m=\max\{m_X,m_Y\},\\
 c=\min\{\beta_XL_f^{-m_X}s_0^{m_X-m},
          \beta_YL_g^{-m_Y}s_0^{m_Y-m}\}.
 \end{gathered}
\]
Write $L_X=L_f$ and $L_Y=L_g$. For $i\in\{X,Y\}$ and
$0<s\leq s_0$, the inequality
$s^{m_i-m}\geq s_0^{m_i-m}$ holds for each of the nonpositive
exponents $m_i-m$.  Multiplication by $\beta_iL_i^{-m_i}s^m$
shows that both individual profiles are at least $cs^m$.
Consequently the polynomial inverse and its cutoff apply to these
$c,m,s_0$ too.  More generally, the uniform ball-mass functions
$\mathfrak b_X$ and $\mathfrak b_Y$ from
Theorem~\ref{geo:profile} supply the lower profile
\[
 b(s)=\min\{\mathfrak b_X(s/L_f),
             \mathfrak b_Y(s/L_g)\}
\]
on any finite positive scale range where it is positive.  The strict
envelope and inverse of Section~\ref{inv:general-profile} then apply
without a polynomial, smoothness, or doubling assumption on the
measures.  In particular full support on compact input spaces is
enough for a positive, possibly non-polynomial, profile.
\end{remark}

\subsection{Admissible ball-mass exponents and optimality}

The exponent in a uniform lower-ball condition has a restriction
that is absent from a purely abstract tree-mass profile.

\begin{lemma}[A nontrivial geodesic input has lower-ball exponent at least one]
\label{geo:exponent-restriction}
If $X$ contains two distinct points and satisfies
\eqref{geo:ball-polynomial}, then $m\geq1$.
\end{lemma}
\begin{proof}
Choose two points at distance $\ell>0$ and a geodesic
$\gamma:[0,\ell]\to X$ between them.  For
$0<r\leq\min\{r_0,\ell/3\}$, set
$N=\lfloor\ell/(3r)\rfloor+1$ and take the $N$ centers
$\gamma(3jr)$, $j=0,\ldots,N-1$.  Distinct centers are at
least $3r$ apart, because $\gamma$ is isometric.  Their open
radius-$r$ balls are pairwise disjoint: a point in two such balls
would put the two centers at distance less than $2r$ by the
triangle inequality.  Finite additivity and the mass bound give
\[
 1\geq N\beta r^m
   >\frac{\beta\ell}{3}r^{m-1}.
\]
Here $N>\ell/(3r)$ by its definition, including when the quotient
is an integer.  If $m<1$, the right side tends to infinity as
$r\downarrow0$, contradicting the inequality.  Therefore $m\geq1$.
A singleton has no positive-length geodesic to which this argument
applies; its constant-function case has already been treated.
\end{proof}

\begin{theorem}[Exact global equality on one fixed geodesic input]
\label{geo:sharpness}
Fix $q>0$ and $m\geq1$.  There is one compact geodesic metric
probability space, independent of $D\geq0$, with common ball data
$\beta=L=r_0=1$, on which $1$-Lipschitz functions produce equality in
\eqref{geo:common-global} for every $D\geq0$.  Consequently the
global inverse cannot be decreased at any finite argument uniformly
over this fixed-input class.  For $0\leq D\leq1$, equality also
holds in the local power bound \eqref{geo:common-holder}.
The input probability is atomless, although the induced target
probability in this construction is a point mass.
\end{theorem}
\begin{proof}
Take $X=Y=[0,1]$ with its Euclidean metric and the common
probability $\omega$ with density $m x^{m-1}$ on $(0,1)$.
It has mass $\int_0^1mx^{m-1}\,dx=1$, is atomless, and has
full support.  For every $x\in[0,1]$ and $0<r\leq1$,
\begin{equation}
 \omega(B_{[0,1]}(x,r))\geq r^m.
 \label{geo:ray-input-balls}
\end{equation}
If $x\leq r$, the ball contains $(0,r)$, so its measure is at
least $r^m$.  If $x>r$, it contains $(x-r,x)$; since $m\geq1$,
\[
 \int_{x-r}^{x}mt^{m-1}\,dt
 =m\int_0^r(x-r+u)^{m-1}\,du
 \geq m\int_0^r u^{m-1}\,du=r^m.
\]
This proves \eqref{geo:ray-input-balls}.  Endpoints have zero
measure and do not affect the open-ball calculation.  Thus the
fixed ball data are $\beta=1$, $r_0=1$.

For $D\geq0$ define
\[
 f_D(x)=\min\{x,D\},\qquad g_D(x)=D.
\]
The first function is $1$-Lipschitz: for $x\leq y$, the
difference $\min\{y,D\}-\min\{x,D\}$ lies between zero and
$y-x$, as is checked separately when both points are below
$D$, both are above $D$, or they straddle $D$.  The second
function is constant and hence is also $1$-Lipschitz.  For
$D>0$, every nonempty sublevel of $f_D$ is an interval, and
its minimum is zero.  Therefore its merge tree is the ray
$[0,\infty)$.  The tree of $g_D$ is the ray $[D,\infty)$.
Their interleaving distance is $D$, by the birth-height argument
in the proof of Corollary~\ref{geo:two-inputs}.  The induced
probabilities are
\[
 \mu_D=(f_D)_\#\omega,\qquad \nu_D=\delta_D,
\]
where heights identify points on these rays.  The canonical
input maps agree with these functions under that identification.

The only coupling of $\mu_D$ with $\delta_D$ is
$\pi_D=\mu_D\otimes\delta_D$.  To see uniqueness, the second
marginal puts mass one on $\{D\}$, so any coupling is supported
on the slice $[0,\infty)\times\{D\}$; its first marginal then
determines the measure of every Borel subset of that slice.
Let $\mathsf X_1,\mathsf X_2$ be independent random variables with
law $\omega$, and put $\mathsf M_i=\min\{\mathsf X_i,D\}$.  Under
$\pi_D\otimes\pi_D$, the two source heights are $\mathsf M_1,\mathsf M_2$,
the two target heights are both $D$, and the discrepancy is
\[
 Z_D=D-\max\{\mathsf M_1,\mathsf M_2\}\geq0.
\]
The formula uses the fact that the LCA height of two points on
a ray is the maximum of their heights, and that $\mathsf M_i\leq D$.
For $0<v\leq D$, the event $\mathsf M_i<v$ is exactly $\mathsf X_i<v$.
Its probability is $\min\{v,1\}^m$, including $v=1$ because
the input has no atom there.  Hence, for $0\leq t<D$,
\begin{equation}
 \mathbb P(Z_D>t)
 =\mathbb P(\mathsf M_1<D-t,\ \mathsf M_2<D-t)
 =\min\{D-t,1\}^{2m}.
 \label{geo:ray-input-tail}
\end{equation}
For $t\geq D$, the tail is zero.

The elementary identity
$z^q=\int_0^z q t^{q-1}\,dt$ for $z\geq0$, followed by
Tonelli's theorem for its nonnegative integrand, gives
\begin{align*}
 C_q(\pi_D)
 &=\mathbb E[Z_D^q]
   =q\int_0^D t^{q-1}\mathbb P(Z_D>t)\,dt\\
 &=q\int_0^D t^{q-1}\min\{1,D-t\}^{2m}\,dt
   =\mathcal F(D),
\end{align*}
with $\beta=L=r_0=1$ in \eqref{geo:common-global}.  Since the
coupling is unique, its value is the actual infimum and
$2W=\mathcal F(D)^{1/q}$.  Therefore
$D=\mathcal F^{-1}((2W)^q)$, as claimed.  At $D=0$, both
functions are zero, both induced measures are the same point
mass, and the same equality holds with $D=W=0$.

The function $\mathcal F$ is a continuous strictly increasing
bijection by Corollary~\ref{inv:polynomial-inverse}.  Thus as
$D$ ranges over $[0,\infty)$, $(2W)^q=\mathcal F(D)$ ranges
over every finite nonnegative argument.  Any smaller universal
inverse value at any such argument would fail for its associated
example.  For $0\leq D\leq1=s_0$, the first branch is
$\mathcal F(D)=q\operatorname{Beta}(q,2m+1)D^{q+2m}$.  Solving
$(2W)^q=\mathcal F(D)$ gives equality in
\eqref{geo:common-holder}, with the required local threshold
$W\leq\mathcal F(1)^{1/q}/2=W_0$.
\end{proof}

\begin{theorem}[Sharpness with atomless induced measures and normalized functions]
\label{geo:nonatomic-sharpness}
Fix $q>0$ and $m\geq1$.  The coefficient $\Theta_{q,m}$ in
\eqref{geo:common-holder} cannot be decreased uniformly over the
geodesic-input class of Corollary~\ref{geo:common-power}.  This
remains true on one fixed interval with one fixed atomless input
probability, for functions with values in $[0,1]$ and Lipschitz
constant at most $2$, whose merge trees each have two leaves and
distinct critical heights and whose induced probabilities are
atomless and have full support on their compact cores.  When $m=1$,
the fixed input probability is Lebesgue measure.  For fixed ball
data in this example, the exponent $q/(q+2m)$ cannot be replaced
by a larger exponent with any finite uniform multiplicative
constant.
\end{theorem}
\begin{proof}
Use the normalized family of
Theorem~\ref{inv:normalized-sharp-holder} with $\alpha=m$.
Its common input is the Euclidean interval $[0,1]$, with
probability $\omega_m$ having density
\[
 w_m(x)=
 \begin{cases}
 m2^{m-1}x^{m-1},&0<x<1/2,\\
 m2^{m-1}(1-x)^{m-1},&1/2<x<1.
 \end{cases}
\]
The value assigned to the density at the three endpoints has no
effect on its measure.  Each half has mass
$m2^{m-1}\int_0^{1/2}x^{m-1}\,dx=1/2$, so this is a
probability.  It is atomless, has full support, and for $m=1$
is exactly Lebesgue measure.

We verify a uniform ball bound for this specific probability;
this is the extra fact needed to transfer sharpness from an
abstract descendant profile to the geodesic-input class of
Corollary~\ref{geo:common-power}.  For
$0<r\leq1/2$,
\begin{equation}
 \omega_m(B_{[0,1]}(x,r))\geq2^{m-1}r^m
 \qquad(x\in[0,1]).
 \label{geo:sharp-ball-mass}
\end{equation}
First take $0\leq x\leq1/2$.  If $x\leq r$, the ball contains
$(0,r)$; endpoints have zero measure, so its mass is at least
$\int_0^r m2^{m-1}t^{m-1}\,dt=2^{m-1}r^m$.
If $x\geq r$, the ball contains the interval $(x-r,x)$, which
lies in the left half.  Since $m\geq1$, the function
$t\mapsto t^{m-1}$ is nondecreasing.  With the substitution
$t=x-r+u$, its mass is therefore at least
\[
 m2^{m-1}\int_0^r(x-r+u)^{m-1}\,du
 \geq m2^{m-1}\int_0^r u^{m-1}\,du
 =2^{m-1}r^m.
\]
At $m=1$ the constant integrands give equality in the comparison;
any value at $u=0$ is immaterial.  Reflection $x\mapsto1-x$
preserves both the metric and $\omega_m$, so the right-half case
follows from the left-half case.  This proves
\eqref{geo:sharp-ball-mass}, including balls that cross the midpoint.

Choose the fixed data
\[
 \beta=2^{m-1},\qquad L=2,\qquad r_0=1/8.
\]
They obey $\beta r_0^m\leq1$, and \eqref{geo:sharp-ball-mass}
verifies the required input hypothesis for every permitted radius.
The induced profile constants are exactly
\[
 c=\beta L^{-m}=1/2,\qquad s_0=Lr_0=1/4.
\]
These coincide with the profile data of
Theorem~\ref{inv:normalized-sharp-holder}; there is no loss in
the constant when the input estimate is used.

For clarity, write $f_*$ and $g_{\delta,\lambda}$ for that
theorem's functions, where $0<\delta<1/8$ and
$0<\lambda\leq1/2$, and write $W_{\delta,\lambda}$ for
their actual $\GW_q$ value.  That theorem, with all its geometric
and measure hypotheses verified there, gives
\begin{align*}
 d_I(T_{f_*},T_{g_{\delta,\lambda}})&=\delta,\\
 W_*(\delta)\leq W_{\delta,\lambda}
       &\leq(1-\lambda)^{-2m/q}W_*(\delta),\\
 W_*(\delta)&=\frac12
       \left(\frac14q\operatorname{Beta}(q,2m+1)\right)^{1/q}
                       \delta^{1+2m/q}.
\end{align*}
For fixed $\delta\in(0,1/8)$, these inequalities imply
$W_{\delta,\lambda}\to W_*(\delta)$ as $\lambda\downarrow0$.
Also $W_*(\delta)<W_0$, since the threshold in
\eqref{geo:common-threshold} for $c=1/2,s_0=1/4$ is
$W_*(1/4)$ and $W_*$ is strictly increasing.  For all sufficiently
small positive $\lambda$, the upper bound therefore ensures
$W_{\delta,\lambda}\leq W_0$.  Thus these are examples in the
local range of \eqref{geo:common-holder}, not merely outside its
cutoff.

Put $\theta=q/(q+2m)$.  Direct substitution of $W_*(\delta)$
gives
\[
 \delta=\Theta_{q,m}c^{-2/(q+2m)}W_*(\delta)^\theta.
\]
Indeed, raising the right side to the power $q+2m$ cancels
$q\operatorname{Beta}(q,2m+1)$, the factors $2^q$, and $c^2=1/4$, leaving
$\delta^{q+2m}$; both sides are nonnegative, so the equality
follows.  Consequently
\[
 \lim_{\lambda\downarrow0}
 \frac{\delta}
      {\beta^{-2/(q+2m)}L^{2m/(q+2m)}
                   W_{\delta,\lambda}^{\theta}}
 =\Theta_{q,m}.
\]
A smaller uniform coefficient would contradict this limit, with
all ball data and the input probability fixed.

Finally fix $\lambda=1/2$ and let $\delta\downarrow0$.
The displayed upper bound has the form
$W_{\delta,1/2}\leq\Gamma_{q,m}\delta^{1+2m/q}$ for the finite constant
$\Gamma_{q,m}$ of the proof of Theorem~\ref{inv:normalized-sharp-holder},
which depends only on $q,m$.  If an exponent $\theta'>\theta$
were valid with a finite constant $M$ for these fixed data, it
would imply
\[
 \delta\leq M W_{\delta,1/2}^{\theta'}
        \leq M\Gamma_{q,m}^{\theta'}
                   \delta^{(1+2m/q)\theta'}.
\]
Division by $\delta>0$ gives
$1\leq M\Gamma_{q,m}^{\theta'}\delta^{(1+2m/q)\theta'-1}$, whose
right side tends to zero because the exponent is positive.
This is impossible.  All sufficiently small $\delta$ also lie
in the required local range because their transport values tend
to zero.  This proves the exponent assertion as well.
\end{proof}

\begin{remark}[What is, and is not, claimed to be sharp]
\label{geo:scope}
Theorem~\ref{geo:sharpness} gives exact global equality at every
finite argument for one fixed geodesic input with $\beta=L=r_0=1$.
Theorem~\ref{geo:nonatomic-sharpness} additionally proves the optimal
\emph{universal local} coefficient and exponent under the stronger
atomlessness, normalization, and two-leaf restrictions.  Neither
statement asserts equality for every separately prescribed geodesic
space or every independently fixed tuple of ball constants.
The global inverse \eqref{geo:common-global} is the exact optimal
inverse in the broader class specified only by the descendant
profile, as proved in Section~\ref{inv:general-profile}; the first
theorem shows that its entire cutoff behavior already occurs in
a fixed-input geodesic example.  Further restrictions on a particular
input geometry may nevertheless improve its modulus.  The deduction
in this section is the quantitative
passage from input ball mass to descendant mass, together with its
sharp local consequence; the component-tree construction itself
is not claimed as new.
\end{remark}

\section{Computational verification}
\label{sec:p3-computation}

All results above are proved analytically. Three computations were nevertheless run to test the implementations of the constructions on finite instances, on an NVIDIA GeForce RTX~3050 laptop GPU (6~GB, compute capability~8.6) through the CUDA driver API with run-time compilation, and with independent replays on the CPU. These audits combine exact integer checks, a quadrature bound before floating-point rounding, and double-precision comparisons with an explicit tolerance and selected exact rational replays. Their finite interleaving enumeration uses the leaf-map formula of~\cite[Lemma~4.1]{pinedaLeaf2026}, reproduced with proof in~\cite{compI,compII}. The floating-point comparisons are not interval-arithmetic certificates. The code, the inputs and the recorded outputs are archived on Zenodo~\cite{codeIII}; Section~\ref{sec:p3-code} describes the archive.

\subsection{Erasure and lifting}
\label{subsec:p3-computation-erasure}

The first computation, with seed $20261205$, generated $16\,384$ pairs of finite trees with one to three leaves, integer heights, four measure labels per tree, integer coupling weights between the labels and erasure radii in $\{1,\ldots,12\}$. The weight of each of the four pairs of labels with equal index is positive, the other weights are nonnegative, and in every third pair only the four pairs with equal index are charged. In half of the pairs the mandatory descendant samples sit one unit above the original leaves, so that the original leaves carry no mass. The program enumerated $1\,687\,372$ pairs of leaf maps to compute the interleaving distances of the original trees exactly, computed the distances of the erased trees by exhaustive enumeration, and checked the projection displacement~\eqref{rt:p2:projection-properties}, the identity for least common ancestors, the metric contraction, the lifting bound of Lemma~\ref{rt:p2:erasure-lift}, the monotonicity $d_I(T_s,G_s)\le d_I(T,G)$, and the comparison with additive error $3s/2$ obtained by projection, for the powers $1,2,3,4$ and for strict threshold losses. All $16\,384$ pairs passed, and $3\,558$ of them attain equality in the lifting bound. Distances and discrepancies were doubled so that half-integral parameters are exact, and all inequalities were evaluated in signed $64$-bit integers. An independent CPU program recomputed the original and erased distances, the scale masses and all energies on $128$ deterministically selected pairs, with no discrepancy. A second kernel of the same program evaluated the integral $\int_0^1(1-v^{1/(2\alpha)})^q\,dv$ of Corollary~\ref{inv:polynomial-inverse} for the $25$ pairs of exponents and with the quadrature described in Section~\ref{subsec:p3-computation-unit}; the largest difference from the beta formula was again $5.84\times10^{-8}$.

\subsection{The unit scale coefficient}
\label{subsec:p3-computation-unit}

The second computation, with seed $20261206$, examined $131\,072$ pairs of trees with one to three leaves. It enumerated $19\,777\,959$ pairs of leaf maps in the exact finite formula for $d_I$ and $3\,145\,728$ explicit permutation couplings of four equally weighted labels, which may repeat geometric points, so that the induced measures can charge leaves, interior points or both. For each case and $q\in\{1,2,3,4\}$, let $E_q$ be the integer sum of the sixteen powered kernel discrepancies of the selected coupling and $e_0$ the least number of labels in the descendant fiber of an erased leaf; the coupling energy is $E_q/16$ and the scale mass is $e_0/4$. The inequality of Corollary~\ref{p3:power-bounds} is then equivalent to the integer inequality
\[
 2^qE_q-e_0^2\bigl(\max\{2d_I-2s,0\}\bigr)^q\ge0,
\]
and the essential-supremum endpoint was checked with the integer maximum discrepancy. There was no violation, and all $64$ zero-distortion controls on rays attained the unit coefficient. An independent arbitrary-precision CPU implementation recomputed all sixteen output columns on $382$ selected cases with no discrepancy. A separate kernel evaluated $\int_0^1(1-v^{1/(2\alpha)})^q\,dv=q\operatorname{Beta}(q,2\alpha+1)$ for $25$ pairs of exponents with $262\,144$ midpoint nodes each; the integrand is monotone, so the quadrature error before rounding is at most $1/262\,144$, and the largest observed difference from the beta formula was $5.84\times10^{-8}$.

\subsection{Geodesic domains}
\label{subsec:p3-computation-geodesic}

The third computation, with seed $20261206$, tested the mechanism of Section~\ref{geo:section} on $65\,536$ piecewise-linear functions on $[0,1]$ with $33$ equally spaced vertices. Of these, $65\,504$ start at an integer in $[-32,32]$ and have integer increments between $-8$ and $8$; the other $32$ are fixed controls, namely the sixteen linear functions with vertex increments $\pm k$, $k=1,\ldots,8$, for which the Lipschitz inequality below is an equality on every vertex pair, and sixteen constant functions. With $M$ the largest absolute increment and $L=32M$ the Lipschitz constant, it checked the integer inequality $2\max_{i\le k\le j}h_k-h_i-h_j\le M(j-i)$, which is the Lipschitz bound of the canonical map to the tree, on all $36\,765\,696$ vertex pairs. At each vertex and each radius in $\{1/64,1/32,1/16,1/8\}$ it computed the component of the sublevel set at height $h_i+Lr$ containing the vertex, tested the inclusion of the interval ball, and integrated the four densities used in the proof of Theorem~\ref{geo:nonatomic-sharpness}; the $8\,650\,752$ component checks and $34\,603\,008$ mass inequalities had no violation. These evaluations use double precision with an absolute allowance of $10^{-12}$; an exact rational replay on $128$ functions checked $71\,808$ geometric and $67\,584$ mass inequalities, and the largest difference from the exact values was $9.4\times10^{-17}$.

These computations test finite witnesses and explicit couplings. They do not prove the statements about infinite trees, they do not compute global Gromov--Wasserstein optimizers, and none of the proofs depends on them.

\section{Code availability and reproducibility}
\label{sec:p3-code}
The computations of Section~\ref{sec:p3-computation} and the checks of the closed formulas test the constructions on finite instances and explicit examples; none of them is used in a proof. The code, the recorded inputs and outputs and the instructions for running them are archived on Zenodo under the MIT license~\cite{codeIII}, \doi{10.5281/zenodo.24993737}.

\emph{Exact and numerical checks.} A Python program tests the moment bound of Proposition~\ref{rt:p2:moment-bound} on random finite trees with mass on the upper rays. It computes the energies of the explicit couplings in Proposition~\ref{p3:unit-optimality}, Corollary~\ref{inv:polynomial-inverse}, Proposition~\ref{inv:nonatomic-sharpness} and Theorem~\ref{inv:normalized-sharp-holder} as integrals over the measures and compares them with the closed formulas, including both branches of~\eqref{inv:cutoff-beta} and the closed-form example of Section~\ref{inv:polynomial}. For the family of Theorem~\ref{inv:normalized-sharp-holder} it also computes the interleaving distance in exact rational arithmetic, the scale masses and the largest kernel discrepancy, and it recomputes the constants of Corollary~\ref{inv:sharp-holder}, the ball masses of Theorems~\ref{geo:sharpness} and~\ref{geo:nonatomic-sharpness} and the threshold used in the proof of Theorem~\ref{geo:nonatomic-sharpness}.

\emph{GPU computations and their execution on a CPU.} The archive contains the three CUDA kernels of Sections~\ref{subsec:p3-computation-erasure}--\ref{subsec:p3-computation-geodesic}, the Python programs that generated their inputs, launched them and replayed selected cases on the CPU, and all recorded inputs and outputs. It also contains a stand-in for the run-time CUDA interface that compiles the same kernel sources for a CPU, with the synchronization barrier of a thread block respected, and executes the unchanged programs. Every recorded input and output array is reproduced exactly, including the double-precision summaries of Section~\ref{subsec:p3-computation-geodesic}, and so is every field of the reports except the device, the dates, the timings and the file hashes; the two quadratures agree to $10^{-15}$. The recorded outputs, kernels and launching programs have the hashes stored with the runs. The stored hash of the small interface module that loads the CUDA libraries differs from that of the distributed module; the archive lists both values and does not present the distributed module as that of the recorded runs. A second mode, which needs no compiler, regenerates the inputs from the seeds, repeats the CPU replays of the recorded cases and recomputes every report field from the recorded arrays.

\emph{How to run.} In the archive, the command \texttt{python run\_all.py} checks the stored hashes, runs the exact and numerical checks and the replay of the recorded outputs, executes the three kernels on the CPU and compares the results with the recorded ones. It needs Python~3.9 or later, NumPy and SciPy, and takes about one minute; the execution on the CPU also needs a C++17 compiler on a POSIX system and is skipped without one. Repeating the runs on a GPU requires an NVIDIA GPU and the CUDA toolkit.

\section{Consequences and further questions}
\label{sec:p3-discussion}

For Borel measures, the descendant-mass profile replaces the requirement that the original leaves carry atoms. Each erasure creates finitely many leaves and assigns to them the mass of their original descendant subtrees, and the comparison then controls $d_I$ through Gromov--Wasserstein and a common profile, for non-atomic measures and infinitely branching compact cores alike. The direct certificate gives the optimal scale term $s$, and the collection of indicator-loss bounds gives an exact inverse modulus rather than the minimum of a single power bound. Under a polynomial profile the optimal exponent and constant already occur for two-leaf trees of uniformly Lipschitz functions on one interval, so regularity and a fixed simple topology allow a quantitative inverse estimate but still impose a precise limit on it. The geodesic-domain theorem gives a way to check the profile hypothesis from the data: it only requires a Lipschitz bound and a lower bound on the masses of balls in the domain.

Several questions remain open. The geometric cores are compact; extending the results to non-compact branching cores requires new hypotheses, while unbounded probability support on the upper rays is already allowed. The exact inverse modulus is optimal over the stated class of measured trees; additional restrictions, such as a prescribed common domain measure with different profile constants or a fixed non-degenerate branching pattern, define smaller extremal problems that may have smaller constants. The theory uses the absolute LCA-height kernel. For finite sampled trees, partial and fused extensions, effective mass thresholds and blind examples are developed in~\cite{compV}. That manuscript also proves a conditional shortest-path comparison for squared losses and height-controlling features. Other kernel and feature choices, and extensions beyond those finite partial-plan statements, require separate hypotheses; unanchored path kernels admit no inverse comparison at all~\cite{compII}. Finally, the profile $\eta(s)$ is a population quantity; estimating it from samples, with confidence bounds that can be inserted into the inverse modulus, requires separate statistical assumptions.

\appendix
\section{Finite tools}
\label{sec:p3-finite-tools}

This appendix collects three facts about finite merge trees that are used in Sections~\ref{rt:p2:setting}, \ref{rt:p2:borel-leaves} and~\ref{rt:p2:erasure}. They are proved in~\cite{compII}; the proofs are reproduced so that the arguments of Sections~\ref{rt:p2:setting}--\ref{p3:section} are self-contained. The cophenetic relation-to-map construction is part of the leaf-covering labeling framework of~\cite{gasparovic2025,curry2022}; the sharp profile-budget use of an integral leaf cover is the finite comparison developed in~\cite{compII}. A finite merge tree is the geometric realization of a finite rooted tree together with an unbounded upward ray attached at its root, with a height function increasing strictly along every rootward edge and parametrizing the ray; it is a compact-core tree in the sense of Section~\ref{rt:p2:setting}. For finite sets $I\subseteq T$ and $J\subseteq G$ containing all leaves, the kernels are $U_{ik}=h_T(i\vee k)$ and $V_{j\ell}=h_G(j\vee\ell)$, including the diagonal entries. A relation $R\subseteq I\times J$ \emph{covers the leaves} if every leaf of $T$ is the first coordinate of a pair in $R$ and every leaf of $G$ is the second coordinate of a pair in $R$.

\subsection{Exact height shifts}
\label{subsec:p3-app-shift}

The first fact shows that ancestor preservation together with an exact height shift forces continuity.

\begin{lemma}[Exact height shifts are continuous]
\label{lem:p2-exact-shift-lipschitz}
Let $F:T\to G$ preserve ancestors and suppose that, for a fixed real
number $c$, one has $h_G(Fx)=h_T(x)+c$ at every $x\in T$. Then
$F$ is $1$-Lipschitz for the intrinsic path metrics and hence continuous.
No initial continuity assumption on $F$ is needed.
\end{lemma}

\begin{proof}
For $x,z\in T$, let $m=x\vee z$. Since $x,z\preceq m$, both $F(x)$
and $F(z)$ lie below $F(m)$. Their least common ancestor therefore has
height at most $h_G(F(m))$. Consequently
\begin{align*}
 d_G(Fx,Fz)
 &=2h_G(Fx\vee Fz)-h_G(Fx)-h_G(Fz)\\
 &\le 2h_G(Fm)-h_G(Fx)-h_G(Fz)\\
 &=2(h_T(m)+c)-(h_T(x)+c)-(h_T(z)+c)\\
 &=2h_T(m)-h_T(x)-h_T(z)=d_T(x,z).
\end{align*}
For any prescribed positive output tolerance, an input distance smaller
than that tolerance therefore gives an output distance smaller than it.
This is continuity in the path-metric topology, which is the geometric
topology of each finite tree and its attached ray.
\end{proof}

\subsection{An integral edge cover}
\label{subsec:p3-app-cover}

The next lemma is stated independently of merge trees.  In its application,
the required vertices will be leaves or descendant sets of erased leaves,
and the edge costs will be the averaged profiles $\bar{\mathfrak a}_E$ of
Theorem~\ref{rt:p2:borel-leaf-comparison} and Lemma~\ref{p3:selection}.

\begin{lemma}[A weighted partial edge cover]
\label{lem:p2-edge-cover}
Let $E\subseteq I\times J$ be a finite bipartite graph.  Some vertices in
$I\cup J$ are designated as required.  Let $\pi_e\geq0$ be weights on its
edges, and suppose that the sum of weights incident to each required
vertex is at least $\eta>0$.  Give each edge a nonnegative cost $a_e$.
There is an edge set $R\subseteq E$ incident to every required vertex such
that
\begin{equation}
 \sum_{e\in R}a_e\leq\frac1\eta\sum_{e\in E}\pi_e a_e.
 \label{eq:p2-edge-cover-bound}
\end{equation}
\end{lemma}

\begin{proof}
Throughout the proof, vectors of $\mathbb R^E$ are written in bold, $\mathbf x=(x_e)_{e\in E}$; the dot denotes the Euclidean scalar product, $\mathbf a=(a_e)_{e\in E}$ is the cost vector, so that $\mathbf a\cdot\mathbf x=\sum_ea_ex_e$, and $\mathbf0$, $\mathbf1$ are the all-zeros and all-ones vectors of the appropriate dimension. Vector inequalities are interpreted coordinate by coordinate.

\emph{Step 1: a polytope that contains a fractional cover.} Let $N$ be the incidence matrix whose rows are the required vertices and whose columns are the edges in $E$, source and target vertices being regarded as disjoint: the entry of $N$ at a required vertex and an edge is $1$ when the vertex is an endpoint of the edge, and $0$ otherwise. A column has at most two nonzero entries, and when it has two, one belongs to each side of the bipartition. Put
\[
 P=\{\mathbf x\in\mathbb R^E:N\mathbf x\geq\mathbf1,\quad\mathbf0\leq\mathbf x\leq\mathbf1\}.
\]
This set is closed and lies in $[0,1]^E$, so it is compact. It contains the vector $\mathbf x^0$ with coordinates
\[
 x_e^0=\min\{1,\pi_e/\eta\}\qquad(e\in E).
\]
Indeed, fix a required vertex and let $E'\subseteq E$ be the set of edges incident to it; the corresponding coordinate of $N\mathbf x^0$ is $\sum_{e\in E'}x^0_e$. If some $e'\in E'$ has $\pi_{e'}/\eta\ge1$, then $\sum_{e\in E'}x^0_e\ge x^0_{e'}=1$. Otherwise no value is capped on $E'$, and the hypothesis on the incident weights gives
\[
 \sum_{e\in E'}x^0_e=\frac1\eta\sum_{e\in E'}\pi_e\ge1 .
\]
Since all costs are nonnegative and $x^0_e\le\pi_e/\eta$,
\begin{equation}
 \mathbf a\cdot\mathbf x^0=\sum_ea_ex_e^0\leq\frac1\eta\sum_e\pi_ea_e.
 \label{eq:p2-fractional-cover}
\end{equation}
If $E$ is empty, the incident-weight hypothesis permits no required vertex, and $R=\varnothing$ proves the assertion. Assume therefore that $|E|>0$.

\emph{Step 2: every square submatrix of the constraint matrix has determinant $0$, $1$ or $-1$.} Multiply each row of $N$ that corresponds to a vertex in $J$ by $-1$, and call the result $\widetilde{N}$. Each column of $\widetilde{N}$ has at most one entry $+1$, at most one entry $-1$, and zeros elsewhere. Let $N'$ be a square submatrix of $\widetilde{N}$; we show by induction on its size that $\det N'\in\{0,1,-1\}$, the case of size one being clear. If some column of $N'$ is zero, then $\det N'=0$. If some column has exactly one nonzero entry, expansion along that column gives $\det N'=\pm\det N''$ for a smaller square submatrix $N''$ of $\widetilde{N}$, the determinant of the empty matrix being $1$. In the remaining case every column of $N'$ contains exactly one entry $+1$ and one entry $-1$; the sum of the rows of $N'$ is then zero, and $\det N'=0$. Changing the signs of rows changes a determinant at most by its sign, so the same property holds for the square submatrices of $N$ and of $-N$. Now write the system of inequalities that defines $P$ as
\[
 \widehat{N}\,\mathbf x\le\mathbf g^0,\qquad
 \widehat{N}=\begin{pmatrix}-N\\ I_E\\-I_E\end{pmatrix},\qquad
 \mathbf g^0=\begin{pmatrix}-\mathbf1\\ \mathbf1\\ \mathbf0\end{pmatrix},
\]
where $I_E$ is the identity matrix with one row and one column for each edge. Consider a square submatrix of $\widehat{N}$ that uses a row coming from $I_E$ or from $-I_E$. Within the selected columns this row has at most one nonzero entry, equal to $\pm1$. If it has none, the determinant is $0$; otherwise expansion along this row gives, up to sign, the determinant of a smaller square submatrix of $\widehat{N}$. Repeating the reduction until no such row is left produces a square submatrix of $-N$. Hence every square submatrix of $\widehat{N}$ has determinant in $\{0,1,-1\}$.

\emph{Step 3: a minimizer with $|E|$ linearly independent active rows.} For $\mathbf x\in P$ put
\[
 \mathbf s(\mathbf x)=\mathbf g^0-\widehat{N}\,\mathbf x\ge\mathbf0 ,
\]
the vector of slacks. A row of $\widehat{N}$ is \emph{active} at $\mathbf x$ when the corresponding coordinate of $\mathbf s(\mathbf x)$ is $0$. Compactness of $P$ and continuity give at least one minimizer of $\mathbf a\cdot\mathbf x$ on $P$. Among all minimizers choose $\mathbf x^*$ for which the rank of the set of active rows is largest; this is possible because the rank takes values in $\{0,\ldots,|E|\}$. Suppose that this rank is less than $|E|$. Then there is a nonzero vector $\mathbf v$ orthogonal to every row active at $\mathbf x^*$; that is, the coordinates of $\widehat{N}\,\mathbf v$ at these rows vanish. Since $\widehat{N}$ contains the block $I_E$, its rows have rank $|E|$; hence some row is not active at $\mathbf x^*$, and $\widehat{N}\,\mathbf v\ne\mathbf0$. Write $\|\cdot\|_\infty$ for the largest absolute value of a coordinate, and put
\[
 \varsigma_0=\frac{\min\{\text{positive coordinates of }\mathbf s(\mathbf x^*)\}}{\|\widehat{N}\,\mathbf v\|_\infty}>0 .
\]
For every real $\varsigma$,
\[
 \mathbf s(\mathbf x^*+\varsigma\mathbf v)=\mathbf s(\mathbf x^*)-\varsigma\,\widehat{N}\,\mathbf v .
\]
At a row active at $\mathbf x^*$ both terms on the right vanish; at any other row the first term is at least $\varsigma_0\|\widehat{N}\,\mathbf v\|_\infty$ and the second is at most $|\varsigma|\,\|\widehat{N}\,\mathbf v\|_\infty$ in absolute value. Hence $\mathbf x^*+\varsigma\mathbf v$ and $\mathbf x^*-\varsigma\mathbf v$ belong to $P$ for $0\le \varsigma\le \varsigma_0$, and the minimality of $\mathbf x^*$ gives
\[
 \mathbf a\cdot\mathbf x^*\le\mathbf a\cdot(\mathbf x^*\pm \varsigma_0\mathbf v)=\mathbf a\cdot\mathbf x^*\pm \varsigma_0\,\mathbf a\cdot\mathbf v,
 \qquad\text{that is,}\qquad\mathbf a\cdot\mathbf v=0 .
\]
The set of $\varsigma\ge0$ with $\mathbf x^*+\varsigma\mathbf v\in P$ is a closed interval, because $P$ is closed and convex; it contains $[0,\varsigma_0]$, and it is bounded because $P\subseteq[0,1]^E$ and $\mathbf v\ne\mathbf0$. Let $\varsigma_*\ge \varsigma_0$ be its largest element and put $\mathbf x'=\mathbf x^*+\varsigma_*\mathbf v$. Then
\[
 \mathbf a\cdot\mathbf x'=\mathbf a\cdot\mathbf x^*+\varsigma_*\,\mathbf a\cdot\mathbf v=\mathbf a\cdot\mathbf x^*,
 \qquad
 \mathbf s(\mathbf x')=\mathbf s(\mathbf x^*)-\varsigma_*\,\widehat{N}\,\mathbf v ,
\]
so $\mathbf x'$ is a minimizer at which every row active at $\mathbf x^*$ is still active. Moreover some row that is not active at $\mathbf x^*$ is active at $\mathbf x'$: otherwise the coordinates of $\mathbf s(\mathbf x')$ at all such rows would be positive, the estimate above, applied at $\mathbf x'$ instead of $\mathbf x^*$, would give $\mathbf x'+\varsigma\mathbf v\in P$ for small $\varsigma>0$, and $\varsigma_*$ would not be the largest element. At this row the coordinate of $\mathbf s$ has changed from a positive value to $0$, so the corresponding coordinate of $\widehat{N}\,\mathbf v$ is not zero. The row is therefore not orthogonal to $\mathbf v$ and does not lie in the span of the rows active at $\mathbf x^*$, and the rank of the active rows at $\mathbf x'$ is strictly larger than at $\mathbf x^*$. This contradicts the choice of $\mathbf x^*$. Hence $\mathbf x^*$ has $|E|$ linearly independent active rows.

\emph{Step 4: this minimizer is integral.} Select $|E|$ linearly independent rows active at $\mathbf x^*$. They form a square submatrix $N^*$ of $\widehat{N}$, and the corresponding entries of $\mathbf g^0$ form a vector $\mathbf g^*$ with entries in $\{-1,0,1\}$; since the selected rows are active,
\[
 N^*\mathbf x^*=\mathbf g^*,\qquad\det N^*=\pm1,
\]
the determinant being nonzero by independence and hence $\pm1$ by Step~2. By Cramer's rule, $x^*_e$ equals $\pm1$ times the determinant of the integer matrix obtained from $N^*$ by replacing the column of $e$ by $\mathbf g^*$. Every coordinate of $\mathbf x^*$ is therefore an integer, and the bounds $0\le x^*_e\le1$ force $x^*_e\in\{0,1\}$.

\emph{Step 5: conclusion.} Put $R=\{e\in E:x_e^*=1\}$. The inequalities $N\mathbf x^*\geq\mathbf1$ say exactly that every required vertex is an endpoint of an edge of $R$. By the minimality of $\mathbf x^*$ and \eqref{eq:p2-fractional-cover},
\[
 \sum_{e\in R}a_e
  =\mathbf a\cdot\mathbf x^*
  \leq\mathbf a\cdot\mathbf x^0
  \leq\frac1\eta\sum_e\pi_ea_e,
\]
which is \eqref{eq:p2-edge-cover-bound}. Edges of $R$ with no required endpoint may be removed without increasing the cost or destroying the coverage.
\end{proof}

\subsection{From a leaf-covering relation to interleaving maps}
\label{subsec:p3-app-relation}

We include the construction so that the comparison does not depend on an
unstated implication about correspondences.  A relation is required to
cover leaves only, not every sampled internal point.

\begin{lemma}[Cophenetically controlled leaf coverage]
\label{lem:p2-relation-interleaving}
Let $\rho\ge0$. Suppose $R\subseteq I\times J$ covers every leaf of
$T$ and every leaf of $G$, and
\[
 |U_{ik}-V_{j\ell}|\leq\rho
 \quad\text{for all }(i,j),(k,\ell)\in R.
\]
Then there is a $\rho$-interleaving between $T$ and $G$, and hence
$d_I(T,G)\leq\rho$.
\end{lemma}

\begin{proof}
For a point $x$ of one of the two trees and a real number $\theta$ not smaller than the height of $x$, write $\anc_T(x,\theta)=x^{\uparrow(\theta-h_T(x))}$, respectively $\anc_G(x,\theta)=x^{\uparrow(\theta-h_G(x))}$, for the ancestor of $x$ at height $\theta$. The hypothesis is used in three forms. For all $(i,j),(k,\ell)\in R$,
\begin{equation}
 V_{j\ell}\le U_{ik}+\rho,\qquad U_{ik}\le V_{j\ell}+\rho,\qquad|h_T(i)-h_G(j)|\le\rho ,
 \label{eq:p3-relation-three-forms}
\end{equation}
the last being the case $(k,\ell)=(i,j)$, because $U_{ii}=h_T(i)$ and $V_{jj}=h_G(j)$. Every point of a finite merge tree, including a point of its upward ray, has a descendant leaf, reached by descending from the point along edges until a leaf is met.

\emph{Step 1: the forward map.} For $x\in T$ choose a leaf $i\preceq x$ of $T$ and a pair $(i,j)\in R$, which exists by leaf coverage, and put
\[
 A_R(x)=\anc_G\bigl(j,\,h_T(x)+\rho\bigr).
\]
This point exists because $h_G(j)\le h_T(i)+\rho\le h_T(x)+\rho$ by \eqref{eq:p3-relation-three-forms}. It does not depend on the choices. Indeed, let $k\preceq x$ be another leaf and $(k,\ell)\in R$. Then $x$ is a common ancestor of $i$ and $k$, so $i\vee k\preceq x$ by Lemma~\ref{lem:p3-common-height}(2), and
\[
 V_{j\ell}\le U_{ik}+\rho=h_T(i\vee k)+\rho\le h_T(x)+\rho .
\]
By Lemma~\ref{lem:p3-common-height}(2) the ancestors of $j$ and of $\ell$ at the height $h_T(x)+\rho\ge h_G(j\vee\ell)$ coincide.

\emph{Step 2: the backward map.} For $y\in G$ choose a leaf $\ell\preceq y$ of $G$ and a pair $(k,\ell)\in R$, and put
\[
 B_R(y)=\anc_T\bigl(k,\,h_G(y)+\rho\bigr),
\]
which exists because $h_T(k)\le h_G(\ell)+\rho\le h_G(y)+\rho$. If $j\preceq y$ is another leaf and $(i,j)\in R$, then $j\vee\ell\preceq y$ and
\[
 U_{ik}\le V_{j\ell}+\rho=h_G(j\vee\ell)+\rho\le h_G(y)+\rho ,
\]
so the ancestors of $i$ and of $k$ at the height $h_G(y)+\rho$ coincide.

\emph{Step 3: heights, ancestor preservation and continuity.} By construction,
\[
 h_G\bigl(A_R(x)\bigr)=h_T(x)+\rho,\qquad h_T\bigl(B_R(y)\bigr)=h_G(y)+\rho .
\]
If $x\preceq x'$ in $T$, a leaf $i\preceq x$ and a pair $(i,j)\in R$ can be used for both points, because $i\preceq x\preceq x'$. Then $A_R(x)$ and $A_R(x')$ are the ancestors of $j$ at the heights $h_T(x)+\rho\le h_T(x')+\rho$, so $A_R(x)\preceq A_R(x')$ by Lemma~\ref{lem:p3-common-height}(1). The same argument shows that $B_R$ preserves ancestors. By Lemma~\ref{lem:p2-exact-shift-lipschitz}, applied with the exact shift $\rho$, both maps are $1$-Lipschitz and hence continuous.

\emph{Step 4: the identity $B_R(A_R(x))=x^{\uparrow2\rho}$.} Let $x\in T$, and let $i\preceq x$ and $(i,j)\in R$ be the choices that define $A_R(x)$. Choose a leaf $\ell\preceq j$ of $G$ and a pair $(k,\ell)\in R$. Since $\ell\preceq j\preceq A_R(x)$, this pair can be used to evaluate $B_R$ at $A_R(x)$:
\[
 B_R\bigl(A_R(x)\bigr)=\anc_T\bigl(k,\,h_G(A_R(x))+\rho\bigr)=\anc_T\bigl(k,\,h_T(x)+2\rho\bigr).
\]
Moreover $j\vee\ell=j$, so $V_{j\ell}=h_G(j)$, and \eqref{eq:p3-relation-three-forms} gives
\[
 U_{ik}\leq V_{j\ell}+\rho
       =h_G(j)+\rho
       \leq h_T(i)+2\rho
       \leq h_T(x)+2\rho.
\]
Hence, by Lemma~\ref{lem:p3-common-height}(2) and the composition rule of Lemma~\ref{lem:p3-common-height}(1), since $x=i^{\uparrow(h_T(x)-h_T(i))}$,
\[
 \anc_T\bigl(k,\,h_T(x)+2\rho\bigr)=\anc_T\bigl(i,\,h_T(x)+2\rho\bigr)=\anc_T\bigl(x,\,h_T(x)+2\rho\bigr)=x^{\uparrow2\rho}.
\]

\emph{Step 5: the identity $A_R(B_R(y))=y^{\uparrow2\rho}$.} Let $y\in G$, and let $\ell\preceq y$ and $(k,\ell)\in R$ be the choices that define $B_R(y)$. Choose a leaf $i\preceq k$ of $T$ and a pair $(i,j)\in R$. Since $i\preceq k\preceq B_R(y)$, this pair can be used to evaluate $A_R$ at $B_R(y)$:
\[
 A_R\bigl(B_R(y)\bigr)=\anc_G\bigl(j,\,h_T(B_R(y))+\rho\bigr)=\anc_G\bigl(j,\,h_G(y)+2\rho\bigr).
\]
Now $i\vee k=k$, so $U_{ik}=h_T(k)$, and
\[
 V_{j\ell}\le U_{ik}+\rho=h_T(k)+\rho
 \le h_G(\ell)+2\rho\le h_G(y)+2\rho.
\]
As in Step~4,
\[
 \anc_G\bigl(j,\,h_G(y)+2\rho\bigr)=\anc_G\bigl(\ell,\,h_G(y)+2\rho\bigr)=\anc_G\bigl(y,\,h_G(y)+2\rho\bigr)=y^{\uparrow2\rho}.
\]
Thus $(A_R,B_R)$ is a $\rho$-interleaving, and $d_I(T,G)\le\rho$. No step divides by $\rho$ or uses $\rho>0$, so the case $\rho=0$ is included.
\end{proof}

\end{document}